\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{url}
\usepackage[
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=green!35!black,
  urlcolor=blue!55!black,
  pdfencoding=auto
]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{convention}[theorem]{Convention}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{warning}[theorem]{Warning}

\newcommand{\R}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\PGL}{\operatorname{PGL}}

\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\im}{\operatorname{Im}}

\title{\textbf{Arithmetic Expression Geometry 0}\\[0.35em]
\large Arithmetic Expression Spaces: Expansion and Motion, Eikonal Equation,
Horocycle Pullbacks, Commutativization, Contact Structure, and Tearing}

\author{
Mingli Yuan\thanks{Corresponding author and sole holder of scientific
responsibility for this manuscript
(\texttt{mingli@swarma.org}).  Formalization, machine checking, computation,
proof drafting, and writing were assisted by DeepSeek Harness, an
artificial-intelligence research agent (model
\texttt{deepseek-v4-flash-vision-exp}); that assistance is credited on this
title page and in the acknowledgements, but it is not human authorship, since
the agent is not a natural person and cannot sign a copyright transfer or serve
as corresponding author.  Contribution-level provenance is recorded in
\texttt{AUTHORSHIP\_AND\_PROVENANCE.md}.}\\
\small Swarma Research\\
\small Beijing 100083, China\\[0.5em]
\small\itshape with formalization and computational assistance\\
\small\itshape from DeepSeek Harness
(model \texttt{deepseek-v4-flash-vision-exp})
}

\date{September 22, 2026\\[0.25em]
\small Draft manuscript under mathematical review.\\[0.35em]
}

\begin{document}
\maketitle

\begin{quote}\small
\textbf{Draft notice.}
This manuscript is a working draft in the editorial and publication sense; here
``draft'' is not a mathematical claim-status label and does not alter the status
of any theorem, proposition, computation, conjecture, or open problem.  It
replaces the earlier prelude of the same number and absorbs the geometric
chapters of Paper~I; the migration is recorded in
\texttt{governance/00b-paper-0-geometric-foundation-amendment.md}.
\end{quote}

\begin{abstract}
An arithmetic expression is a word of operations; a motion is a flow on a
manifold.  For expressions whose evaluation has a single internal spine, the two
are one structure: affine for addition and multiplication, projective once the
second operand slot is divided, contact-geometric in the order defect.  A
regular arithmetic expression space (AES) is an oriented Riemannian surface
$(M,g)$ with a smooth assignment $a\colon M\to\mathbb R$ satisfying the eikonal
equation $|\nabla a|_g^2=\mu^2+\lambda^2a^2$; the four operations then act as
motions translating and scaling $a$.  In the basic model $\mathfrak E_0$, the
upper half-plane with the left-invariant metric of
$\mathrm{Aff}^+(1,\mathbb R)$ (curvature $-\lambda^2$), addition and positive
multiplication are affine translations and dilations obeying a
Baumslag--Solitar law, and $a$ is a Laplace--Beltrami eigenfunction of
eigenvalue $2\lambda^2$.  Left-expanded words stay in the affine Borel cell
fixing $\infty$; the right-expanded language, once second-slot division is
admitted, generates all of $\mathrm{PGL}_2(\mathbb R)$ through the rank-one
Bruhat decomposition, and pulling standard horocycles back along one operator
word gives the dual reading, ripple geometry.  Commutativizing the motions
by total charge yields the accumulative commutative space, where the order
defect of two histories is an exact weighted area, the tearing.  The same defect
is the constant $\mu\lambda$ in the bracket
$[D_u,D_v]=\mu\lambda\partial_a$ of the horizontal fields of
$\alpha=da-\mu\,du-\lambda a\,dv$, a contact form whenever $\mu\lambda\ne0$, and
it is the curvature of that horizontal connection; for $\mathfrak E_0$ the
basic model is proved to be the Reeb quotient of the contact model, and
fixed-charge tearing and fixed-state Reeb drift are Legendre dual readings of
the same curvature.  The generators $\partial_a$, $a\partial_a$, and
$a\log a\,\partial_a$ span an infinite-dimensional Lie algebra, so no
finite-dimensional Lie group carries all three ranks, and no observable of the
charge endpoint detects tearing.  For every finite puncture count a conformally
compactifiable punctured AES is constructed, with an explicit four-circle zero
locus and exact reconstruction from three-ended pants blocks.  All results are
elementary, planar, or local to a three-dimensional contact model.
\end{abstract}


\setcounter{tocdepth}{2}
\tableofcontents
\newpage

\section{Introduction}\label{sec:p0-introduction}
The earliest presentations of Arithmetic Expression Geometry began with a
simple picture: a nested arithmetic expression can be read as a sequence of
updates of one current value, and that sequence can be drawn as a path.  This
picture was developed for one comb orientation.  The opposite comb orientation
was visible in the syntax but was not given an equally explicit geometry.
Division shows that the omission is substantive.  Dividing the evolving value
by a constant remains affine, whereas dividing a constant by the evolving
value introduces inversion, a pole, and the projective point at infinity.

This paper develops the geometry that the picture requires.  It is the first
paper of the series, and it is the canonical source for three things that later
papers import: the space in which arithmetic operations act as motions, the
dual reading of those motions, and the commutativization against which their
order defect is measured.  The order of the chapters follows the order in which
the objects are needed.

\paragraph{Expansions of an expression.}
Section~\ref{sec:p0-expansion} fixes the syntax.  A binary expression whose
internal operations have a unique temporal order can be written in two extreme
ways: the active subtree occupies the first operand slot, or the second.  We
call these the left- and right-expanded combs, and we prove the two elementary
facts on which everything else depends: each has a unique internal evaluation
order, and the two grammars are exchanged by passing to opposite operations.
The chapter then isolates the distributive law, which is the one algebraic
identity that relates two \emph{different} expansions of the same expression, and
shows what it does geometrically: distributivity moves additive charge through
multiplicative charge, and it therefore produces two expansions with the same
operator and different charges.  That observation is the seed of the tearing
discussed in Section~\ref{sec:p0-acs-tearing}.  Mechanical expansion of
expressions, in the tradition of Wu Wen-tsun's mathematics mechanization
\cite{Wu2000MathematicsMechanization}, uses this law as a means of eliminating
the process; here the expansions themselves are the object of study.

\paragraph{Arithmetic expression spaces and arithmetic motion.}
Section~\ref{sec:p0-aes} introduces the geometric object of the series.  An
arithmetic expression space (AES) carries an assignment function, whose value at
a point is the current arithmetic value, and a metric, which measures the cost
of moving.  A \emph{regular} AES is exactly a pair $(g,a)$ on an oriented surface
in which the two arithmetic directions are the two summands of one eikonal
equation, $|\nabla a|_g^2=\mu^2+\lambda^2a^2$
(Definition~\ref{def:regular-aes}); that single identity determines the
canonical oriented frame in which the motions are expressed, and it is what
converts an algebraic choice of operations into a Riemannian structure.  The
four operations then act as \emph{motions}: addition and subtraction move
the value by a constant, multiplication and division scale it, and the motions
that realize them transport the assignment in exactly that way.  The basic
model $\mathfrak E_0$ is the upper half-plane with the invariant metric of the
positive affine group, of curvature $-\lambda^2$; its additive and multiplicative
motions are affine maps of the plane that satisfy an elementary
Baumslag--Solitar-type relation, which says that a multiplicative motion
transports the additive ruler, and its assignment is a Laplace--Beltrami
eigenfunction, $\Delta_{g_{\mu,\lambda}}a=2\lambda^2a$
(Proposition~\ref{prop:laplace-eigenfunction}).  The
chapter also gives the continuous form of the motion, its rectification, and the
first model with a puncture, $\mathfrak E_1$, which is a punctured disc whose
metric extends across the puncture while its assignment does not.  One subsection
(Subsection~\ref{subsec:p0-operation-to-length}) then asks whether a composed
arithmetic word also determines a \emph{length}, and answers in the affine sector:
the multiplicative coordinate is the translation length of the induced motion up to
sign, the additive coordinate is not a function of that motion at all, and the
assignment to lengths is consequently not a homomorphism.

\paragraph{The projective dual.}
Section~\ref{sec:p0-ripples} reads the same operator word in the opposite
direction.  Instead of pushing one input forward, pull an entire output
condition backward; for a fractional linear map the pullback of a standard
horocycle is a line or a circle tangent at the operator's pole, and the family
of such pullbacks is what we call a ripple pencil.  Taken as a whole --- pole,
pulled-back family, and the fixed points of the same matrix --- we call this
dual reading \emph{ripple geometry}.  The name is descriptive and provisional:
the constructions are proved, their interpretation as a geometry intrinsic to
the arithmetic word is not, and Section~\ref{subsec:p0-ripple-status} states
exactly what is and is not claimed.
Sections~\ref{sec:p0-reciprocals} and~\ref{sec:p0-projective-unification}
complete the elementary picture, treating reciprocals, poles, infinity, and
iterative fixed points, and then placing paths, poles, fixed points, and ripple
pencils in one matrix representation.

\paragraph{Commutativization, tearing, and contact.}
Section~\ref{sec:p0-affine-cocycles} computes the two translation coordinates of
an affine history, and Section~\ref{sec:p0-acs-tearing} constructs the
commutativization of the arithmetic motions: keep the total additive and
multiplicative charges of a history, forget the order in which they were
accumulated, and the result is a plane --- the accumulative commutative space,
ACS.  Two histories with the same charge bound a region of that plane, and the
exact value of their order defect is a weighted area of that region.  We read
this as a statement about the AES: the space tears by that amount, where
\emph{tearing} names a defect that is invisible in either motion separately and
becomes an area only in the commutativization (Definition~\ref{def:p0-tearing}).
Section~\ref{sec:p0-contact} gives the same defect a local form.  The three
coordinates (additive direction, multiplicative direction, current value) carry
a contact form whose kernel is a non-integrable horizontal distribution, and the
bracket of the two horizontal fields is the constant $\mu\lambda$ that also
appears as the density of the tearing.  This is the sense in which the contact
structure describes the tearing rather than merely accompanying it: it shows
that no local calibration can make both arithmetic directions straight at once.
Two further readings of the same three-dimensional carrier are proved in that
chapter.  The arithmetic flow is the horizontal lift of an Ehresmann connection
over the direction plane, and the constant $\mu\lambda$ is its curvature
(Proposition~\ref{prop:p0-curvature-form}); and the two quotients of the carrier
--- projecting out the assignment, and quotienting along the Reeb field --- are
Legendre conjugate, so that a fixed-charge comparison and a fixed-state
comparison of the same pair of histories measure one curvature on two dual
sides (Theorem~\ref{thm:legendre-dual-tearing}).

\paragraph{Beyond linear language.}
Section~\ref{sec:p0-beyond-linear} is methodological, and its two propositions
are the technical reason for it.  The three generators of the arithmetic tower,
$A=\partial_a$, $M=a\partial_a$, and $P=a\log a\,\partial_a$ --- translation,
scaling, and exponentiation of the assignment --- do not close: the iterated
brackets $\operatorname{ad}_A^{\,n}(P)$ are the independent fields
$a^{1-n}\partial_a$, so the generated Lie algebra is infinite-dimensional and no
finite-dimensional group carries all its motions
(Proposition~\ref{prop:p0-arithmetic-generators}); and every observable of the
commutativized charges agrees on charge-compatible histories, so no such
observable can see tearing at all
(Proposition~\ref{prop:p0-characters-cannot-see-tearing}).  We therefore use
manifolds, metrics, and Lie groups where they are
proved to apply, and we do not adopt them as the ontology of the subject.  The
chapter records the alternative vocabulary that a companion programme, process
geometry, has begun to develop, together with the exact calibrations in which
that programme meets the laws proved here.  The proposals are labelled as
proposals.

\paragraph{Holed spaces and the language of tearing.}
Section~\ref{sec:p0-holed} develops the punctured models: a
definition of punctured arithmetic expression spaces, an exact computation of
the local shape of a puncture, and a register of six computed witnesses about
punctured configurations, each with its own status.  Their interpretive reading
--- that a hole is where a comparison must be performed --- is stated as a
motivation and not as a theorem, and the list of what the witnesses do not
establish is part of the chapter.

\paragraph{Status boundary.}
Everything proved in this paper is elementary algebra, upper-half-plane
geometry, one-dimensional dynamics, or a contact computation on a
three-dimensional local model.  Ordinary division remains a partial operation
even when its M\"obius continuation is well defined on the projective line.  No
convergence statement about infinite expressions is made beyond explicit
analytic or formal hypotheses.  The paper does not classify sequential trees,
does not develop function theory, and does not classify singular zero sets;
those belong to Paper~I, Paper~II, and Paper~III respectively, and
Section~\ref{sec:p0-interface} records the interfaces.  The migration that gives
this paper its present scope --- the geometric chapters of Paper~I now developed
here --- is recorded in the amendment
\texttt{governance/00b-paper-0-geometric-foundation-amendment.md}.

\paragraph{Finite-type compactification and interfaces.}
Section~\ref{sec:p0-compactification} extends the geometric foundation to
every positive finite puncture count and reconstructs the original AES from
three-ended blocks with full collar contracts.  Theorem~\ref{thm:p0-arbitrary-k-punctures}
is an existence result, not a classification by puncture number.  Proposition~\ref{prop:p0-k4-motion-residue}
shows why an assignment identity need not be a full-state identity.  The
port and program-substitution layer belongs to Paper~IV; Appendix~\ref{app:p0-circle-surgery}
records the precise circle and branched-sheet comparisons motivating this
extension.

\section{Arithmetic Expansions and the Distributive Law}\label{sec:p0-expansion}
Let $K$ be a field and let
\[
  \Omega=\{+,-,\times,/\}
\]
be the ordinary binary arithmetic signature.  Division is partial in the
affine chart: a denominator must be nonzero at the moment at which the
operation is performed.

An arithmetic expression is a planar binary tree.  When its internal vertices
form a single chain, its operations acquire a unique temporal order, and the
expression can be written in two extreme ways: the already-computed subtree may
occupy the first operand slot or the second.  This section fixes that
convention, proves the elementary facts on which every later chapter depends,
and isolates the one algebraic law that relates the two expansions of a common
expression.

\subsection{Chronological comb conventions}

\begin{definition}[Left- and right-expanded one-hole expressions]
\label{def:p0-left-right-combs}
Fix constants $c_1,\ldots,c_n\in K$ and operation labels
$\omega_1,\ldots,\omega_n\in\Omega$.  Starting from the hole $z$, define
recursively
\begin{equation}\label{eq:p0-comb-recursions}
  L_0[z]=z,
  \qquad
  L_k[z]=\omega_k(L_{k-1}[z],c_k),
\end{equation}
\begin{equation}\label{eq:p0-right-comb-recursions}
  R_0[z]=z,
  \qquad
  R_k[z]=\omega_k(c_k,R_{k-1}[z]).
\end{equation}
The expression $L_n$ is a \emph{left-expanded comb}; $R_n$ is a
\emph{right-expanded comb}.  The index $k$ is the evaluation time: the
innermost operation has index $1$ and is evaluated first.
These recursions first define syntax.  Ordinary evaluation is a partial
interpretation of that syntax: a history is admissible at an input only if
every operation is defined at its actual operands, including all intermediate
denominators.
\end{definition}

\begin{convention}[Scope of the words ``left'' and ``right'']
\label{conv:p0-left-right-convention}
Throughout this paper, ``left-expanded'' and ``right-expanded'' refer only to
the recursion \eqref{eq:p0-comb-recursions}--\eqref{eq:p0-right-comb-recursions}:
the active subtree occupies operand slot $(1)$ in the first case and operand
slot $(2)$ in the second.  The index is chronological.  Every later use of the
words must be reducible to \eqref{eq:p0-comb-recursions}--\eqref{eq:p0-right-comb-recursions};
the planar direction in which a tree happens to be drawn is not part of the
convention.
\end{convention}

Thus, in fully parenthesized form,
\[
  L_n[z]
  =\omega_n(\cdots\omega_2(\omega_1(z,c_1),c_2)\cdots,c_n),
\]
whereas
\[
  R_n[z]
  =\omega_n(c_n,\omega_{n-1}(c_{n-1},\cdots\omega_1(c_1,z)\cdots)).
\]
In the first expression the active subtree is the left child at every internal
vertex.  In the second it is the right child.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  op/.style={circle,draw=black!65,fill=blue!7,minimum size=7mm,inner sep=0pt},
  leaf/.style={rectangle,draw=black!45,fill=gray!5,minimum height=6mm,
              minimum width=8mm,inner sep=1pt},
  every node/.style={font=\small}
]
  \node[font=\bfseries] at (-3.2,2.65) {left-expanded};
  \node[op] (l3) at (-3.2,2.0) {$\omega_3$};
  \node[op] (l2) at (-4.0,1.15) {$\omega_2$};
  \node[leaf] (lc3) at (-2.35,1.15) {$c_3$};
  \node[op] (l1) at (-4.75,0.3) {$\omega_1$};
  \node[leaf] (lc2) at (-3.25,0.3) {$c_2$};
  \node[leaf] (lz) at (-5.35,-0.55) {$z$};
  \node[leaf] (lc1) at (-4.15,-0.55) {$c_1$};
  \draw (l3)--(l2); \draw (l3)--(lc3);
  \draw (l2)--(l1); \draw (l2)--(lc2);
  \draw (l1)--(lz); \draw (l1)--(lc1);
  \draw[-{Latex[length=2mm]},very thick,blue!60!black]
    (-5.75,-0.9) .. controls (-5.2,-1.25) and (-3.6,-1.25) .. (-2.8,-0.9)
    node[midway,below,font=\scriptsize] {evaluation follows the left spine outward};

  \node[font=\bfseries] at (3.2,2.65) {right-expanded};
  \node[op] (r3) at (3.2,2.0) {$\omega_3$};
  \node[leaf] (rc3) at (2.35,1.15) {$c_3$};
  \node[op] (r2) at (4.0,1.15) {$\omega_2$};
  \node[leaf] (rc2) at (3.25,0.3) {$c_2$};
  \node[op] (r1) at (4.75,0.3) {$\omega_1$};
  \node[leaf] (rc1) at (4.15,-0.55) {$c_1$};
  \node[leaf] (rz) at (5.35,-0.55) {$z$};
  \draw (r3)--(rc3); \draw (r3)--(r2);
  \draw (r2)--(rc2); \draw (r2)--(r1);
  \draw (r1)--(rc1); \draw (r1)--(rz);
  \draw[-{Latex[length=2mm]},very thick,orange!75!black]
    (5.75,-0.9) .. controls (5.2,-1.25) and (3.6,-1.25) .. (2.8,-0.9)
    node[midway,below,font=\scriptsize] {evaluation follows the right spine outward};
\end{tikzpicture}
\caption{The two pure combs under the chronological indexing convention.
Both have one chain of internal dependencies; the active subtree occupies
opposite operand slots.}
\label{fig:p0-two-combs}
\end{figure}

\begin{proposition}[Unique internal order]
\label{prop:p0-combs-unique-order}
Every finite left- or right-expanded comb has a unique legal order of internal
evaluation, namely the chronological order $1,2,\ldots,n$.
\end{proposition}

\begin{proof}
At stage $k$, the only internal child of the $k$th vertex is the subtree formed
at stage $k-1$; the other child is the leaf $c_k$.  Hence the internal vertices
form one dependency chain
\[
  v_1<v_2<\cdots<v_n.
\]
A finite chain has a unique linear extension.
\end{proof}

This proposition is deliberately weaker than the full sequential-tree
classification of Paper~I.  Here the combs are given by explicit grammars;
Paper~I proves intrinsically that every binary expression tree with a unique
internal evaluation order has one such spine after operand slots are recorded.

\subsection{One-hole sections and opposite operations}

For $\omega\in\Omega$ and $c\in K$, write
\[
  C^{(1)}_{\omega,c}[z]=\omega(z,c),
  \qquad
  C^{(2)}_{\omega,c}[z]=\omega(c,z).
\]
Then $L_n$ is a chronological word of pure slot-$(1)$ sections and $R_n$ a
word of pure slot-$(2)$ sections.

Define the opposite binary operation by
\[
  \omega^{\mathrm{op}}(u,v):=\omega(v,u).
\]

\begin{proposition}[Comb opposition]
\label{prop:p0-comb-opposition}
With chronological indexing, a right-expanded comb for operations
$\omega_1,\ldots,\omega_n$ is exactly a left-expanded comb for the opposite
operations:
\[
  R_k[z]
  =\omega_k^{\mathrm{op}}(R_{k-1}[z],c_k).
\]
Consequently, the two comb grammars are isomorphic after replacing every
operation by its opposite and exchanging the operand slots.  Their planar
trees retain those slots.  For commutative operations with symmetric domains,
their partial operator interpretations agree; this does not identify the
planar trees or the marked histories.
\end{proposition}

\begin{proof}
By definition,
\[
  \omega_k(c_k,R_{k-1}[z])
  =\omega_k^{\mathrm{op}}(R_{k-1}[z],c_k).
\]
Apply this identity at every stage.  If $\omega_k$ is commutative, then
$\omega_k^{\mathrm{op}}=\omega_k$ as partial operations, including their
domains.  Interchanging the slots is the corresponding mirror of the
planar comb.  It changes syntax even when it preserves the interpreted map.
\end{proof}

The result is combinatorial, not an assertion that the two arithmetic maps are
always equal.  Their elementary one-hole maps are:

\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lll}
\toprule
Operation & active value in slot $(1)$ & active value in slot $(2)$ \\
\midrule
addition & $z+c$ & $c+z=z+c$ \\
subtraction & $z-c$ & $c-z$ \\
multiplication & $cz$ & $cz$ \\
division & $z/c$ & $c/z$ \\
\bottomrule
\end{tabular}
\end{center}

The first-slot division $z/c$ is defined on all of $K$ if $c\ne0$ and
nowhere if $c=0$.  Second-slot division $c/z$ has ordinary domain
$K\setminus\{0\}$ for every $c$, including $c=0$: cancelling a zero
numerator does not restore the missing input.  Every division guard belongs
to the original history.  A later simplification or multiplication by zero
cannot make an earlier undefined division admissible.

All first-slot maps other than division are affine self-maps; first-slot
division is affine when its constant denominator is nonzero.  An affine
self-map $az+b$ belongs to the affine \emph{group} only when $a\ne0$.
Thus multiplication by zero is a permitted arithmetic expression and a
constant affine self-map, but not an invertible affine motion.  Second-slot
subtraction has multiplier $-1\ne0$ in any field.  For $c\ne0$,
second-slot division has an invertible projective continuation with pole
$0$; it sends $0$ to $\infty$ and $\infty$ to $0$.  When $c=0$, the
ordinary partial map is zero on its domain and has no invertible
M\"obius continuation.  The projective statement does not declare an
ordinary division by zero admissible.

\begin{corollary}[Where the algebraic symmetry breaks]
\label{cor:p0-affine-projective-break}
If the operation alphabet is restricted to $+$ and $\times$, pure left and
pure right expansion have the same one-hole operator algebra of affine
self-maps.  Restricting multiplicative constants to be nonzero gives affine
group elements; addition and subtraction preserve this group boundary.
First-slot division with nonzero constant denominator also remains inside
that group.  Once second-slot division $c/z$ with $c\ne0$ is admitted
and projectively continued, the right-expanded language leaves the affine
stabilizer of infinity.  It contains inversion itself when $c=1$ is allowed.
\end{corollary}

\begin{proof}
The first two assertions follow from the table.  For $c\ne0$,
\[
  \frac{c}{z}=D_c\circ J(z),
  \qquad D_c(z)=cz,\quad J(z)=\frac1z.
\]
The map $J$ exchanges $0$ and $\infty$, so it does not stabilize infinity.
In homogeneous coordinates the same transformation is
\[
  [X:Y]\longmapsto[cY:X],
  \qquad
  \begin{pmatrix}0&c\\1&0\end{pmatrix},
  \qquad \det=-c\ne0.
\]
For $c=0$, the representative $(0,1)$ is sent to $(0,0)$, so no
projective transformation is defined by this matrix.  The nonzero condition
is therefore necessary.  The non-affine assertion concerns this projective
transformation, not interpolation of its values on a finite subset of $K$.
\end{proof}

\subsection{The distributive law as an expansion rewrite}
\label{subsec:p0-distributivity}

Two different expansions may induce the same arithmetic operator.  The law used
here to relate two such expansions is distributivity, and it is worth isolating
because every later chapter compares expansions that share an operator or a
value.  Other ring identities (associativity, the unit laws) also relate
expansions with a common operator; what is special about distributivity is that
it moves an additive step across a multiplicative one, which is why it, and not
the others, produces the charge transport computed in
Example~\ref{ex:p0-distributive-charge-transport}.

\begin{definition}[Distributive expansion]
\label{def:p0-distributive-expansion}
Let $p,k\in K$.  The \emph{distributive expansion} of the two-step slot-$(1)$
word
\begin{equation}\label{eq:p0-distributive-expansion}
  z\;\longmapsto\;k(z+p)=(kz+kp)
\end{equation}
is the slot-$(1)$ word obtained by reading the right-hand side as a multiplication
followed by a translation:
\[
  z\;\longmapsto\;kz\;\longmapsto\;kz+kp .
\]
The two words have the same length, the same operation alphabet, and the same
induced operator $z\mapsto kz+kp$ on $K$.  Their marked chronological data
are respectively
\[
  ((+,1,p),(\times,1,k)),
  \qquad
  ((\times,1,k),(+,1,kp)),
\]
where the middle entry records the active operand slot.  Forgetting operation
labels and slots gives the \emph{chronological scalar projection}
$(p,k)$ and $(k,kp)$.  This projection is not a complete marked history;
it also differs from grouping constants by their additive or multiplicative
role.  A zero multiplicative constant is allowed here as arithmetic data,
without making the associated constant map an affine group element.
\end{definition}

\begin{proposition}[Distributivity is operator-preserving and expansion-changing]
\label{prop:p0-distributive-operator-identity}
For all $p,k\in K$ the induced operators of the two words in
\eqref{eq:p0-distributive-expansion} agree:
\begin{equation}\label{eq:p0-distributive-identity}
  \bigl(z\mapsto z+p\bigr)\ \text{followed by}\ \bigl(z\mapsto kz\bigr)
  \;=\;
  \bigl(z\mapsto kz\bigr)\ \text{followed by}\ \bigl(z\mapsto z+kp\bigr).
\end{equation}
The two marked words are distinct for every $p,k$, since their first
operation labels differ.  Their chronological scalar projections coincide
precisely when
\[
  (p,k)=(0,0)\quad\text{or}\quad(p,k)=(1,1).
\]
In particular, if $p\ne0$ and $k\ne1$, then the two expansions share their
operator and differ even after projecting to chronological scalar data.
\end{proposition}

\begin{proof}
Both sides send $z$ to $kz+kp$, which is the distributive law in $K$.
Marked-word equality would require $+=\times$ at the first position in the
operation signature, which is impossible, independently of any accidental
equality of interpreted maps over a particular field.  Equality of the
scalar projections requires $p=k$ and $k=kp$.  If $k=0$, the first condition
gives $p=0$.  If $k\ne0$, cancellation in $k\cdot1=k\cdot p$ gives
$p=1$, and then $k=1$.  Conversely both listed pairs satisfy the two
equations.  The final assertion excludes both cases.  Thus operator
equality, scalar-projection equality and marked-history equality are
separate judgments.
\end{proof}

\begin{example}[Distributivity transports the additive charge]
\label{ex:p0-distributive-charge-transport}
Take $K=\mathbb R$, $p=1$, $k=e^{q}$ with $q\ne0$, and compare the two words
of Proposition~\ref{prop:p0-distributive-operator-identity}.  Both induce
$z\mapsto e^{q}z+e^{q}$.  Their accumulated charges, in the sense fixed in
Section~\ref{sec:p0-acs-tearing}, are
\[
  (A,M)=(1,q)
  \qquad\text{and}\qquad
  (A,M)=(e^{q},q).
\]
The multiplicative charge is the same because the two words differ only in
where the additive step is performed; the additive charge differs by exactly
the scale $e^{q}$ that separates the two positions.  In the notation of
Definition~\ref{def:acs}, the weighted integrals agree,
\[
  \int_{C_{\gamma}}e^{-M}\dd A
  =1\cdot e^{0}=1,
  \qquad
  \int_{C_{\delta}}e^{-M}\dd A
  =e^{q}\cdot e^{-q}=1,
\]
so that Proposition~\ref{prop:acs-evaluation} returns the common value
$e^{q}(x+1)$ along both charge paths.
\end{example}

The two histories of Example~\ref{ex:p0-distributive-charge-transport} share
their motion and differ in their charge.  The difference is an instance of the
transport elements of Theorem~\ref{thm:p0-descent}: the chronological word of
$\gamma$ followed by the inverse of $\delta$ evaluates to the identity motion
while carrying additive charge $p(1-e^{q})$, which is the general phenomenon
that section names and measures.

Example~\ref{ex:p0-distributive-charge-transport} is the elementary core of the
later discussion of tearing.  Distributivity does not merely reorganize
symbols: it moves additive charge through multiplicative charge, and the moved
amount is exactly the scale accumulated in between.  An algebraic identity of
operators therefore becomes a statement about two different charge histories.

\begin{remark}[Where expansion stops]
\label{rem:p0-expansion-boundary}
Distributivity is a law of the ring $(\times,+)$ and not a universal law of the
whole signature $\Omega$.  Its analogues for the two remaining operations
behave differently, and the difference is instructive.

\begin{enumerate}
  \item For slot-$(2)$ subtraction,
  \[
    (c-z)k=kc-kz=(-k)z+kc .
  \]
  This is the distributive law again, and the transported constant is $kc$;
  the resulting one-hole map is still affine, but its multiplier is $-k$.
  Expansion therefore remains inside the affine self-maps; its map belongs
  to the affine group when $k\ne0$.

  \item For slot-$(2)$ division,
  \[
    \frac{c}{z}\,k=\frac{kc}{z},
    \qquad z\ne0 .
  \]
  This is an identity of partial functions, not an expansion: the right-hand
  side has the original excluded input $z=0$, even if $kc=0$.  If $kc\ne0$,
  its projective continuation is inversion followed by an invertible scaling,
  outside the affine group.  If $kc=0$, it is a constant partial map with
  the same excluded input, not an invertible projective generator.  It is
  already an ordinary slot-$(2)$ comb; what requires a generator outside the
  affine group is the non-degenerate projective continuation.
\end{enumerate}

Consequently the invertible expansion calculus of this section is an affine
calculus, and the non-degenerate projective step $c/z$, $c\ne0$, is
where that group boundary ends.  Section~\ref{sec:p0-ripples}
reads that step contravariantly instead, as a condition on outputs rather than
a motion of the value.
\end{remark}

\subsection{Expansion and mechanical computation}

The distributive law is what makes mechanical expansion possible at all.  A
symbolic engine that reduces a polynomial expression to a normal form does so
by distributing products over sums and collecting like terms; this is the
algebraic core of the mechanization of mathematics, whose systematic programme
was set out by Wu Wen-tsun \cite{Wu2000MathematicsMechanization}.  In that
tradition expansion is a means: the process is eliminated in favour of a
canonical object, and the mechanical content is transferred to an algorithm
acting on that object.

The present paper keeps the expansions.  What
Example~\ref{ex:p0-distributive-charge-transport} shows is that the expansions
which distributivity relates are distinguishable objects: they carry different
one-hole words, different intermediate values, and different charges, while
sharing one operator and one endpoint.  This is the sense in which AEG studies
process rather than result.  The value of an expression is one coordinate of
its expansions, not the object itself; the geometry developed in the following
sections is the geometry of the expansions.

\subsection{Point propagation and condition propagation}

The same one-hole word supports two elementary readings.  Given maps
$F_1,\ldots,F_n$ and a point $z_0$, the prefix operators
\[
  G_k=F_k\circ\cdots\circ F_1
\]
push the point forward:
\[
  z_k=G_k(z_0).
\]
This is the \emph{point propagation} used for paths.
For ordinary partial maps, put $D_0=K$ and $G_0=\id$, and recursively set
\[
  D_k=\{z\in D_{k-1}:G_{k-1}(z)\in\operatorname{dom}F_k\}.
\]
Then $G_k$ is evaluated only on $D_k$.  This prefix-domain rule retains
every original division condition even when a simplified final formula has
a larger natural domain.

Alternatively, given a family of output level sets $\{\Sigma_t\}$, the same
prefix operator pulls each level set back:
\[
  \Sigma_{k,t}=G_k^{-1}(\Sigma_t).
\]
For partial maps this means
$\Sigma_{k,t}=\{z\in D_k:G_k(z)\in\Sigma_t\}$; it is an inverse
image, not a claim that $G_k$ has an inverse function.
This is \emph{condition propagation}.  It is contravariant: an outer condition
is transported toward the input by inverse image.  Sections~\ref{sec:p0-aes}
and~\ref{sec:p0-ripples} show that the first reading yields a path in a space of
arithmetic motions, while the second yields what we shall call ripple geometry.

\subsection{Evaluable expressions and effective presentations}
\label{subsec:p0-evaluation-effectivity}

The early formulation of AEG began with rational arithmetic and explicitly
restricted its subsequent discussion to \emph{evaluable expressions}
\cite{Yuan2022AEGEvaluableExpressions}.  A later foundational question connected
this restriction with the difficulty of deciding whether a real expression
has a value \cite{Yuan2023AEGFoundationalProblem}.  The distinction matters:
defining an expression, defining its partial interpretation, computing its
value, and deciding its admissibility are different tasks.

\begin{definition}[Evaluability at an input]
\label{def:p0-evaluable-expression}
For a finite one-hole arithmetic expression $e[z]$ over $K$, let $D_e\subseteq K$
be the set of inputs at which every node admits ordinary arithmetic
evaluation, including every intermediate division guard.  Write
\[
  \nu_e:D_e\longrightarrow K
\]
for that evaluation.  The expression is \emph{evaluable at $x$} precisely when
$x\in D_e$.  A closed expression is \emph{evaluable} when its entire recursive
evaluation is defined.  These are semantic conditions on an already generated
syntax tree; they do not assert the existence of a decision procedure.
\end{definition}

For a comb, $D_e$ is exactly the final prefix domain defined above.  A
syntactically well-formed tree may have an empty domain: the expression
$z/0$ is one example.  This is partiality of evaluation, rather than failure
of the tree grammar or incompleteness of a proof system.  Alternatively, one
may require evidence of defined operands and a nonzero denominator in the
formation rule for division; such a rule defines a language of certified
evaluable expressions.  Checking supplied evidence and automatically finding
it remain separate tasks.

\begin{example}[A cancelled reciprocal retains its excluded input]
\label{ex:p0-cancelled-reciprocal-domain}
Let $e[z]=1/(1/z)$.  Its first reciprocal requires $z\ne0$; for such $z$, the
value $1/z$ is nonzero, so the second reciprocal is defined and returns $z$.
Thus
\[
  D_e=K\setminus\{0\},\qquad \nu_e(z)=z\quad(z\in D_e).
\]
The expression $z$ itself has domain $K$.  The two expressions agree on $D_e$
but do not define the same partial map.  Recording the pair $(D_e,\nu_e)$
preserves this difference after algebraic cancellation.  The missing input is
not a pole of the simplified identity function.  Composing the two projective
reciprocals instead permits an intermediate infinity and gives the identity
on $\mathbb P^1(K)$; that is a different interpretation, not an ordinary
evaluation at zero.  Neither exclusion by itself asserts a singularity of
the regular AES structure introduced in the next section.
\end{example}

The choice $K=\mathbb Q$ supplies a useful effective starting point when
constants and inputs are given as integer fractions with nonzero
denominators.  With unbounded exact integer arithmetic, evaluation of a finite
closed tree, or of a finite tree at a supplied rational input, terminates with
either a rational value or a division-by-zero failure: there are finitely many
nodes, and each arithmetic operation and zero test is effective.  This does
not give every syntax tree a value.  A bounded implementation must also
distinguish a resource refusal from arithmetic undefinedness.

The rational carrier is being used here for its effective presentation,
not for a discrete topology: $\mathbb Q$ is not discrete in the topology
inherited from $\mathbb R$.  The algebraic definitions of this section allow
an arbitrary field $K$ without an effective presentation; finite notation
cannot, however, name every real constant over a fixed finite alphabet.
The real geometric models impose their own smoothness hypotheses.  Passing
to such a model supplies neither exact numerical algorithms nor a general
test for admissibility.

Richardson's theorem concerns decision problems in a richer function
language.  With rational constants, $\pi$, $\log 2$, the variable, exponential
and sine, closed under addition, subtraction, multiplication and composition,
the existence of a negative value is undecidable; adding absolute value also
makes functional identity with zero undecidable
\cite{Richardson1968UndecidableProblems}.  This is not a prohibition on
defining real expressions, nor a theorem that every language of closed real
constants has undecidable zero tests.  The signature, presentation and
question must be specified before transferring such an obstruction.

Adva develops the finite construction viewpoint by retaining typed program
structure and construction history, and separating exact structural checks
from later numerical observations \cite{Yuan2026AdvaProgramProcessCore}.
The rational examples above explain one effective starting point for that
viewpoint.  Finite syntax and checkable evidence do not entail that every
semantic question is decidable, and a bounded checker does not replace the
continuous geometry.  Keeping domains and histories explicit allows these
discrete constructions and continuous interpretations to be studied together.

\section{Arithmetic Expression Spaces and Arithmetic Motion}\label{sec:p0-aes}
This section introduces the geometric object of the whole series.  An arithmetic
expression space is a space together with an assignment function and a metric on
which the four arithmetic operations act as \emph{motions}: each elementary
operation moves the current arithmetic value, and the effect of that motion on
points is part of the structure.  We give the axioms, the canonical frame they
determine, the basic hyperbolic model, the four elementary motions, the point
paths they generate, and the continuous form of the same motion.

\subsection{Arithmetic motions}

Let $M$ be a smooth surface with a Riemannian metric $g$, and let
\[
  a:M\longrightarrow\mathbb R
\]
be a smooth function, called the \emph{assignment}: $a(p)$ is the arithmetic
value carried at the point $p$.  An arithmetic operation is to be realized as a
motion of $M$ whose effect on $a$ is that operation.  For instance, adding a
constant $s$ should be a map $\mathsf X_s$ with
\[
  a\circ\mathsf X_s=a+s,
\]
and scaling by a positive constant $k$ should be a map $\mathsf Y_k$ with
$a\circ\mathsf Y_k=ka$.  Two things are deliberately kept apart.

\begin{enumerate}
  \item The \emph{motions} record arithmetic propagation.  They are required to
  transport the assignment in a prescribed way, and they need not preserve the
  metric.
  \item The \emph{metric} measures the infinitesimal cost of moving.  It is part
  of the structure, and the axioms below constrain it through the assignment.
\end{enumerate}

The elementary model of Section~\ref{subsec:p0-basic-model} makes both visible at
once: its additive and multiplicative motions are affine maps of the upper
half-plane, and the metric is the invariant hyperbolic metric of the positive
affine group.

\subsection{Regular arithmetic expression spaces}

\begin{definition}[Regular arithmetic expression space]\label{def:regular-aes}
A \emph{regular arithmetic expression space}, or regular AES, is a tuple
\[
 \mathfrak E=(M,g,a;\mu,\lambda)
\]
such that $M$ is an oriented smooth surface, possibly with boundary, $g$ is a smooth Riemannian
metric, $a\in C^\infty(M,\mathbb R)$, $\mu\in\mathbb R\setminus\{0\}$,
$\lambda\in\mathbb R$, and
\begin{equation}\label{eq:regular-aes-eikonal}
 |\nabla a|_g^2=\mu^2+\lambda^2a^2
\end{equation}
everywhere on $M$.  The function $a$ is called the
\emph{assignment function}.
\end{definition}

The metric in Definition~\ref{def:regular-aes} is part of the structure.
Equation~\eqref{eq:regular-aes-eikonal} is therefore an eikonal equation on a
specified Riemannian surface, not a metric-free identity.  Its right-hand side
records the two arithmetic directions: the constant term $\mu^2$ is the
additive intensity and the assignment term $\lambda^2a^2$ the multiplicative
one.

Let $J$ denote rotation by $+\pi/2$ in the oriented tangent planes.  Since
$\mu\ne0$, the quantity
\[
 q=\sqrt{\mu^2+\lambda^2a^2}
\]
is everywhere positive.  The next proposition shows that the eikonal definition
contains exactly the oriented orthonormal directional data used in the flow
equation.

\begin{proposition}[Canonical arithmetic frame]\label{prop:canonical-arithmetic-frame}
For an oriented Riemannian surface $(M,g)$, a smooth function $a$, and
constants $\mu\ne0$ and $\lambda$, the following are equivalent.
\begin{enumerate}
\item The eikonal identity \eqref{eq:regular-aes-eikonal} holds.
\item There is a unique positively oriented orthonormal frame
      $(X_u,X_v)$ satisfying
      \begin{equation}\label{eq:arithmetic-frame-derivatives}
       X_u a=\mu,
       \qquad
       X_v a=\lambda a.
      \end{equation}
\end{enumerate}
When these conditions hold, put $E_a=\nabla a/q$.  The frame is
\begin{equation}\label{eq:explicit-arithmetic-frame}
 \boxed{
 \begin{aligned}
 X_u&=\frac{\mu}{q}E_a-\frac{\lambda a}{q}J E_a,\\
 X_v&=\frac{\lambda a}{q}E_a+\frac{\mu}{q}J E_a.
 \end{aligned}}
\end{equation}
\end{proposition}

\begin{proof}
Assume the eikonal identity.  Then $|\nabla a|=q>0$, so $E_a$ and $JE_a$ form a
smooth positively oriented orthonormal frame.  The coefficient matrix in
\eqref{eq:explicit-arithmetic-frame} is
\[
 \frac1q
 \begin{pmatrix}
  \mu&\lambda a\\
  -\lambda a&\mu
 \end{pmatrix},
\]
whose columns are orthonormal and whose determinant is one.  Hence
$(X_u,X_v)$ is positively oriented and orthonormal.  Since
$da(E_a)=q$ and $da(JE_a)=0$, the two identities in
\eqref{eq:arithmetic-frame-derivatives} follow.

For uniqueness, write any positively oriented orthonormal frame in the form
\[
 X_u=cE_a+sJE_a,
 \qquad
 X_v=-sE_a+cJE_a,
 \qquad c^2+s^2=1.
\]
The two directional identities force $qc=\mu$ and $-qs=\lambda a$.
Thus $c=\mu/q$ and $s=-\lambda a/q$, which gives
\eqref{eq:explicit-arithmetic-frame}.

Conversely, if an orthonormal frame satisfies
\eqref{eq:arithmetic-frame-derivatives}, then
\[
 |\nabla a|^2=(X_u a)^2+(X_v a)^2
 =\mu^2+\lambda^2a^2.
\]
\end{proof}

The frame is generally non-coordinate.  Applying its bracket to the assignment
function gives
\begin{equation}\label{eq:arithmetic-frame-bracket-on-a}
 [X_u,X_v]a
 =X_u(\lambda a)-X_v(\mu)
 =\mu\lambda.
\end{equation}
Thus, when $\lambda\ne0$, the fields cannot commute.  If
$(\eta^u,\eta^v)$ is their dual coframe, the valid intrinsic Pfaffian statement
is
\[
 da=\mu\,\eta^u+\lambda a\,\eta^v;
\]
the one-forms $\eta^u,\eta^v$ are not presumed exact.  Equation
\eqref{eq:arithmetic-frame-bracket-on-a} is the first appearance of a quantity
that returns in Sections~\ref{sec:p0-acs-tearing} and~\ref{sec:p0-contact}: the
additive direction changes the multiplicative datum by $\mu\lambda$ per unit
area of the arithmetic frame.

\subsection{The basic hyperbolic model}
\label{subsec:p0-basic-model}

Let
\[
 \mathbb H^2=\{(x,y)\in\mathbb R^2:y>0\}
\]
with its standard orientation, and fix $\mu,\lambda>0$.  Put
\begin{equation}\label{eq:p0-e0-data}
 g_{\mu,\lambda}
 =\frac1{y^2}
  \left(\frac{\dd x^2}{\mu^2}
       +\frac{\dd y^2}{\lambda^2}\right),
 \qquad
 a(x,y)=-\frac{x}{y},
\end{equation}
and record the assignment separately, since every later computation refers to
it:
\begin{equation}\label{eq:basic-hyperbolic-assignment}
 a(x,y)=-\frac{x}{y}.
\end{equation}
We call
\[
 \mathfrak E_0(\mu,\lambda)=(\mathbb H^2,g_{\mu,\lambda},a;\mu,\lambda)
\]
the \emph{basic hyperbolic model}.  In earlier drafts of the series and in
Paper~I this model was written $\mathfrak E_{\mathrm{hyp}}(\mu,\lambda)$; the
identification is stated once, here, and the letter $\mathfrak E_0$ is used
from now on (see also Subsection~\ref{subsec:p0-model-names}).

The metric admits the group-theoretic description that explains why addition
and multiplication are the natural motions.  Write
\[
 G=\operatorname{Aff}^{+}(1,\mathbb R)
   =\{(x,y):x\in\mathbb R,\ y>0\}
\]
with multiplication
\begin{equation}\label{eq:positive-affine-group-law}
 (x,y)(x',y')=(x+yx',yy').
\end{equation}
The element $(x,y)$ represents the affine map $t\mapsto x+yt$.  Left
translation by $(x_0,y_0)$ is
\[
 L_{(x_0,y_0)}(x,y)=(x_0+y_0x,y_0y).
\]
For fixed $\mu,\lambda>0$, consider the left-invariant vector fields
\begin{equation}\label{eq:hyperbolic-arithmetic-frame}
 X_u=-\mu y\,\partial_x,
 \qquad
 X_v=-\lambda y\,\partial_y .
\end{equation}
Both signs are chosen so that the frame is positively oriented for
$dx\wedge dy$ and has the action on the assignment stated below.

\begin{proposition}[Invariant affine metric]\label{prop:invariant-affine-metric}
The Riemannian metric for which the frame
\eqref{eq:hyperbolic-arithmetic-frame} is orthonormal is
\begin{equation}\label{eq:hyperbolic-aes-metric}
 g_{\mu,\lambda}
 =\frac1{y^2}
  \left(\frac{dx^2}{\mu^2}+\frac{dy^2}{\lambda^2}\right).
\end{equation}
It is invariant under every left translation of $G$.
\end{proposition}

\begin{proof}
The coframe dual to $(X_u,X_v)$ is
\[
 -\frac{dx}{\mu y},
 \qquad
 -\frac{dy}{\lambda y},
\]
whose sum of squares is \eqref{eq:hyperbolic-aes-metric}.  Under
$L_{(x_0,y_0)}$, one has
\[
 x\longmapsto x_0+y_0x,\qquad
 y\longmapsto y_0y,\qquad
 dx\longmapsto y_0dx,\qquad
 dy\longmapsto y_0dy.
\]
Substitution in \eqref{eq:hyperbolic-aes-metric} shows
$L_{(x_0,y_0)}^*g_{\mu,\lambda}=g_{\mu,\lambda}$.
\end{proof}

\begin{theorem}[Basic hyperbolic AES]\label{thm:basic-hyperbolic-aes}
For every $\mu,\lambda>0$, the tuple
\[
 \mathfrak E_0(\mu,\lambda)
 =(\mathbb H^2,g_{\mu,\lambda},a;\mu,\lambda)
\]
is a regular arithmetic expression space.  Its canonical arithmetic frame is
the left-invariant frame \eqref{eq:hyperbolic-arithmetic-frame}.  Moreover,
$(\mathbb H^2,g_{\mu,\lambda})$ is complete and has constant Gaussian
curvature
\[
 K=-\lambda^2.
\]
\end{theorem}

\begin{proof}
Direct differentiation gives
\[
 a_x=-\frac1y,
 \qquad
 a_y=\frac{x}{y^2}=-\frac ay.
\]
Therefore the frame \eqref{eq:hyperbolic-arithmetic-frame} satisfies
\[
 X_u a=\mu,
 \qquad
 X_v a=\lambda a.
\]
It is positively oriented and orthonormal by
Proposition~\ref{prop:invariant-affine-metric}, and the frame equivalence of
Proposition~\ref{prop:canonical-arithmetic-frame} proves the regular-AES
identity.  Equivalently, using
\[
 g_{\mu,\lambda}^{-1}
 =\mu^2y^2\,\partial_x\otimes\partial_x
  +\lambda^2y^2\,\partial_y\otimes\partial_y,
\]
one obtains directly
\[
 |\nabla a|_{g_{\mu,\lambda}}^2
 =\mu^2y^2a_x^2+\lambda^2y^2a_y^2
 =\mu^2+\lambda^2a^2.
\]

For completeness and curvature, introduce the global coordinate
\[
 X=\frac{\lambda}{\mu}x.
\]
Then
\begin{equation}\label{eq:scaled-standard-hyperbolic-metric}
 g_{\mu,\lambda}
 =\frac1{\lambda^2}\frac{dX^2+dy^2}{y^2}.
\end{equation}
The metric in parentheses is the complete standard upper-half-plane metric of
curvature $-1$.  Multiplication of a Riemannian metric by
$\lambda^{-2}$ preserves completeness and multiplies Gaussian curvature by
$\lambda^2$.  Hence $g_{\mu,\lambda}$ is complete and has curvature
$-\lambda^2$.
\end{proof}

The parameters have different geometric roles.  The change
$X=(\lambda/\mu)x$ removes $\mu$ from the metric, so $\mu$ fixes the
additive normalization of the assignment frame.  The parameter $\lambda$
sets the curvature scale.  No uniqueness claim for regular AESs follows from
this normalization.

\paragraph{Horocyclic coordinates and assignment contours.}
Set $y=e^{\lambda v}$ and $u=x$.  Then
\begin{equation}\label{eq:horocyclic-affine-coordinates}
 g_{\mu,\lambda}
 =e^{-2\lambda v}\frac{du^2}{\mu^2}+dv^2,
 \qquad
 a(u,v)=-u e^{-\lambda v}.
\end{equation}
The curves $y=\mathrm{constant}$ are horocycles based at the ideal point
$\infty$, and the vertical lines $x=\mathrm{constant}$ are their
orthogonal geodesics.  The assignment contour of value $c$ is
\[
 a^{-1}(c)=\{x=-cy,\ y>0\}.
\]
In particular, the zero locus in this model is the vertical geodesic
$\{x=0,\ y>0\}$.

\paragraph{The Laplace eigenfunction.}
We use the divergence-of-gradient sign convention
\begin{equation}\label{eq:laplacian-sign-convention}
 \Delta_g f
 =\frac1{\sqrt{\det g}}\,
  \partial_i\!\left(\sqrt{\det g}\,g^{ij}\partial_jf\right).
\end{equation}

\begin{proposition}[Laplace eigenfunction]\label{prop:laplace-eigenfunction}
The assignment function of the basic hyperbolic AES satisfies
\begin{equation}\label{eq:hyperbolic-assignment-laplacian}
 \Delta_{g_{\mu,\lambda}}a=2\lambda^2a.
\end{equation}
\end{proposition}

\begin{proof}
Since
\[
 \sqrt{\det g_{\mu,\lambda}}=\frac1{\mu\lambda y^2},
\]
the products
$\sqrt{\det g}\,g^{xx}=\mu/\lambda$ and
$\sqrt{\det g}\,g^{yy}=\lambda/\mu$ are constant.  Thus
\[
 \Delta_{g_{\mu,\lambda}}f
 =\mu^2y^2 f_{xx}+\lambda^2y^2 f_{yy}.
\]
For $a=-x/y$, one has $a_{xx}=0$ and
$a_{yy}=-2x/y^3=2a/y^2$.  Substitution gives
\eqref{eq:hyperbolic-assignment-laplacian}.
\end{proof}

\subsection{The four operations as motions}

On the basic model, define for $s\in\mathbb R$ and $k>0$
\begin{equation}\label{eq:p0-grid-moves}
  \mathsf X_s(x,y)=(x-sy,y),
  \qquad
  \mathsf Y_k(x,y)=\left(x,\frac yk\right).
\end{equation}

\begin{proposition}[Arithmetic action on the assignment]
\label{prop:p0-grid-assignment-action}
The maps in \eqref{eq:p0-grid-moves} satisfy
\[
  a\circ\mathsf X_s=a+s,
  \qquad
  a\circ\mathsf Y_k=ka.
\]
Consequently, translation and positive scaling of the current arithmetic value
can be represented by motions of points in $\mathfrak E_0$.
\end{proposition}

\begin{proof}
Direct substitution gives
\[
  a(x-sy,y)=-\frac{x-sy}{y}=a(x,y)+s,
\]
and
\[
  a\left(x,\frac yk\right)
  =-\frac{x}{y/k}=k a(x,y).
\]
\end{proof}

These transformations are assignment-compatible; they are not generally
isometries of $g_{\mu,\lambda}$.  The distinction is the one announced in
Subsection~\ref{subsec:p0-basic-model}: the motions record arithmetic
propagation, whereas the metric measures its infinitesimal geometry.

The remaining two operations are obtained from the same two families and a
reflection.

\begin{warning}[The motions are partial]
\label{warn:p0-partial-motions}
The maps below are defined only where the arithmetic value stays in the range
carried by the model, and they are not asserted to form a global group action
even there.  Concretely: the scaling motion $\mathsf Y_k$ is defined for $k>0$
and moves the assignment from $a$ to $ka$, so a word whose intermediate values
leave the range of $a$ on $M$ has no realization on $M$; a model whose
assignment misses a half-axis, such as the punctured model
$\mathfrak E_1$ of Example~\ref{ex:p0-e1-model}, cannot carry globally the
motions that would move the value into the missing half-axis; and a motion of a
punctured model may run into a puncture, as
Section~\ref{sec:p0-holed} records.  Only the basic model
$\mathfrak E_0$ carries the two affine motions globally, and only there do they
generate the full positive affine group action.  Everywhere else ``the four
operations act as motions'' means: each operation is realized by a locally
defined map wherever its assignment condition holds.
\end{warning}

\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lll}
\toprule
operation & motion of $\mathfrak E_0$ & effect on $a$ \\
\midrule
addition of $s$ & $\mathsf X_s$ & $a\mapsto a+s$ \\
subtraction of $s$ & $\mathsf X_{-s}$ & $a\mapsto a-s$ \\
multiplication by $k>0$ & $\mathsf Y_k$ & $a\mapsto ka$ \\
division by $k>0$ & $\mathsf Y_{1/k}$ & $a\mapsto a/k$ \\
reflection (sign change) & $(x,y)\mapsto(-x,y)$ & $a\mapsto -a$ \\
\bottomrule
\end{tabular}
\end{center}

Subtraction is thus the inverse of the additive motion, and division by a
nonzero constant is the inverse of the multiplicative motion.  The reflection is
not by itself one of the four operations; it appears because the assignment of
the model is signed, and it is the elementary instance of the second-slot
subtraction $c-z$ of Section~\ref{sec:p0-expansion}.  Multiplying by a negative
constant is realized as the reflection composed with a positive scaling; the
model therefore carries every nonzero affine multiplier of a real history, while
the \emph{positive} scalings are the motions that stay in the identity component and
are the ones used in the grid, in the flow, and in the ACS.  Over a general field
the affine cocycles of Section~\ref{sec:p0-affine-cocycles} again allow every
nonzero multiplier, and the analytic statements of this paper are made over the
positive component.

For an integer $m\ge2$, the two moves satisfy the exact relation
\begin{equation}\label{eq:p0-bs-relation}
  \mathsf Y_m^{-1}\circ\mathsf X_s^m\circ\mathsf Y_m
  =\mathsf X_s.
\end{equation}
Indeed, $\mathsf X_s^m=\mathsf X_{ms}$, and conjugation by $\mathsf Y_m$
divides the additive displacement by $m$.  Equation
\eqref{eq:p0-bs-relation} is the elementary Baumslag--Solitar-type relation
visible in the grid \cite{BaumslagSolitar1962NonHopfian}; no complexity
conclusion is inferred from it.  Its arithmetic content is that a
multiplicative motion transports the additive ruler: after rescaling the
space, the additive unit that produces the same effect on $a$ is $1/m$ of the
original one.  The same transport, made infinitesimal and measured against a
commutative shadow, is the tearing discussed in
Section~\ref{sec:p0-acs-tearing}.

\paragraph{Division by the evolving value.}
The motions above are affine, and so is every word in them.  The remaining
elementary context of Section~\ref{sec:p0-expansion}, second-slot division
$c/z$, is not affine and cannot be realized by a motion of $\mathfrak E_0$ that
preserves the assignment line.  It is realized projectively: on the projective
line it is an element of $\PGL_2(K)$, and it moves the arithmetic value
$z\mapsto c/z$ on the ordinary domain $z\ne0$.  Section~\ref{sec:p0-ripples}
reads this operation not as a motion of the value but as a transport of
conditions, and Section~\ref{sec:p0-projective-unification} places both
readings in one matrix.

\subsection{Point paths}
\label{subsec:p0-point-paths}

The left-expanded comb becomes geometric once its one-hole sections are
restricted to translations and nonzero scalings.  Let a left-expanded affine
expression have chronological sections
\[
  F_i(z)=\alpha_i z+\beta_i,
  \qquad \alpha_i\ne0.
\]
For an initial arithmetic value $z_0$, define
\[
  z_i=F_i(z_{i-1}),
  \qquad i=1,\ldots,n.
\]
Choose a point $p_0\in\mathbb H^2$ with $a(p_0)=z_0$, and realize each
translation or positive scaling by the corresponding map in
\eqref{eq:p0-grid-moves}.  The successive points
\[
  p_0,p_1,\ldots,p_n
\]
form the \emph{point path} of the bounded expression in this chosen realization.
By Proposition~\ref{prop:p0-grid-assignment-action},
\[
  a(p_i)=z_i.
\]
Thus the geometry records every intermediate value, not only the endpoint.  The
word ``point path'' is a descriptive name for this orbit; it asserts no new
structure beyond the displayed construction.

\begin{example}[A four-step path]
\label{ex:p0-four-step-path}
Start from $z_0=1$ and apply
\[
  z\mapsto4z,
  \qquad z\mapsto z-1,
  \qquad z\mapsto2z,
  \qquad z\mapsto z-3.
\]
The value history is
\[
  1\longmapsto4\longmapsto3\longmapsto6\longmapsto3.
\]
In the grid this becomes two transverse scale moves and two horocyclic
translation moves.  The final value $3$ alone does not determine this path.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=0.62cm,y=0.58cm,
  axis/.style={-{Latex[length=2mm]},thick,black!70},
  hline/.style={thin,blue!45},
  vline/.style={thin,green!55!black},
  path/.style={very thick,black},
  every node/.style={font=\scriptsize}
]
  \fill[blue!2] (-8.3,0) rectangle (8.3,8.7);
  \draw[axis] (-8.5,0)--(8.7,0) node[right] {$x$};
  \draw[axis] (0,-0.1)--(0,9.0) node[above] {$y$};
  \foreach \yy in {1,2,4,8}
    {\draw[hline] (-8.2,\yy)--(8.2,\yy);}
  \foreach \xx in {-8,-6,-4,-3,-2,-1,1,2,3,4,6,8}
    {\draw[vline] (\xx,0.08)--(\xx,8.45);}
  \node[red!65!black] at (-8.0,8.35) {$1$};
  \node[red!65!black] at (-8.0,4.25) {$2$};
  \node[red!65!black] at (-8.0,2.25) {$4$};
  \node[red!65!black] at (-8.0,1.25) {$8$};
  \node[red!65!black] at (0.25,8.35) {$0$};

  \coordinate (p0) at (-8,8);
  \coordinate (p1) at (-8,2);
  \coordinate (p2) at (-6,2);
  \coordinate (p3) at (-6,1);
  \coordinate (p4) at (-3,1);
  \draw[path] (p0)--(p1)--(p2)--(p3)--(p4);
  \foreach \p/\lab/\pos in {p0/{1}/above,p1/{4}/left,p2/{3}/above,p3/{6}/left,p4/{3}/above}
    {\fill (\p) circle (2pt) node[\pos] {$\lab$};}
  \node[font=\small,anchor=west] at (-1.6,7.3)
    {$1\xrightarrow{\times4}4\xrightarrow{-1}3
      \xrightarrow{\times2}6\xrightarrow{-3}3$};
\end{tikzpicture}
\caption{A schematic point path in the basic hyperbolic arithmetic grid.  The
black polyline retains the intermediate propagation that the endpoint value
forgets.}
\label{fig:p0-path-grid}
\end{figure}

\paragraph{The affine algebra behind the path.}
Every affine prefix has a unique form
\[
  G_i(z)=A_i z+B_i,
  \qquad A_i\ne0.
\]
If $F_i(z)=\alpha_i z+\beta_i$, then
\begin{equation}\label{eq:p0-affine-prefix-recursion}
  A_i=\alpha_i A_{i-1},
  \qquad
  B_i=\alpha_i B_{i-1}+\beta_i,
  \qquad (A_0,B_0)=(1,0).
\end{equation}
The point path is therefore the evaluation of an affine matrix path
\[
  \begin{pmatrix}A_i&B_i\\0&1\end{pmatrix}
  \begin{pmatrix}z_0\\1\end{pmatrix}.
\]
The lower-left entry remains zero at every stage.  Projectively this means that
all prefixes stabilize the same point $\infty$.  Section~\ref{sec:p0-ripples}
shows what changes when right-slot division makes that entry nonzero.

\subsection{The operation-to-length assignment in the affine sector}
\label{subsec:p0-operation-to-length}

Subsection~\ref{subsec:p0-point-paths} assigns to a bounded affine expression the
affine matrix product \eqref{eq:p0-affine-prefix-recursion}, and
Proposition~\ref{prop:affine-cocycle-formulas} condenses a chronological history to
two real coordinates.  Neither statement says whether a composed arithmetic word
determines a \emph{length}, that is, a displacement of the model.  The affine sector
answers that question completely, and the answer separates the two published
coordinates of one history.  Three extensions are not available here and are listed
at the end of the subsection.

\paragraph{Length of an affine motion.}

\begin{proposition}[Translation length of a positive dilation]
\label{prop:p0-dilation-length}
Let $k>0$ and let $D_k(z)=kz$ act on $\mathbb H^2=\{z:\operatorname{Im}z>0\}$ with
the hyperbolic metric $ds^2=(dx^2+dy^2)/y^2$.  Then the imaginary axis
$i\mathbb R_{>0}$ is invariant under $D_k$, it is a complete geodesic, and the
translation length of $D_k$ along it is
\begin{equation}\label{eq:p0-dilation-length}
  \ell(D_k)=\bigl\lvert\ln k\bigr\rvert .
\end{equation}
\end{proposition}

\begin{proof}
The map $D_k$ sends $iy$ to $iky$, so $i\mathbb R_{>0}$ is invariant and the
restriction of $D_k$ to it is the translation $y\mapsto ky$.  The hyperbolic length
of the segment joining $iy$ to $iky$ is
$\bigl\lvert\int_y^{ky}dt/t\bigr\rvert=\lvert\ln k\rvert$, and it does not depend on
$y$.  The displacement is therefore $\lvert\ln k\rvert$, and it is attained on an
invariant geodesic, which is the defining property of the translation length.
\end{proof}

\begin{proposition}[The length of an affine motion is its multiplicative charge, up
to sign]
\label{prop:p0-length-multiplicative-charge}
Let $\varphi\in\operatorname{Aff}^{+}(1,\mathbb R)$ be written
$\varphi(z)=\Phi z+\xi$ with $\Phi>0$, and put $M(\varphi):=\ln\Phi$.  Then the
translation length of the action of $\varphi$ on $\mathbb H^2$ is
\begin{equation}\label{eq:p0-affine-length}
  \ell(\varphi)=\bigl\lvert M(\varphi)\bigr\rvert ,
\end{equation}
and consequently, for every history $\gamma\in G$,
\begin{equation}\label{eq:p0-history-length}
  \ell\bigl(\nu(\gamma)\bigr)=\bigl\lvert M(\gamma)\bigr\rvert ,
\end{equation}
where $\nu:G\to\operatorname{Aff}^{+}(1,\mathbb R)$ is the evaluation of
Proposition~\ref{prop:p0-history-homomorphisms} and
$M=\operatorname{pr}_2\circ c=\log\circ L\circ\nu$ is the multiplicative charge of
Theorem~\ref{thm:p0-descent}(3).
\end{proposition}

\begin{proof}
If $\Phi=1$ then $\varphi$ is the translation $z\mapsto z+\xi$; it has no fixed
point in $\mathbb H^2$, it is parabolic, and its translation length is
$0=\lvert\ln 1\rvert$.  If $\Phi\ne1$ then $\varphi$ has the fixed point
$z^{*}=\xi/(1-\Phi)$ on the boundary circle, and conjugating by the translation
$\psi(z)=z-z^{*}$, which is an isometry of $\mathbb H^2$, gives
$\psi\varphi\psi^{-1}(w)=\Phi w=D_\Phi(w)$.  The translation length is invariant
under conjugation by isometries, so
Proposition~\ref{prop:p0-dilation-length} gives $\lvert\ln\Phi\rvert$.  The second
display is the first read on histories through
Theorem~\ref{thm:p0-descent}(3).
\end{proof}

\paragraph{Two data the length does not carry.}

\begin{proposition}[The length is not a homomorphism, and it is not injective on
histories]
\label{prop:p0-length-losses}
\begin{enumerate}
\item $\ker\nu\subsetneq\ker M$.  Every nonempty pure additive history lies in
  $\ker M$ and induces a non-identity motion, so it is not in $\ker\nu$; hence the
  multiplicative charge, and with it the length, is a function of the induced
  motion, while the history-to-motion assignment is not injective.
\item By Theorem~\ref{thm:p0-descent}(4) the additive charge does not factor
  through $\nu$.  Two histories with the same induced motion, and therefore the
  same length, may differ in additive charge, and no function of the induced
  motion, the length included, recovers that difference.
\item $M$ is a homomorphism $G\to(\mathbb R,+)$, whereas $\ell=\lvert M\rvert$ is
  not.  Writing $\mathsf M_q$ for the dilation generator,
  \begin{equation}\label{eq:p0-length-not-additive}
    \ell\bigl(\mathsf M_q\mathsf M_{-q}\bigr)=0
    \;\ne\;
    2\lvert q\rvert
    =\ell(\mathsf M_q)+\ell(\mathsf M_{-q})
    \qquad(q\ne0).
  \end{equation}
  Equivalently, $\ell$ forgets the sign of $M$, that is, which of the two
  eigenvalues $e^{\pm M/2}$ of the induced affine motion is the expanding one.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $p\ne0$ the history $\mathsf A_p$ satisfies $\nu(\mathsf A_p)=T_p\ne
\mathrm{id}$ and $M(\mathsf A_p)=0$.  (2) is the statement of
Theorem~\ref{thm:p0-descent}(4).  (3) $\mathsf M_q\mathsf M_{-q}=\mathsf M_0$ has
multiplicative charge $0$, while $\ell(\mathsf M_{\pm q})=\lvert q\rvert$ by
Proposition~\ref{prop:p0-dilation-length}.  For the eigenvalue claim: in
homogeneous coordinates $\varphi$ has the matrix
$\left(\begin{smallmatrix}\Phi&\xi\\0&1\end{smallmatrix}\right)$ with eigenvalues $\Phi$ and
$1$, so the eigenvalues of its normalised lift to $\mathrm{SL}_2(\mathbb R)$ are
$e^{\pm M/2}$.
\end{proof}

\begin{proposition}[The scale-compatible relative defect changes no length]
\label{prop:p0-relative-defect-length-zero}
Let $\gamma,\delta$ be scale-compatible affine histories with common scale $\Phi$.
Then the relative affine defect $\mathcal K_{\mathrm{aff}}(\gamma,\delta)$ of
Definition~\ref{def:relative-affine-defect} has multiplier $1$, and its translation
length is zero:
\begin{equation}\label{eq:p0-relative-defect-length-zero}
  M\bigl(\mathcal K_{\mathrm{aff}}(\gamma,\delta)\bigr)=0,
  \qquad
  \ell\bigl(\mathcal K_{\mathrm{aff}}(\gamma,\delta)\bigr)=0 .
\end{equation}
It is therefore parabolic whenever it is nontrivial, it fixes exactly one boundary
point, and it preserves every translation length.
\end{proposition}

\begin{proof}
By \eqref{eq:scale-compatible-relative-translation} the defect is the translation
$x\mapsto x+(\xi_\gamma-\xi_\delta)/\Phi$, whose homogeneous matrix
$\left(\begin{smallmatrix}1&(\xi_\gamma-\xi_\delta)/\Phi\\0&1\end{smallmatrix}\right)$
has multiplier $1$ and trace $2$.  Apply
Proposition~\ref{prop:p0-length-multiplicative-charge} in the case $\Phi=1$.
\end{proof}

\begin{proposition}[Trace classification and length of a projective motion]
\label{prop:p0-projective-trichotomy}
Let $M\in\operatorname{PSL}_2(\mathbb R)$ act on $\mathbb H^2$ and let
$\widetilde M\in\operatorname{SL}_2(\mathbb R)$ be any lift, so that
$\tau(M)^2:=\operatorname{tr}(\widetilde M)^2$ is well defined.  Then:
\begin{enumerate}
\item if $\tau^2>4$, $M$ is hyperbolic, it has two fixed points on the boundary
  circle, it preserves the geodesic joining them, and its translation length is
  \begin{equation}\label{eq:p0-projective-length}
    \ell(M)=2\operatorname{arccosh}\bigl(\lvert\tau(M)\rvert/2\bigr);
  \end{equation}
\item if $\tau^2=4$, $M$ is parabolic or the identity; a nontrivial parabolic motion
  has one fixed point on the boundary circle, preserves no geodesic, and has
  translation length $0$;
\item if $\tau^2<4$, $M$ is elliptic, it has one fixed point in $\mathbb H^2$ and
  none on the boundary circle, it is the rotation about that point by
  $2\arccos(\lvert\tau(M)\rvert/2)$, and its translation length is $0$.
\end{enumerate}
Consequently the trichotomy is decided by the sign of $\tau^2-4$, and on the affine
slice \eqref{eq:p0-projective-length} agrees with
Proposition~\ref{prop:p0-length-multiplicative-charge}.
\end{proposition}

\begin{proof}
The lift has determinant $1$, so its eigenvalues are $\lambda$ and $\lambda^{-1}$ and
$\tau=\lambda+\lambda^{-1}$.  The three cases are the three positions of the
discriminant $\tau^2-4$ of the characteristic polynomial.  If $\tau^2>4$ then
$\lambda$ is real and not $\pm1$; conjugating $M$ to the diagonal lift
$\operatorname{diag}(e^{\ell/2},e^{-\ell/2})$, which is possible in
$\operatorname{SL}_2(\mathbb R)$ for the appropriate $\ell>0$, gives
$\tau=2\cosh(\ell/2)$, and the translation length is $\ell$ by
Proposition~\ref{prop:p0-dilation-length} together with the invariance of the length
under conjugation by isometries.  If $\tau^2=4$ then $\lambda=\pm1$ and the lift is
unipotent, $\widetilde M=\pm(I+N)$ with $N^2=0$ and $N\neq0$ unless $M$ is the
identity; such an element fixes exactly one boundary point.  If $\tau^2<4$ then
$\lambda=e^{\pm i\theta}$ with $\theta\notin\{0,\pi\}$, the lift is conjugate in
$\operatorname{SL}_2(\mathbb R)$ to a rotation by $2\theta$, and
$\tau=2\cos\theta$.  For the last claim, an affine motion
$\varphi(z)=\Phi z+\xi$ with $\Phi>0$ has the lift
$\Phi^{-1/2}\left(\begin{smallmatrix}\Phi&\xi\\0&1\end{smallmatrix}\right)$, whose
trace is $\Phi^{1/2}+\Phi^{-1/2}=2\cosh(\tfrac12\ln\Phi)$; so
\eqref{eq:p0-projective-length} returns $\lvert\ln\Phi\rvert$, which is
Proposition~\ref{prop:p0-length-multiplicative-charge}.
\end{proof}

\begin{proposition}[The two layers of the affine conjugacy classification]
\label{prop:p0-affine-two-layers}
Work in $\operatorname{Aff}^{+}(1,\mathbb R)$, write $\varphi(z)=\Phi z+\xi$ with
$\Phi>0$, and write $T_c(z)=z+c$ for the translation by $c$.
\begin{enumerate}
\item For every $\Phi>0$ one has $D_\Phi T_c D_\Phi^{-1}=T_{\Phi c}$.  Hence all
  nontrivial translations of a fixed sign are mutually conjugate, the stabiliser in
  $\operatorname{Aff}^{+}(1,\mathbb R)$ of $T_c$ is the translation subgroup, and
  the conjugacy class $\{T_{\Phi c}:\Phi>0\}$ is a torsor under the dilations.
\item A dilation $D_\Phi$ is conjugate to $D_{\Phi'}$ if and only if
  $\Phi=\Phi'$; its conjugacy class is therefore determined by the multiplier, so
  the length $\lvert\ln\Phi\rvert$ is a function of the class.
\end{enumerate}
Consequently the conjugacy class carries one continuous invariant in the dilation
layer and none in the translation layer, where only the sign survives.
\end{proposition}

\begin{proof}
(1) $D_\Phi\circ T_c\circ D_\Phi^{-1}(z)=D_\Phi(z/\Phi+c)=z+\Phi c$.  Conjugation by
a translation fixes $T_c$, so the stabiliser is the translation subgroup, and
$\operatorname{Aff}^{+}(1,\mathbb R)$ modulo that subgroup is
$\mathbb R_{>0}$; the orbit is therefore a torsor under the dilations.
(2) dilations commute, so $D_\Phi D_{\Phi'}D_\Phi^{-1}=D_{\Phi'}$ and conjugacy
forces $\Phi=\Phi'$.  The length is
$\lvert\ln\Phi\rvert$ by Proposition~\ref{prop:p0-length-multiplicative-charge}.
\end{proof}

\begin{remark}[Status: structural proposal --- the two coordinates of one history]
\label{rem:p0-length-two-coordinates}
Proposition~\ref{prop:affine-cocycle-formulas} gives one chronological history two
real coordinates, the accumulated scale $\Phi_n$ of
\eqref{eq:accumulated-affine-scale} and the target affine cocycle $\xi_n$ of
\eqref{eq:target-affine-cocycle}.  By
Proposition~\ref{prop:p0-length-multiplicative-charge} the quantity
$\log\lvert\Phi_n\rvert$ \emph{is} the translation length of the induced motion, and
by Proposition~\ref{prop:p0-length-losses}(2) the additive data that $\xi_n$ records
is not a function of the induced motion at all.  We propose reading
$(\log\Phi_n,\xi_n)$ as one assignment with two sides: a side that is a function of
the induced motion, and a side that is a function of the history only.  This is a
proposal about how to organise statements already proved above; it adds no theorem,
it does not identify $\xi_n$ with any geometric coordinate, and it makes no claim
about the Fenchel--Nielsen coordinates of
Section~\ref{sec:p0-compactification}.  One negative point can be recorded without
leaving the affine sector: neither $\xi_n$ nor the relative translation
$(\xi_\gamma-\xi_\delta)/\Phi$ can be a Fenchel--Nielsen twist, because by
Proposition~\ref{prop:p0-relative-defect-length-zero} both are parabolic of length
zero, whereas the holonomy of a closed geodesic of length $\ell>0$ is hyperbolic of
trace $2\cosh(\ell/2)>2$; a twist changes no length, and no rescaling of a
coefficient changes a conjugacy type.  What does transfer is the compatibility
condition: ``scale-compatible'' in
Definition~\ref{def:relative-affine-defect} is exactly the requirement that a glued
curve carry one agreed length.  The length-zero verdict should be read with
Proposition~\ref{prop:p0-affine-two-layers}: a translation layer whose class carries
no continuous invariant is not an empty layer but the layer in which the only datum
is the choice of conjugate, i.e. a torsor.  So the relative affine defect is not a
failed length; it is the stratum on which a twist, if this geometry carries one,
would have to live.  Whether that torsor coincides with a resolution torsor of the kind used in a
through-crossing theory is not decided here, and the series architecture gives
Paper~0 no route to say so.
\end{remark}

\paragraph{What this subsection does not do.}
\begin{enumerate}
\item It does not pass from $\operatorname{Aff}^{+}(1,\mathbb R)$ to
  $\operatorname{PGL}_2(K)$ for a general field $K$.  Over $\mathbb R$ the passage is
  now made: Proposition~\ref{prop:p0-projective-trichotomy} classifies a projective
  motion by the sign of $\tau^2-4$ and gives its translation length, so second-slot
  division, whose affine/projective break is
  Corollary~\ref{cor:p0-affine-projective-break}, is covered in the real case.  What
  remains outside is a general $K$: for a field with no order the sign of
  $\tau^2-4$ is not available, and the classification must be stated through the
  discriminant's multiplicative character together with the number of rational fixed
  points.  Paper~0 does not develop that form, and it asserts no length outside
  $\mathbb R$.
\item It does not pass from left- and right-expanded combs to arbitrary binary
  expression trees.  The source of the assignment is the comb grammar of
  Definition~\ref{def:p0-left-right-combs}, with the unique internal order of
  Proposition~\ref{prop:p0-combs-unique-order}.  The sequential-tree classification
  is a Paper~I result, cited here prospectively and not restated.
\item It does not settle the category in which the assignment lives.  Whether the
  source should be a free category of partial contexts, an action groupoid, a path
  groupoid, or a rewriting $2$-category is OQ-047, deferred to Paper~IV.  The
  affine-sector instance stated here is compatible with each of those choices and
  selects none of them.
\end{enumerate}

\subsection{Continuous arithmetic motion}
\label{subsec:p0-continuous-motion}

The discrete motions of Subsection~\ref{subsec:p0-point-paths} have an
infinitesimal counterpart.  Translation and dilation generate the Lie algebra
of the positive affine group, and their linear combinations give the continuous
propagation law.  The formulation below is intrinsic: the symbols $u$ and $v$
label arithmetic directions, but need not be coordinates.

\paragraph{The affine Lie algebra and its flow.}
On the assignment line with coordinate $z$, let
\[
 E=\partial_z,
 \qquad
 H=z\partial_z .
\]
These are respectively the infinitesimal generators of translation and positive
dilation, and they satisfy $[E,H]=E$.  Fix constants
$\mu,\lambda\in\mathbb R$, with $\mu\ne0$.  The generator selected by an angle
$\theta$ is
\begin{equation}\label{eq:angular-affine-generator}
 \Omega_\theta
 =\mu\cos\theta\,E+\lambda\sin\theta\,H .
\end{equation}
Consequently, an integral curve $z=z(s)$ satisfies
\begin{equation}\label{eq:continuous-affine-flow}
 \frac{dz}{ds}
 =\mu\cos\theta+\lambda z\sin\theta .
\end{equation}
This Lie-algebra calculation is a derivation of the continuous form of the
arithmetic motion, and it fixes the convention: the translation coefficient is
$\mu\cos\theta$, while the dilation coefficient is $\lambda\sin\theta$.

When $\theta$ is constant, set $b=\lambda\sin\theta$.  The solution through
$z(0)=z_0$ is
\begin{equation}\label{eq:directional-affine-solution}
 z(s)=
 \begin{cases}
  e^{bs}z_0+\displaystyle\mu\cos\theta\,\frac{e^{bs}-1}{b},
     & b\ne0,\\[7pt]
  z_0+\mu s\cos\theta, & b=0.
 \end{cases}
\end{equation}
In particular, the positive arithmetic axes give
\[
 \theta=0:\quad z(s)=z_0+\mu s,
 \qquad
 \theta=\frac{\pi}{2}:\quad z(s)=e^{\lambda s}z_0.
\]
The opposite axes give subtraction and inverse dilation.

\paragraph{The Pfaffian propagation constraint.}
There is a useful three-dimensional local state space with coordinates
$(u,v,z)$.  On it define
\begin{equation}\label{eq:affine-pfaffian-form}
 \alpha=dz-\mu\,du-\lambda z\,dv
\end{equation}
and the two horizontal vector fields
\begin{equation}\label{eq:affine-horizontal-fields}
 D_u=\partial_u+\mu\partial_z,
 \qquad
 D_v=\partial_v+\lambda z\partial_z.
\end{equation}
A curve tangent to
$\cos\theta\,D_u+\sin\theta\,D_v$ satisfies
\eqref{eq:continuous-affine-flow}.  Thus the frequently used notation
\[
 dz=\mu\,du+\lambda z\,dv
\]
means that $\alpha$ vanishes on admissible tangent vectors.  It is not an
identity asserting that $z$ is a function of two independent coordinates whose
ordinary partial derivatives are simultaneously $\mu$ and $\lambda z$.
Indeed,
\begin{equation}\label{eq:horizontal-noncommutation}
 [D_u,D_v]=\mu\lambda\,\partial_z.
\end{equation}
When $\mu\lambda\ne0$, this bracket already rules out such an integrable
coordinate interpretation.  The same bracket is computed intrinsically in
\eqref{eq:arithmetic-frame-bracket-on-a}, and
Proposition~\ref{prop:p0-contact-quotient} proves that the local model here and
the frame there are two descriptions of one object for the basic model: the
horizontal fields descend to the canonical frame and the curvature form is the
hyperbolic area form.  Its geometric reading as a contact structure is
taken up in Section~\ref{sec:p0-contact}.

\begin{theorem}[Continuous affine flow]\label{thm:continuous-affine-flow}
Let $\mathfrak E=(M,g,a;\mu,\lambda)$ be a regular AES with its canonical
arithmetic frame.  If a unit-speed curve $\gamma$ has tangent
\[
 \dot\gamma
 =\cos\theta\,X_u+\sin\theta\,X_v,
\]
where $\theta$ may vary along the curve, then
\begin{equation}\label{eq:intrinsic-continuous-affine-flow}
 \frac{d}{ds}(a\circ\gamma)
 =\mu\cos\theta+\lambda(a\circ\gamma)\sin\theta.
\end{equation}
For constant $\theta$, its solutions are given by \eqref{eq:directional-affine-solution}.
\end{theorem}

\begin{proof}
By the chain rule and \eqref{eq:arithmetic-frame-derivatives},
\[
 \frac{d}{ds}(a\circ\gamma)
 =da(\dot\gamma)
 =\cos\theta\,X_u a+\sin\theta\,X_v a
 =\mu\cos\theta+\lambda a\sin\theta.
\]
For constant $\theta$, this is the linear equation already integrated in
\eqref{eq:directional-affine-solution}.
\end{proof}

\paragraph{Rectification.}
For $\lambda\ne0$, define
\begin{equation}\label{eq:rectifying-assignment}
 r=\operatorname{arcsinh}\!\left(\frac{\lambda a}{\mu}\right).
\end{equation}
The chain rule and \eqref{eq:regular-aes-eikonal} give
\begin{equation}\label{eq:rectified-eikonal}
 |\nabla r|=|\lambda|.
\end{equation}
Thus $r$ has constant gradient magnitude.  When $\lambda=0$, the original
equation already reduces to $|\nabla a|=|\mu|$, and $a/\mu$ is a
unit-gradient rectifying function.  Rectification of the assignment is
possible; rectification of \emph{both} arithmetic directions at once is not, by
\eqref{eq:horizontal-noncommutation}.  This asymmetry is the discrete root of
the tearing language of Section~\ref{sec:p0-holed}.

The same affine convention fixes the sign of the elementary local order defect.
For small increments $h$ and $k$, let
\[
 A_h(z)=z+\mu h,
 \qquad
 M_k(z)=e^{\lambda k}z.
\]
Then
\begin{align}
 (M_k\circ A_h)(z)-(A_h\circ M_k)(z)
 &=\mu h\bigl(e^{\lambda k}-1\bigr)\notag\\
 &=\mu\lambda\,hk+O\!\left(\lVert(h,k)\rVert^3\right).
 \label{eq:infinitesimal-order-defect}
\end{align}
This is an infinitesimal two-order comparison, not an exact area formula for an
arbitrary finite region.  The exact finite statement, and its interpretation as
a defect measured in the commutativized space, occupy
Section~\ref{sec:p0-acs-tearing}.

\paragraph{Affine motion inside projective motion.}
An infinitesimal projective transformation of the line has the Riccati form
\[
 \dot z=\beta+\alpha z+\kappa z^2.
\]
The theory developed in this section is the affine slice $\kappa=0$, with
$\beta=\mu\cos\theta$ and $\alpha=\lambda\sin\theta$.  Results proved for
regular affine AESs do not automatically extend to the quadratic projective
flow.

\subsection{Model names: $E_0$, $E_1$, and later examples}
\label{subsec:p0-model-names}

The historical drafts of this programme used the labels $E_0$ and $E_1$
inconsistently; in some notes the hyperbolic half-plane is called $E_0$, in
others $E_1$.  Because later chapters introduce spaces that are \emph{not} smooth,
we fix the convention now, once, and record it as a convention rather than a
theorem.

\begin{convention}[Model labels]
\label{conv:p0-model-labels}
$\mathfrak E_0(\mu,\lambda)$ denotes the basic regular hyperbolic model of
Subsection~\ref{subsec:p0-basic-model}.  For $k\ge1$, the label
$\mathfrak E_k$ is used descriptively for an arithmetic expression space whose
regular locus is a surface with $k$ declared punctures: points removed from the
regular structure and carrying no regular AES data.  No classification by $k$
is asserted; the label records the number of declared punctures and nothing
else.  The reserved historical labels $E_k$ and $E_{\log}$ of earlier drafts
are not model classes, and this paper defines neither of them.
\end{convention}

Two examples make the convention concrete; both are developed later, and the
first one is the only example in this paper whose punctured model is verified
in detail.

\begin{example}[The basic model, $k=0$]
\label{ex:p0-e0-model}
$\mathfrak E_0(\mu,\lambda)$ is the upper half-plane with the metric
\eqref{eq:p0-e0-data} and the assignment $a=-x/y$.  It has no puncture, its
assignment vanishes along one complete geodesic, and by
Theorem~\ref{thm:basic-hyperbolic-aes} it is complete with constant curvature.
This is the model in which the arithmetic motions of
Subsection~\ref{subsec:p0-point-paths} are read as point paths.
\end{example}

\begin{example}[A one-puncture model, $k=1$]
\label{ex:p0-e1-model}
Let $\mathbb D=\{\rho<1\}$ be the unit disc with the complete Poincar\'e
metric $g_{\mathbb D}=4\,(d\xi^2+d\eta^2)/\lambda^2(1-\rho^2)^2$ and the radial
assignment
\[
 a_{\mathbb D}(\xi,\eta)=
 \begin{cases}
  \dfrac{2\mu}{\lambda}\,\dfrac{\rho}{1-\rho^2},&\rho\ne0,\\[6pt]
  0,&\rho=0 .
 \end{cases}
\]
On the punctured disc $\mathbb D\setminus\{0\}$ this is a regular AES with
$|\nabla a_{\mathbb D}|^2=\mu^2+\lambda^2a_{\mathbb D}^2$, while at the centre
the assignment fails to be $C^1$ although the metric extends smoothly.  The
regular locus is therefore $\mathbb D\setminus\{0\}$ and the model carries
exactly one puncture.  Paper~I verifies the details of this model as its
isolated-zero example; the global invariant $\lambda a_{\mathbb D}
=\mu\sinh(\lambda s)$ along hyperbolic distance $s$ from the centre shows that
the assignment, not the metric, is what fails at the puncture.
\end{example}

Example~\ref{ex:p0-e1-model} is the first holed arithmetic expression space, and
Section~\ref{sec:p0-holed} returns to it.  Its puncture is not a hole in the
metric; it is a point at which the regular structure stops being defined, and
it is where the arithmetic motions of the punctured part can no longer be
extended.

\section{Ripple Geometry: The Projective Dual}\label{sec:p0-ripples}
A point path follows one chosen input through a sequence of motions.  The
projective operation $c/z$ admits no such motion of the value, and the
observation of Subsection~\ref{subsec:p0-point-paths} was that its matrix has a
nonzero lower-left entry.  There is nevertheless a geometry attached to it, and
it is obtained by reversing the direction of the reading: instead of pushing a
point forward, pull an entire output condition backward through the same maps.
The upper half-plane makes this dual reading elementary, because M\"obius maps
carry generalized circles to generalized circles.

We call the resulting picture \emph{ripple geometry}: the family of conditions
obtained by pulling output conditions back through a projective arithmetic
operator.  The name is descriptive, and
Subsection~\ref{subsec:p0-ripple-status} states precisely what it does and does
not assert.

\subsection{Poles and standard horocycles}

Let
\begin{equation}\label{eq:p0-mobius-map}
  F(z)=\frac{Az+B}{Cz+D}
\end{equation}
be a real fractional linear map with
\[
  \Delta=AD-BC>0.
\]
The positivity convention ensures that $F$ maps the upper half-plane to itself.
The projective pole is
\[
  p_F=F^{-1}(\infty)
  =\begin{cases}
     -D/C,&C\ne0,\\
     \infty,&C=0.
   \end{cases}
\]
For $t>0$, denote the standard horocycle based at infinity by
\[
  \mathcal H_t=\{w\in\mathbb H:\im w=t\}.
\]

\begin{definition}[Ripple pencil]
\label{def:p0-ripple-pencil}
The \emph{ripple pencil} of $F$ is the one-parameter family
\[
  \mathcal R(F)
  =\{F^{-1}(\mathcal H_t):t>0\}.
\]
It is a family of horocycles based at the pole $p_F$.  The word ``ripple'' is a
visual name for this standard M\"obius pullback family.
\end{definition}

\begin{theorem}[Line-to-circle transition]
\label{thm:p0-ripple-pencil-formula}
Let $F$ be as in \eqref{eq:p0-mobius-map}.

\begin{enumerate}
  \item If $C=0$, every member of $\mathcal R(F)$ is a horizontal line; the
  pencil is based at $\infty$.

  \item If $C\ne0$, the member with parameter $t$ is the Euclidean circle
  \begin{equation}\label{eq:p0-ripple-circle}
    \left(x+\frac DC\right)^2
    +\left(y-\frac{\Delta}{2tC^2}\right)^2
    =\left(\frac{\Delta}{2tC^2}\right)^2.
  \end{equation}
  All these circles are tangent to the real boundary at the common point
  $p_F=-D/C$ and are nested as $t$ varies.
\end{enumerate}
\end{theorem}

\begin{proof}
For $z=x+iy$, direct calculation gives the standard identity
\begin{equation}\label{eq:p0-imaginary-mobius}
  \im F(z)=\frac{\Delta y}{|Cz+D|^2}.
\end{equation}
The inverse image of $\mathcal H_t$ is therefore
\[
  \Delta y=t\bigl((Cx+D)^2+C^2y^2\bigr).
\]
If $C=0$, this reduces to a horizontal line.  If $C\ne0$, divide by
$tC^2$ and complete the square in $y$:
\[
  \left(x+\frac DC\right)^2+y^2
  -\frac{\Delta}{tC^2}y=0,
\]
which is exactly \eqref{eq:p0-ripple-circle}.  The center lies vertically
above $-D/C$ at a height equal to the radius, so the circle is tangent to the
boundary there.  The radius is proportional to $t^{-1}$, proving nesting.
\end{proof}

The theorem gives a geometric interpretation of the lower-left matrix entry.
The affine condition $C=0$ places the pole at infinity and degenerates the
ripple circles to parallel lines.  A projective step with $C\ne0$ moves the pole
to a finite boundary point and curves the same horocyclic family into visible
ripples.

\begin{example}[Arithmetic inversion]
\label{ex:p0-inversion-ripples}
For
\[
  J(z)=-\frac1z,
  \qquad
  J\leftrightarrow
  \begin{pmatrix}0&-1\\1&0\end{pmatrix},
\]
one has $p_J=0$ and
\begin{equation}\label{eq:p0-inversion-circles}
  x^2+\left(y-\frac1{2t}\right)^2
  =\left(\frac1{2t}\right)^2.
\end{equation}
Thus inversion turns the horizontal horocycles based at infinity into a nested
family of circles tangent at zero.  The map exchanges the two ideal points
$0$ and $\infty$.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1.05cm,y=1.05cm,
  axis/.style={-{Latex[length=2mm]},thick,black!70},
  ripple/.style={thick,blue!60!black},
  geod/.style={dashed,gray!55},
  every node/.style={font=\small}
]
  \fill[blue!2] (-4.2,0) rectangle (4.2,4.0);
  \draw[axis] (-4.35,0)--(4.45,0) node[right] {$x$};
  \draw[axis] (0,-0.08)--(0,4.2) node[above] {$y$};
  \foreach \r in {0.45,0.75,1.15,1.7}
    {\draw[ripple] (0,\r) circle (\r);}
  \draw[geod] (0,0)--(0,3.75);
  \fill[orange!80!black] (0,0) circle (2.2pt)
    node[below right] {pole $p_J=0$};
  \node[blue!55!black,anchor=west] at (1.85,2.75)
    {$J^{-1}(\mathcal H_t)$};
  \node[anchor=west,font=\scriptsize] at (1.85,2.3)
    {larger circles correspond to smaller $t$};
\end{tikzpicture}
\caption{The ripple pencil of inversion.  Every circle is a horocycle tangent
at the projective pole $0$; the affine horizontal-line pencil is recovered
when the pole is moved to infinity.}
\label{fig:p0-inversion-ripple-pencil}
\end{figure}

\begin{remark}[Which upper half-plane, and with which metric]
\label{rem:p0-ripple-normalization}
The complex coordinate used throughout this section is the Möbius continuation
chart, and it is not literally the point coordinate of
Section~\ref{sec:p0-aes}.  With the metric $g_{\mu,\lambda}$ of
\eqref{eq:p0-e0-data}, the chart in which the horocycles are the Euclidean
horizontal lines and the metric is the standard one of curvature $-1$ is
\[
  Z=\frac{\lambda}{\mu}x+iy,
\]
as follows from \eqref{eq:scaled-standard-hyperbolic-metric}.  When
$\mu=\lambda$ this is the identity, which is why the two roles of $x+iy$ are
usually identified in the literature; here they are kept apart, and all
Möbius statements below are made in the $Z$-chart.  Only when a statement
concerns the assignment $a$ rather than the metric do we return to $(x,y)$.
\end{remark}

\subsection{Zero--pole pencils in the complex chart}

There is a second elementary pencil attached to the same operator.  Suppose
$A,C\ne0$ and write its zero and pole as
\[
  q_F=-\frac BA,
  \qquad
  p_F=-\frac DC.
\]
Then the output level set $|F(z)|=r$ is equivalent to
\begin{equation}\label{eq:p0-apollonius-pencil}
  |z-q_F|
  =r\left|\frac CA\right|\,|z-p_F|.
\end{equation}
For $r|C/A|\ne1$ these are Apollonius circles; for $r|C/A|=1$ the locus is the
perpendicular bisector line of the segment $q_Fp_F$, that is, a generalized
circle of infinite radius.  The horocyclic
ripple pencil and the Apollonius pencil encode different output observables,
$\im F$ and $|F|$, but both show that a projective one-hole operator naturally
carries more than a point orbit: it carries a zero, a pole, and a family of
generalized circles organized by them.

\subsection{Ripple histories of right-expanded expressions}

Let a right-expanded expression determine nondegenerate real M\"obius sections
$F_1,\ldots,F_n$ of \emph{positive} determinant, in chronological order, and
write
\[
  G_k=F_k\circ\cdots\circ F_1,
  \qquad
  G_k(z)=\frac{A_kz+B_k}{C_kz+D_k}.
\]
At stage $k$, the arithmetic value of a chosen input follows the point orbit
$G_k(z_0)$.  Simultaneously, the output horocycles pull back to
\[
  \mathcal R_k=\mathcal R(G_k).
\]
The tangency point
\[
  p_k=G_k^{-1}(\infty)
  =-\frac{D_k}{C_k}
\]
when $C_k\ne0$ is the current pole of the prefix operator.

Thus a general right-expansion history should not be pictured as one fixed
family of concentric circles.  Each prefix has its own ripple pencil, and the
common tangency point of that pencil may move with $k$.  The appropriate
geometric state is
\[
  \bigl(G_k,\,G_k(z_0),\,p_k,\,\mathcal R_k\bigr):
\]
the operator, the selected point, the pole, and the pulled-back wavefront
family.

\begin{proposition}[Covariant--contravariant duality]
\label{prop:p0-path-ripple-duality}
For every prefix operator $G_k$ and every output horocycle $\mathcal H_t$,
\[
  z_0\in G_k^{-1}(\mathcal H_t)
  \quad\Longleftrightarrow\quad
  G_k(z_0)\in\mathcal H_t.
\]
Hence the point path and the ripple history are two readings of the same
operator word: one pushes the input forward, the other pulls the output
condition backward.
\end{proposition}

\begin{proof}
This is the defining property of inverse image.
\end{proof}

The elementary nature of the proposition is precisely its value.  No new
geometry is inserted between the two pictures.  Their unity is already present
in the action of one M\"obius matrix.

\subsection{The pole of a prefix: covariance and rigidity}
\label{subsec:p0-pole-covariance}

Section~\ref{sec:p0-ripples} introduced the pole $p_F=F^{-1}(\infty)$ of a
single projective operator, and the ripple history of a word
$F_1,\dots,F_n$ carries the pole sequence $p_k=G_k^{-1}(\infty)$ of the prefixes
$G_k=F_k\circ\cdots\circ F_1$.  It was observed there that
\emph{the common tangency point of the pencil may move with $k$}.  The two
elementary statements below make that observation exact: they record how a
pole transforms under composition, and they identify the histories along which
it does not move.  Neither statement is new mathematics; they are recorded
because the mobility of the tangency point is otherwise left as a picture.

Throughout, a M\"obius map is as in \eqref{eq:p0-mobius-map}, and
$B_\infty=\Stab_{\PGL_2(K)}(\infty)$ is the affine Borel sector of
Section~\ref{sec:p0-projective-unification}.

\begin{lemma}[Covariance of the pole]
\label{lem:p0-pole-covariance}
Let $P,Q$ be nondegenerate M\"obius maps and put $p_P:=P^{-1}(\infty)$.  Then
\begin{equation}\label{eq:p0-pole-covariance}
  p_{P\circ Q}=Q^{-1}\bigl(p_P\bigr).
\end{equation}
Consequently
\begin{equation}\label{eq:p0-pole-constancy-criterion}
  p_{P\circ Q}=p_Q
  \quad\Longleftrightarrow\quad
  p_P=\infty
  \quad\Longleftrightarrow\quad
  P\in B_\infty .
\end{equation}
\end{lemma}

\begin{proof}
$(P\circ Q)^{-1}=Q^{-1}\circ P^{-1}$, so
$p_{P\circ Q}=(Q^{-1}\circ P^{-1})(\infty)=Q^{-1}\bigl(p_P\bigr)$, which is
\eqref{eq:p0-pole-covariance}.  For the criterion: since $Q^{-1}$ is injective
on the projective line, $Q^{-1}(p_P)=Q^{-1}(\infty)$ holds exactly when
$p_P=\infty$, and $P^{-1}(\infty)=\infty$ holds exactly when
$P(\infty)=\infty$, that is $C_P=0$, that is $P\in B_\infty$.
\end{proof}

Lemma~\ref{lem:p0-pole-covariance} says that the pole moves by the action of the
\emph{next} operator on the projective line: the new pole is the old one moved by
$Q^{-1}$.  It also says that a step leaves the pole unchanged exactly when the
step is affine.  Applied to a history, the two statements give the rigidity
criterion.

\begin{proposition}[Rigidity of the pole along a history]
\label{prop:p0-pole-rigidity}
Let $F_1,\dots,F_n$ be nondegenerate M\"obius sections in chronological order,
$G_k=F_k\circ\cdots\circ F_1$, and $p_k=G_k^{-1}(\infty)$.  The following are
equivalent:
\begin{enumerate}
  \item $p_k=p_{k-1}$ for $k=1,\dots,n$;
  \item $F_k\in B_\infty$ for $k=1,\dots,n$, i.e. every lower-left entry
  vanishes;
  \item $p_k=\infty$ for $k=1,\dots,n$.
\end{enumerate}
Equivalently, the pole sequence is not constantly $\infty$ exactly when the
history leaves the affine sector, and then the first index at which $C_k\ne0$ is
also the first index at which the tangency point is finite.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:p0-pole-covariance} with $P=F_k$ and $Q=G_{k-1}$: the step
$G_{k-1}\to G_k$ leaves the pole unchanged exactly when $F_k\in B_\infty$.  This
gives (1)$\Leftrightarrow$(2).  Since $G_0=\id$ and $p_0=G_0^{-1}(\infty)
=\infty$, the equivalence (2)$\Leftrightarrow$(3) follows by induction: if
every $F_k$ is affine then every prefix is affine, so $C_k=0$ and
$p_k=\infty$; conversely if some $C_k\ne0$ then $p_k=-D_k/C_k\ne\infty$ by the definition of the pole in
Section~\ref{sec:p0-ripples}.
\end{proof}

\begin{remark}[The pole is read off one factor of the factorization]
\label{rem:p0-pole-bruhat}
When $C_k\ne0$, the factorization \eqref{eq:p0-projective-factorization} of
$G_k$ reads
\[
  G_k
  =T_{A_k/C_k}\circ D_{\Delta_k/C_k^{2}}\circ J\circ T_{D_k/C_k},
\]
and the pole is
$p_k=G_k^{-1}(\infty)=-D_k/C_k$, i.e. the negative of the translation parameter
of the innermost factor.  Thus of the four factors, the one that determines the
tangency point of the pencil is the rightmost, while the value orbit
$G_k(z_0)$ depends on the whole word.  This is the precise sense in which the
pole and the point are independent data of one prefix, and it is the reading of
the cell decomposition \eqref{eq:p0-bruhat} in terms of tangency: the pole is
$\infty$ exactly in the affine cell, and it is finite exactly in the projective
cell.
\end{remark}

\begin{remark}[Prospective interface]
\label{rem:p0-pole-forward}
When a history leaves $B_\infty$, consecutive pencils $\mathcal R_k$ and
$\mathcal R_{k+1}$ are based at different points of $\partial_\infty\mathbb H^2$
and therefore have no common tangency point; the families cannot be nested, and
the pair carries a nonzero relative datum.  Quantifying that datum is not part
of this paper, whose scope fixes it to the poles and pencils themselves.  A
stabilizer-valued transport on the projective quotient that measures it is
constructed in Paper~IV; this remark is a prospective interface only and is not
used anywhere in the present paper.
\end{remark}

\subsection{The status of ripple geometry}
\label{subsec:p0-ripple-status}

The preceding constructions are elementary and proved.  The name
``ripple geometry'' is not, and it is important to separate the two.

\begin{itemize}
  \item \emph{What is proved.}  A real orientation-preserving M\"obius map
  pulls the standard horocycle $\mathcal H_t$ back to a line (when its pole is
  infinity) or to a circle tangent to the boundary at its pole, and these
  circles are nested; the pole is the inverse image of infinity; the same
  prefix matrix determines the point orbit, the pole, the fixed points, and the
  ripple pencil.
  \item \emph{What is descriptive.}  ``Ripple geometry'' names the dual reading
  in which the operator acts on conditions instead of points.  It does not
  assert a new isomorphism class of hyperbolic or projective geometry, a new
  invariant of arithmetic words, or the existence of a projective arithmetic
  expression space.
  \item \emph{What is open.}  Whether the ripple family, taken together with
  its moving pole, is intrinsic to the arithmetic word rather than to a chosen
  upper-half-plane chart; which path or ripple data descend through relations
  among history words; and whether a punctured model in the sense of
  Section~\ref{sec:p0-holed} carries a ripple structure that survives at the
  puncture.
\end{itemize}

The reason for keeping the name is that the dual reading is what makes
division homogeneous with the other operations at the level of \emph{conditions}:
addition, subtraction, and multiplication by a constant move the value and
hence move the contours of the assignment, while second-slot division moves the
contours without moving the value affinely.  The reason for keeping it
provisional is that no intrinsic formulation of that observation is available
yet; the current statement of it depends on the standard horocycle
$\mathcal H_t$ and therefore on one chart.

\section{Reciprocals, Poles, Infinity, and Fixed Points}\label{sec:p0-reciprocals}
Right-slot division makes three elementary notions meet: reciprocal
arithmetic, a pole in an affine chart, and the projective point at infinity.
Iteration adds a fourth notion: a finite or infinite expression can be the
closure of a recurrence at one of its fixed points.  We keep the algebraic
fixed-point equation, analytic convergence, and projective continuation
distinct.

\subsection{Arithmetic reciprocals and projective poles}

For $c\ne0$, the ordinary map
\[
  J_c(z)=\frac{c}{z}
\]
is defined on $K\setminus\{0\}$.  Its matrix is
\[
  J_c\leftrightarrow
  \begin{pmatrix}0&c\\1&0\end{pmatrix},
\]
so projectively
\[
  J_c(0)=\infty,
  \qquad
  J_c(\infty)=0.
\]
This continuation does not make ordinary division by zero admissible.

The reciprocal coordinate centered at a finite point $q$ is
\begin{equation}\label{eq:p0-pole-coordinate}
  w_q(z)=-\frac1{z-q}.
\end{equation}
The sign is chosen so that $w_q$ has positive determinant and therefore maps the
upper half-plane to itself; the positive chart $1/(z-q)$ has determinant $-1$,
maps the upper half-plane to the lower one, and is not used for the horocycle
discussion below.  The coordinate sends $q$ to infinity and infinity to zero.
The rational functions whose
only projective pole is $q$---equivalently, those regular on
$\PP^1\setminus\{q\}$ and at the old point infinity---form
\[
  K[w_q]=K\!\left[\frac1{z-q}\right];
\]
the sign does not change this ring.  The usual polynomial chart $K[z]$ is the
corresponding ring when the chosen pole is $\infty$.  This is a coordinate
statement, not a claim that one pole gauge is globally preferred.

By Theorem~\ref{thm:p0-ripple-pencil-formula}, whose positivity hypothesis
$w_q$ now satisfies, the same $q$ is the common
boundary tangency point of the horocycles pulled back through $w_q$.  The
denominator zero and the ripple center are therefore two readings of one
projective datum.

\begin{warning}[Negative-determinant prefixes]
\label{warn:p0-negative-determinant}
Not every non-degenerate real Möbius prefix has positive determinant: the
elementary contexts $c/z$ with $c>0$ and $c-z$ have determinant $-c$ and $-1$
respectively.  The ripple statements of Section~\ref{sec:p0-ripples} therefore
apply to the positive-determinant prefixes; for a general prefix one either
conjugates by the reflection $z\mapsto-z$, which is the sign change of the
assignment listed in Subsection~\ref{subsec:p0-point-paths}, or extends the
action anti-holomorphically by $z\mapsto (A\overline z+B)/(C\overline z+D)$,
which preserves the upper half-plane and realizes the same fractional linear
arithmetic on the real boundary.  No ripple statement is made here for the
negative-determinant case beyond this remark.
\end{warning}

\subsection{A reciprocal from an infinite expansion}

Let
\begin{equation}\label{eq:p0-geometric-recursion}
  S_0=0,
  \qquad
  S_{n+1}=1+rS_n.
\end{equation}
Then
\[
  S_n=1+r\bigl(1+r(\cdots(1+r\cdot0)\cdots)\bigr)
      =\sum_{k=0}^{n-1}r^k.
\]
Scalar multiplication is commutative, so this example does not by itself
separate left and right slots; it shows how a reciprocal can arise as recursive
closure.

\begin{proposition}[Finite and infinite geometric expansion]
\label{prop:p0-finite-geometric-expansion}
If $r\ne1$, then
\begin{equation}\label{eq:p0-finite-geometric-quotient}
  S_n=\frac{1-r^n}{1-r}.
\end{equation}
If $K=\R$ or $\CC$ and $|r|<1$, then
\[
  S_n\longrightarrow\frac1{1-r}.
\]
Formally, $(1-r)^{-1}=\sum_{k\ge0}r^k$ in $K[[r]]$.
\end{proposition}

\begin{proof}
Multiplication of the finite sum by $1-r$ telescopes to $1-r^n$.
Under $|r|<1$, $r^n\to0$.  The formal identity follows coefficient by
coefficient.
\end{proof}

The convergence hypothesis is active.  For $r=-1$ the sequence oscillates,
and for $|r|>1$ it generally does not converge to the algebraically existing
reciprocal.

\subsection{Fixed-point closure and escape to infinity}

Put
\[
  T_r(s)=1+rs.
\]
For $r\ne1$, its finite fixed point is
\begin{equation}\label{eq:p0-geometric-fixed-point}
  q_r=\frac1{1-r}.
\end{equation}
Thus, when $|r|<1$, the geometric-series truncations converge to the fixed
point of their generating update.

For $r\ne0$, the affine update is invertible and has projective matrix
\[
  M_r=\begin{pmatrix}r&1\\0&1\end{pmatrix};
\]
it fixes $\infty$.  The exceptional value $r=0$ gives the constant update
$T_0(s)=1$, whose matrix is singular and which is not an element of
$\PGL_2$.  This degenerate case still has the finite fixed point $q_0=1$ but
carries no invertible projective dynamics.

As $r\to1$, the finite point $q_r$ approaches $\infty$ in $\PP^1$.  At
$r=1$, $T_1(s)=s+1$ has no finite fixed point and has $\infty$ as its repeated
projective fixed point.  The pole of $r\mapsto1/(1-r)$ is therefore exactly
the parameter at which finite fixed-point closure becomes parabolic closure at
infinity.

\begin{proposition}[Affine iteration]
\label{prop:p0-affine-iteration}
Let $T(z)=az+b$ with $a\ne0$.  If $a\ne1$, put
$q=b/(1-a)$.  Then
\begin{equation}\label{eq:p0-affine-centered-form}
  T(z)=q+a(z-q),
  \qquad
  T^n(z)=q+a^n(z-q).
\end{equation}
Over $\R$ or $\CC$, every finite orbit converges to $q$ when $|a|<1$.
If $a=1$ and $b\ne0$, then $T^n(z)=z+nb$ and the only projective fixed point
is $\infty$.
\end{proposition}

\begin{proof}
The relation $(1-a)q=b$ gives the centered form, and induction gives its
$n$th iterate.
\end{proof}

Algebraic existence, attraction, and projective fixed-point structure are
different statements; they coincide only under additional hypotheses.

\subsection{Right reciprocal iteration and continued fractions}

A stationary right reciprocal update is
\begin{equation}\label{eq:p0-right-reciprocal-map}
  F(z)=a+\frac{b}{z},
  \qquad b\ne0,
\end{equation}
with matrix
\[
  M_F=\begin{pmatrix}a&b\\1&0\end{pmatrix}.
\]
Ordinary iteration is defined only while every intermediate denominator is
nonzero.  Its finite truncations are generalized continued fractions; the
matrix product remains projectively meaningful when a truncation reaches
infinity.  This is the standard matrix mechanism behind continued fractions
\cite{Khinchin1964ContinuedFractions}; the arithmetic reading of the same
truncations used here is the specialization to two-step words.

\begin{proposition}[Reciprocal fixed points]
\label{prop:p0-reciprocal-fixed-points}
The finite fixed points of \eqref{eq:p0-right-reciprocal-map} solve
\begin{equation}\label{eq:p0-reciprocal-quadratic}
  z^2-az-b=0.
\end{equation}
At a nonzero fixed point $q$,
\[
  F'(q)=-\frac{b}{q^2}.
\]
Over $\CC$, $q$ is locally attracting when $|F'(q)|<1$ and locally repelling
when $|F'(q)|>1$.
\end{proposition}

\begin{proof}
Multiply $q=a+b/q$ by $q$ and differentiate $F$.
\end{proof}

\begin{example}[The golden-ratio expansion]
\label{ex:p0-golden-ratio}
For $F(z)=1+1/z$ and $z_0=1$, the orbit is
\[
  1,\quad2,\quad\frac32,\quad\frac53,\quad\frac85,\ldots.
\]
The fixed points are
\[
  \phi=\frac{1+\sqrt5}{2},
  \qquad
  -\phi^{-1}=\frac{1-\sqrt5}{2}.
\]
Since $|F'(\phi)|=\phi^{-2}<1$, the positive fixed point is attracting on the
relevant positive branch.  The infinite continued fraction
\[
  1+\cfrac1{1+\cfrac1{1+\cdots}}
\]
denotes $\phi$ only after this convergence has been established; the
fixed-point equation alone does not select an attracting root in every field
or domain.
\end{example}

For nonstationary maps
\[
  F_k(z)=a_k+\frac{b_k}{z},
  \qquad
  M_k=\begin{pmatrix}a_k&b_k\\1&0\end{pmatrix},
\]
the $n$th truncation is represented by $M_n\cdots M_1$.  The nested expression,
the recurrence, and matrix multiplication are the same finite calculation.

\subsection{General projective fixed points}

For
\[
  F(z)=\frac{Az+B}{Cz+D},
  \qquad AD-BC\ne0,
\]
a finite fixed point satisfies
\begin{equation}\label{eq:p0-general-mobius-fixed-point}
  Cz^2+(D-A)z-B=0.
\end{equation}
In homogeneous coordinates, fixed points are the eigenlines of the representing
matrix.  Infinity is fixed exactly when $C=0$.  Over an algebraic closure a
nonidentity projective map has two fixed points counted with multiplicity;
over the base field they may be distinct, repeated, or visible only after a
field extension.

The elementary chain is now complete:
\[
  \text{reciprocal}
  \longrightarrow
  \text{pole}
  \longrightarrow
  \infty
  \longrightarrow
  \text{fixed-point closure}
  \longrightarrow
  \text{matrix eigenline}.
\]

\section{Matrix and Projective Unification}\label{sec:p0-projective-unification}
The two geometric pictures now have a common algebraic carrier.  A one-hole
arithmetic section is represented by a $2\times2$ matrix; chronological
composition is matrix multiplication, point paths are matrix orbits, ripple
pencils are inverse images under the same products, poles are inverse images
of infinity, and fixed points are eigenlines.

\subsection{Elementary arithmetic matrices}

Let $K$ be a field.  In homogeneous coordinates, write
\[
  z=[z:1],
  \qquad
  \infty=[1:0],
\]
and let
\[
  M=\begin{pmatrix}A&B\\C&D\end{pmatrix}
\]
act by
\[
  M\cdot z=\frac{Az+B}{Cz+D}.
\]
Nonzero scalar multiples represent the same element of $\PGL_2(K)$.

The nondegenerate elementary sections have the following representatives.

\begin{center}
\renewcommand{\arraystretch}{1.4}
\begin{tabular}{lll}
\toprule
one-hole section & affine formula & matrix \\
\midrule
$C^{(1)}_{+,c}=C^{(2)}_{+,c}$
& $z+c$
& $\begin{pmatrix}1&c\\0&1\end{pmatrix}$ \\
$C^{(1)}_{-,c}$
& $z-c$
& $\begin{pmatrix}1&-c\\0&1\end{pmatrix}$ \\
$C^{(2)}_{-,c}$
& $c-z$
& $\begin{pmatrix}-1&c\\0&1\end{pmatrix}$ \\
$C^{(1)}_{\times,c}=C^{(2)}_{\times,c}$
& $cz$
& $\begin{pmatrix}c&0\\0&1\end{pmatrix}$ \\
$C^{(1)}_{/,c}$
& $z/c$
& $\begin{pmatrix}1&0\\0&c\end{pmatrix}$ \\
$C^{(2)}_{/,c}$
& $c/z$
& $\begin{pmatrix}0&c\\1&0\end{pmatrix}$ \\
\bottomrule
\end{tabular}
\end{center}

Here $c\ne0$ whenever invertibility requires it.  The table has two immediate
consequences.

\begin{enumerate}
  \item Every pure slot-$(1)$ section is affine and fixes $\infty$.
  \item The projectively new primitive is slot-$(2)$ division.  Up to a
  nonzero scaling, it is inversion.
\end{enumerate}

Ordinary arithmetic and projective continuation remain separate.  A matrix in
$\PGL_2(K)$ acts everywhere on $\PP^1(K)$, while the corresponding ordinary
word may be undefined at an intermediate denominator zero.

\subsection{Chronological products}

Let $F_1,\ldots,F_n$ be nondegenerate sections with matrix representatives
$M_1,\ldots,M_n$, and suppose $F_1$ is applied first.  Define
\begin{equation}\label{eq:p0-prefix-matrices}
  P_k=M_kM_{k-1}\cdots M_1,
  \qquad
  G_k=F_k\circ\cdots\circ F_1.
\end{equation}
Then $P_k$ represents $G_k$.

\begin{theorem}[One matrix, four readings]
\label{thm:p0-four-matrix-readings}
Write
\[
  P_k=\begin{pmatrix}A_k&B_k\\C_k&D_k\end{pmatrix}.
\]
The same prefix matrix determines:

\begin{enumerate}
  \item the point-path state
  \[
    z_k=G_k(z_0)=\frac{A_kz_0+B_k}{C_kz_0+D_k};
  \]

  \item the projective pole
  \[
    p_k=G_k^{-1}(\infty)
      =-D_k/C_k
  \]
  when $C_k\ne0$, and $p_k=\infty$ when $C_k=0$;

  \item the fixed-point equation
  \[
    C_kz^2+(D_k-A_k)z-B_k=0;
  \]

  \item over $\R$, when a lift has positive determinant, the ripple pencil
  $G_k^{-1}(\mathcal H_t)$ from
  Theorem~\ref{thm:p0-ripple-pencil-formula}.
\end{enumerate}
\end{theorem}

\begin{proof}
The first formula is the matrix action.  The pole solves
$C_kz+D_k=0$.  The fixed-point equation comes from
$z(C_kz+D_k)=A_kz+B_k$.  The final statement is the definition of the ripple
pencil together with formula \eqref{eq:p0-imaginary-mobius}.
\end{proof}

Thus \emph{path} and \emph{ripple} are not two unrelated representations.  They
are the covariant and contravariant geometries of one chronological matrix
product.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!60,rounded corners=3pt,fill=blue!5,
              minimum width=31mm,minimum height=9mm,align=center,font=\small},
  arr/.style={-{Latex[length=2mm]},thick,black!65},
  every node/.style={font=\small}
]
  \node[box,fill=violet!7] (word) at (0,2.0)
    {one-hole word\\$F_1,\ldots,F_k$};
  \node[box,fill=orange!8] (matrix) at (0,0.65)
    {prefix matrix\\$P_k=M_k\cdots M_1$};
  \node[box] (path) at (-4.2,-1.1) {point path\\$P_k\cdot z_0$};
  \node[box] (pole) at (-1.4,-1.1) {pole\\$P_k^{-1}(\infty)$};
  \node[box] (fixed) at (1.4,-1.1) {fixed points\\eigenlines of $P_k$};
  \node[box] (ripple) at (4.2,-1.1) {ripple pencil\\$P_k^{-1}(\mathcal H_t)$};
  \draw[arr] (word)--(matrix);
  \foreach \n in {path,pole,fixed,ripple}
    {\draw[arr] (matrix)--(\n);}
\end{tikzpicture}
\caption{Four geometric readings of the same chronological matrix product.}
\label{fig:p0-projective-four-readings}
\end{figure}

\subsection{The affine chart as the stabilizer of infinity}

Let
\[
  B_\infty=\Stab_{\PGL_2(K)}(\infty).
\]
A matrix fixes infinity exactly when $C=0$.  After projective rescaling, every
such element has a unique representative
\[
  \begin{pmatrix}a&b\\0&1\end{pmatrix},
  \qquad a\in K^\times,\quad b\in K,
\]
and acts as $z\mapsto az+b$.  Hence
\begin{equation}\label{eq:p0-affine-stabilizer}
  B_\infty\cong\Aff(1,K).
\end{equation}

This identifies the path geometry of Section~\ref{sec:p0-aes} as a
pole-at-infinity gauge.  In that gauge:

\begin{itemize}
  \item the denominator is constant;
  \item the ripple pencil is a parallel-line pencil;
  \item fixed-point recursion is affine;
  \item the lower-left matrix entry stays zero.
\end{itemize}

Choosing a finite pole $q$ amounts to conjugating this affine subgroup by a
projective map sending $q$ to infinity.  The coordinate
$w_q=-1/(z-q)$ from \eqref{eq:p0-pole-coordinate}, whose sign is fixed by the
positivity convention of Section~\ref{sec:p0-ripples}, is the simplest such
gauge.

\subsection{Generation of the projective group}

Introduce
\[
  T_s(z)=z+s,
  \qquad
  D_q(z)=qz\quad(q\ne0),
  \qquad
  J(z)=-\frac1z.
\]
They arise respectively from addition, multiplication, and second-slot
division.

\begin{theorem}[Elementary projective generation]
\label{thm:p0-pgl2-generation}
For every field $K$, translations $T_s$, nonzero scalings $D_q$, and inversion
$J$ generate $\PGL_2(K)$.  Equivalently, the projective evaluations of
nondegenerate left- and right-slot arithmetic sections have image
$\PGL_2(K)$.
\end{theorem}

\begin{proof}
Let
\[
  F(z)=\frac{Az+B}{Cz+D},
  \qquad AD-BC\ne0.
\]
If $C=0$, then $A,D\ne0$ and
\[
  F=T_{B/D}\circ D_{A/D}.
\]
If $C\ne0$, direct calculation gives
\begin{equation}\label{eq:p0-projective-factorization}
  F
  =T_{A/C}
   \circ D_{(AD-BC)/C^2}
   \circ J
   \circ T_{D/C}.
\end{equation}
All scale parameters are nonzero, so every factor is available.  These two
cases exhaust $\PGL_2(K)$.
\end{proof}

The proof also yields the rank-one Bruhat decomposition
\begin{equation}\label{eq:p0-bruhat}
  \PGL_2(K)=B_\infty\sqcup B_\infty J B_\infty.
\end{equation}
The first cell consists of operators whose pole is infinity.  The second
consists of operators with a finite pole in the chosen affine chart.  Thus the
transition from a point-path grid to a curved ripple pencil is the elementary
geometric face of crossing from the affine cell to the projective cell.

\subsection{Left and right representations in one projective line}

We can now answer the algebraic comparison of the two combs precisely.

\begin{theorem}[Projective unification of the two combs]
\label{thm:p0-comb-projective-unification}
The left- and right-expanded combs have the same abstract chain of internal
dependencies and are exchanged by the opposite-operation involution of
Proposition~\ref{prop:p0-comb-opposition}.  Their one-hole operator images have
the following relation:

\begin{enumerate}
  \item the pure left-expanded nondegenerate language lies in
  $B_\infty\cong\Aff(1,K)$;

  \item the pure right-expanded language already contains translations,
  nonzero scalings, reflections, and inversion, and therefore generates
  $\PGL_2(K)$;

  \item after embedding both languages into $\PGL_2(K)$, their point paths,
  poles, fixed points, and ripple pencils are all read from the same matrix
  representation.
\end{enumerate}
\end{theorem}

\begin{proof}
The dependency and opposition statements were proved in
Section~\ref{sec:p0-expansion}.  The elementary table shows that every
slot-$(1)$ generator fixes infinity.  The pure slot-$(2)$ language contains
$T_s$ because addition is commutative, contains $D_q$ because multiplication
is commutative, and contains $J$ through second-slot division.  Apply
Theorem~\ref{thm:p0-pgl2-generation}.  The last assertion is
Theorem~\ref{thm:p0-four-matrix-readings}.
\end{proof}

The theorem does not say that a left-expanded word and a right-expanded word
with the same constants have the same operator.  It says that their apparently
different elementary geometries live in one projective action and can be
compared there without erasing operand-slot information.

\section{Affine Cocycles and the Relative Defect}\label{sec:p0-affine-cocycles}
We now restrict attention to the affine motions of Section~\ref{sec:p0-aes}.  Every
evaluated history then has the form
\[
  x\longmapsto \Phi x+\xi,
  \qquad \Phi\in K^\times,\quad \xi\in K.
\]
The accumulated scale $\Phi$ and translation $\xi$ retain more of the process
than an endpoint value.  Their composition law forces two natural translation
coordinates.  The target-frame coordinate $\xi$ weights each translation by
the scales that occur after it; the source-normalized coordinate
$\widehat\xi=\Phi^{-1}\xi$ discounts it by the scales accumulated up to that
point.  These two coordinates are the discrete data whose commutativized shadow
is constructed in Section~\ref{sec:p0-acs-tearing}.

Throughout Subsections~\ref{subsec:discrete-affine-cocycles}--
\ref{subsec:relative-affine-defect}, $K$ is an arbitrary field and every
affine multiplier is nonzero.  The differential calculation in
Subsection~\ref{subsec:affine-maurer-cartan} is over $\mathbb R$.

\subsection{Discrete affine evaluation}
\label{subsec:discrete-affine-cocycles}

Let
\[
  f_i(x)=s_i x+t_i,
  \qquad s_i\in K^\times,\quad t_i\in K,
\]
and regard $(f_1,\ldots,f_n)$ as a chronological history: $f_1$ acts first.
Write
\begin{equation}
  f_n\circ\cdots\circ f_1(x)=\Phi_nx+\xi_n.
  \label{eq:affine-history-normal-form}
\end{equation}
For the empty history we set $\Phi_0=1$ and $\xi_0=0$.

\begin{proposition}[Affine cocycle formulas]
\label{prop:affine-cocycle-formulas}
\label{prop:target-affine-cocycle}
\label{prop:source-normalized-cocycle}
For a chronological affine history $(f_1,\ldots,f_n)$,
\begin{align}
  \Phi_n&=\prod_{i=1}^{n}s_i,
  \label{eq:accumulated-affine-scale}\\
  \xi_n&=\sum_{i=1}^{n}t_i\prod_{j=i+1}^{n}s_j.
  \label{eq:target-affine-cocycle}
\end{align}
The empty product is $1$.  Defining the source-normalized translation by
\begin{equation}
  \widehat\xi_n=\Phi_n^{-1}\xi_n,
  \label{eq:source-normalized-translation-definition}
\end{equation}
one also has
\begin{equation}
  \widehat\xi_n
  =\sum_{i=1}^{n}\frac{t_i}{\prod_{j=1}^{i}s_j}.
  \label{eq:source-normalized-affine-cocycle}
\end{equation}
\end{proposition}

\begin{proof}
We prove the first two identities simultaneously by induction on $n$.  They
hold for $n=0$.  Suppose
\[
  f_n\circ\cdots\circ f_1(x)=\Phi_nx+\xi_n.
\]
Postcomposing chronologically by $f_{n+1}$ gives
\[
  f_{n+1}(\Phi_nx+\xi_n)
  =s_{n+1}\Phi_nx+(s_{n+1}\xi_n+t_{n+1}).
\]
Therefore
\[
  \Phi_{n+1}=s_{n+1}\Phi_n
  =\prod_{i=1}^{n+1}s_i.
\]
Using the induction hypothesis for $\xi_n$,
\begin{align*}
  \xi_{n+1}
  &=s_{n+1}\sum_{i=1}^{n}t_i
       \prod_{j=i+1}^{n}s_j+t_{n+1}\\
  &=\sum_{i=1}^{n}t_i
       \prod_{j=i+1}^{n+1}s_j
    +t_{n+1}\prod_{j=n+2}^{n+1}s_j,
\end{align*}
which is exactly \eqref{eq:target-affine-cocycle} for $n+1$.

Every $s_i$ is nonzero, so $\Phi_n$ is invertible.  Dividing the $i$th term of
\eqref{eq:target-affine-cocycle} by
$\Phi_n=\prod_{j=1}^{n}s_j$ gives
\[
  \frac{t_i\prod_{j=i+1}^{n}s_j}
       {\prod_{j=1}^{n}s_j}
  =\frac{t_i}{\prod_{j=1}^{i}s_j}.
\]
Summation proves \eqref{eq:source-normalized-affine-cocycle}.
\end{proof}

Formula \eqref{eq:target-affine-cocycle} is a future-weighting rule.  A
translation $t_i$ is expressed in target coordinates only after every later
scale $s_{i+1},\ldots,s_n$ has acted.  Formula
\eqref{eq:source-normalized-affine-cocycle} is a past-normalization rule: the
same translation is transported back through the scale accumulated from the
source through step $i$.  Neither formula is an additional geometric
postulate.

\begin{example}[Three steps]
For
\[
  f_1(x)=s_1x+t_1,
  \quad f_2(x)=s_2x+t_2,
  \quad f_3(x)=s_3x+t_3,
\]
direct substitution gives
\[
  f_3f_2f_1(x)
  =s_3s_2s_1x+s_3s_2t_1+s_3t_2+t_3.
\]
Here and below juxtaposition of the displayed functions means ordinary
functional composition $f_3\circ f_2\circ f_1$, not chronological word
concatenation.  The formula makes the future scales attached to each
translation visible.
\end{example}

\subsection{Cocycle laws under chronological concatenation}

For an affine history $\gamma$, write
\[
  \rho(\gamma)(x)=\Phi_\gamma x+\xi_\gamma,
  \qquad
  \widehat\xi_\gamma=\Phi_\gamma^{-1}\xi_\gamma.
\]
Recall that $\gamma\delta$ means first $\gamma$ and then $\delta$, so
$\rho(\gamma\delta)=\rho(\delta)\rho(\gamma)$.

\begin{proposition}[Chronological affine cocycle law]
\label{prop:chronological-affine-cocycle-law}
For affine histories $\gamma$ and $\delta$,
\begin{align}
  \Phi_{\gamma\delta}
    &=\Phi_\delta\Phi_\gamma,
  \label{eq:scale-concatenation-law}\\
  \xi_{\gamma\delta}
    &=\Phi_\delta\xi_\gamma+\xi_\delta,
  \label{eq:target-concatenation-law}\\
  \widehat\xi_{\gamma\delta}
    &=\widehat\xi_\gamma
      +\Phi_\gamma^{-1}\widehat\xi_\delta.
  \label{eq:source-concatenation-law}
\end{align}
If $\gamma$ is invertible, then
\begin{equation}
  \Phi_{\gamma^{-1}}=\Phi_\gamma^{-1},
  \qquad
  \xi_{\gamma^{-1}}=-\Phi_\gamma^{-1}\xi_\gamma
  =-\widehat\xi_\gamma.
  \label{eq:affine-inverse-coordinates}
\end{equation}
\end{proposition}

\begin{proof}
Apply $\rho(\delta)$ to $\rho(\gamma)(x)$:
\[
  \rho(\delta)(\Phi_\gamma x+\xi_\gamma)
  =\Phi_\delta\Phi_\gamma x
   +\Phi_\delta\xi_\gamma+\xi_\delta.
\]
This proves \eqref{eq:scale-concatenation-law} and
\eqref{eq:target-concatenation-law}.  Since $K$ is commutative,
\begin{align*}
  \widehat\xi_{\gamma\delta}
  &=(\Phi_\delta\Phi_\gamma)^{-1}
    (\Phi_\delta\xi_\gamma+\xi_\delta)\\
  &=\Phi_\gamma^{-1}\xi_\gamma
    +\Phi_\gamma^{-1}\Phi_\delta^{-1}\xi_\delta,
\end{align*}
which is \eqref{eq:source-concatenation-law}.  Finally, solving
$y=\Phi_\gamma x+\xi_\gamma$ for $x$ yields
\[
  \rho(\gamma)^{-1}(y)
  =\Phi_\gamma^{-1}y-\Phi_\gamma^{-1}\xi_\gamma,
\]
and hence \eqref{eq:affine-inverse-coordinates}.
\end{proof}

These formulas show why the translation coordinate is a cocycle rather than
an additive homomorphism.  The semidirect-product action of scale on
translation is part of the arithmetic composition law.

\subsection{Left and right affine differentials}
\label{subsec:affine-maurer-cartan}

We now pass to the positive real affine group and write
\begin{equation}
  g(M,\xi)
  =\begin{pmatrix}e^M&\xi\\0&1\end{pmatrix}.
  \label{eq:positive-affine-matrix-coordinates}
\end{equation}
The symbol $M$ denotes accumulated logarithmic scale; it is distinct from the
fixed infinitesimal intensity $\lambda$ used in later flow equations.

\begin{proposition}[Left and right affine differentials]
\label{prop:left-right-affine-differentials}
For the matrix $g$ in \eqref{eq:positive-affine-matrix-coordinates}, the
translation components of the left and right Maurer--Cartan forms are
\begin{align}
  \bigl(g^{-1}dg\bigr)_{\mathrm{tr}}
    &=e^{-M}\,d\xi,
  \label{eq:left-maurer-cartan-translation}\\
  \bigl(dg\,g^{-1}\bigr)_{\mathrm{tr}}
    &=d\xi-\xi\,dM.
  \label{eq:right-maurer-cartan-translation}
\end{align}
If $\widehat\xi=e^{-M}\xi$, then
\begin{equation}
  d\xi-\xi\,dM=e^M d\widehat\xi.
  \label{eq:maurer-cartan-coordinate-conversion}
\end{equation}
\end{proposition}

\begin{proof}
We have
\[
  g^{-1}
  =\begin{pmatrix}
      e^{-M}&-e^{-M}\xi\\0&1
    \end{pmatrix},
  \qquad
  dg
  =\begin{pmatrix}
      e^M dM&d\xi\\0&0
    \end{pmatrix}.
\]
Multiplication on the two sides gives
\[
  g^{-1}dg
  =\begin{pmatrix}
      dM&e^{-M}d\xi\\0&0
    \end{pmatrix}
\]
and
\[
  dg\,g^{-1}
  =\begin{pmatrix}
      dM&d\xi-\xi dM\\0&0
    \end{pmatrix}.
\]
The upper-right entries prove
\eqref{eq:left-maurer-cartan-translation} and
\eqref{eq:right-maurer-cartan-translation}.  Differentiating
$\widehat\xi=e^{-M}\xi$ gives
\[
  d\widehat\xi=e^{-M}(d\xi-\xi dM),
\]
which is equivalent to
\eqref{eq:maurer-cartan-coordinate-conversion}.
\end{proof}

The left Maurer--Cartan form $g^{-1}dg$ measures velocity in body or source
coordinates; the right form $dg\,g^{-1}$ measures it in spatial or target
coordinates.  This left--right group distinction is not the same as
operand-slot chirality.  Relating a slot choice to left or right group
multiplication requires an additional rule specifying how a new context is
inserted into a represented history.  No such identification is assumed here.

There are likewise two separate coordinate statements.  The matrix coordinate
$\xi$ is the target-frame translation in $x\mapsto e^M x+\xi$, whereas
$\widehat\xi=e^{-M}\xi$ is its source-normalized value.  Equations
\eqref{eq:left-maurer-cartan-translation}--
\eqref{eq:maurer-cartan-coordinate-conversion} relate their differentials but
do not make the two coordinates interchangeable.

\subsection{Relative affine defect}
\label{subsec:relative-affine-defect}

The affine cocycle permits a comparison of two histories before any global
torsion theory is introduced.

\begin{definition}[Relative affine defect]
\label{def:relative-affine-defect}
For two affine histories $\gamma$ and $\delta$, the \emph{relative affine
defect of $\gamma$ with reference $\delta$} is
\begin{equation}
  \mathcal K_{\mathrm{aff}}(\gamma,\delta)
  =\rho(\delta)^{-1}\rho(\gamma)
  \in\operatorname{Aff}(1,K).
  \label{eq:relative-affine-defect}
\end{equation}
The pair is \emph{scale-compatible} when
$\Phi_\gamma=\Phi_\delta$.
\end{definition}

The order of the arguments in
\eqref{eq:relative-affine-defect} is part of the convention.  Interchanging
$\gamma$ and $\delta$ inverts the group-valued defect.

\begin{proposition}[Coordinates of the relative affine defect]
\label{prop:relative-affine-defect-coordinates}
For arbitrary affine histories $\gamma$ and $\delta$,
\begin{equation}
  \mathcal K_{\mathrm{aff}}(\gamma,\delta)(x)
  =\frac{\Phi_\gamma}{\Phi_\delta}x
   +\frac{\xi_\gamma-\xi_\delta}{\Phi_\delta}.
  \label{eq:relative-affine-defect-coordinates}
\end{equation}
If the pair is scale-compatible with common scale $\Phi$, then
\begin{align}
  \nu_x(\gamma)-\nu_x(\delta)
    &=\xi_\gamma-\xi_\delta,
  \label{eq:scale-compatible-endpoint-defect}\\
  \mathcal K_{\mathrm{aff}}(\gamma,\delta)(x)
    &=x+\frac{\xi_\gamma-\xi_\delta}{\Phi}.
  \label{eq:scale-compatible-relative-translation}
\end{align}
In particular, the endpoint difference is then independent of $x$.
\end{proposition}

\begin{proof}
The inverse of $y\mapsto\Phi_\delta y+\xi_\delta$ is
$y\mapsto\Phi_\delta^{-1}(y-\xi_\delta)$.  Applying it after
$x\mapsto\Phi_\gamma x+\xi_\gamma$ gives
\eqref{eq:relative-affine-defect-coordinates}.  If
$\Phi_\gamma=\Phi_\delta=\Phi$, direct subtraction of the two endpoint formulas
gives \eqref{eq:scale-compatible-endpoint-defect}, and substituting the common
scale into \eqref{eq:relative-affine-defect-coordinates} gives
\eqref{eq:scale-compatible-relative-translation}.
\end{proof}

For unequal scales, the endpoint difference contains
$(\Phi_\gamma-\Phi_\delta)x$ and depends on the initial value.  In that case the
group-valued comparison remains defined, but there is no base-point-independent
scalar translation defect of the form
\eqref{eq:scale-compatible-endpoint-defect}.

\begin{example}[The elementary affine order defect]
\label{ex:elementary-affine-order-defect}
Fix $\mu\in K$ and $q\in K^\times$.  Let $\gamma$ first add $\mu$ and then
scale by $q$, while $\delta$ first scales by $q$ and then adds $\mu$.  Then
\[
  \rho(\gamma)(x)=q(x+\mu)=qx+q\mu,
  \qquad
  \rho(\delta)(x)=qx+\mu.
\]
The histories have the same scale $q$, and hence
\begin{equation}
  \nu_x(\gamma)-\nu_x(\delta)=\mu(q-1),
  \qquad
  \mathcal K_{\mathrm{aff}}(\gamma,\delta)(x)
  =x+\mu(1-q^{-1}).
  \label{eq:elementary-affine-order-defect}
\end{equation}
Over the positive real group, writing $q=e^M$ gives the endpoint defect
$\mu(e^M-1)$.
\end{example}

Equation \eqref{eq:elementary-affine-order-defect} is an open comparison of two
chronological histories.  It is not a closed commutator-loop holonomy, a
comparison with path inverse, or a mirror invariant.
Section~\ref{sec:p0-acs-tearing} places compatible two-history defects in the
global torsion framework.

\subsection{Propagation of a change in the initial accumulator}

The accumulated scale also controls sensitivity to the initial value.

\begin{proposition}[Exact affine perturbation propagation]
\label{prop:affine-perturbation-propagation}
Let $\gamma$ be an affine history with scale $\Phi_\gamma$.  For any
$x,\widetilde x\in K$,
\begin{equation}
  \nu_{\widetilde x}(\gamma)-\nu_x(\gamma)
  =\Phi_\gamma(\widetilde x-x).
  \label{eq:exact-affine-perturbation}
\end{equation}
When $\widetilde x\ne x$,
\begin{equation}
  \frac{\nu_{\widetilde x}(\gamma)-\nu_x(\gamma)}
       {\widetilde x-x}
  =\Phi_\gamma.
  \label{eq:affine-perturbation-ratio}
\end{equation}
\end{proposition}

\begin{proof}
The affine normal form gives
\[
  \nu_{\widetilde x}(\gamma)=\Phi_\gamma\widetilde x+\xi_\gamma,
  \qquad
  \nu_x(\gamma)=\Phi_\gamma x+\xi_\gamma.
\]
Subtracting cancels the translation cocycle and proves
\eqref{eq:exact-affine-perturbation}.  Division by the nonzero element
$\widetilde x-x$ proves \eqref{eq:affine-perturbation-ratio}.
\end{proof}

This is an exact discrete identity, not a linear approximation.  The
continuous arithmetic motion of Section~\ref{sec:p0-aes} is obtained by
differentiating the same semidirect-product action.  Supplementary expansions
and convention checks appear in Appendix~\ref{app:p0-affine-cocycles};
Subsection~\ref{subsec:appendix-alternating-origin} recovers the elementary
alternating-expression derivation from which this viewpoint developed.

\section{Commutativization: The ACS and Arithmetic Tearing}\label{sec:p0-acs-tearing}
The arithmetic motions of Section~\ref{sec:p0-aes} do not commute: addition and
multiplication transport each other's rulers by the Baumslag--Solitar-type
relation \eqref{eq:p0-bs-relation}, and the affine cocycle of
Section~\ref{sec:p0-affine-cocycles} records the resulting order dependence in
two translation coordinates.  This section constructs a commutativization of
that non-commutative motion, and the level at which commutation is imposed must
be stated exactly.

Take the history language itself: the free monoid generated by the two families
of one-step histories, additive steps and multiplicative steps.  Impose that
generators of the two families commute.  Equivalently --- and this is the form
used below --- keep the total additive charge and the total logarithmic
multiplicative charge of a history and forget the order in which they were
accumulated; the charges satisfy the imposed commutation by construction.  The
resulting object is a plane with two coordinates, and we call it the
\emph{accumulative commutative space}, ACS.  The construction has two distinct
uses, and they must not be conflated.  For a positive add--scale history it
records the two total charges; and it supplies a weighted integral along the
charge path whose value restores the
translation part that the charge endpoint alone forgets.  The ACS is therefore a
\emph{shadow} of
the presented history: it is a commutative quotient object attached to a
non-commutative one, not another presentation of the full arithmetic syntax.

This is \emph{not} the abelianization of the group of affine motions, and the
difference is worth recording once.  In $\operatorname{Aff}^{+}(1,\mathbb R)$
one has $D_kT_pD_k^{-1}T_p^{-1}=T_{(k-1)p}$, so the commutator subgroup is the
translation subgroup and the abelianization keeps the scale alone:
\[
  \operatorname{Aff}^{+}(1,\mathbb R)_{\mathrm{ab}}
  \;\cong\;\mathbb R_{>0}\;\cong\;(\mathbb R,+).
\]
The ACS keeps the additive charge as well, because it is attached to the
presented histories \emph{before} evaluation rather than to their images in the
affine group.  The hierarchy --- literal histories, then charges, then evaluated
motions --- is accordingly not a convenience of exposition; collapsing it
changes the object.  Subsection~\ref{subsec:p0-acs-forgets} states what the ACS
forgets, and the distributivity example of
Subsection~\ref{subsec:p0-distributivity} already shows why the charge map
cannot be pushed through the operator quotient.

The geometric use is the reason for the name of this chapter.  Two histories
with the same charge endpoint have charge paths that
together bound a region of the ACS, and the exact value of their order defect is
a weighted area of that region (Theorem~\ref{thm:torsion-stokes}).  In
Section~\ref{subsec:p0-tearing} we read that identity as a statement about the
original AES: the arithmetic space carries a defect that cannot be seen in any
single motion, and the geometry in which it becomes an area is the
commutativized charge geometry of the presented histories.

Throughout this section an elementary additive step and an elementary scaling
step are denoted by
\[
    \mathsf A_p(x)=x+p,
    \qquad
    \mathsf M_q(x)=e^q x,
    \qquad p,q\in\mathbb R.
\]
For a history \(\gamma=(g_1,\ldots,g_n)\), the entries are performed from left
to right, so that
\[
    \nu_x(\gamma)=g_n\circ\cdots\circ g_1(x).
\]
Negative values of \(p\) and \(q\) are allowed.  Thus the same notation covers
inverse translations and inverse positive scalings.
In this section an \emph{add--scale history} means a finite word in these two
families of generators.  Such a word evaluates in
\(\operatorname{Aff}^+(1,\mathbb R)\).  The ACS construction is attached to
this presented word; it is not asserted for negative multipliers or for an
arbitrary affine syntax before that syntax has been written in add--scale form.

\subsection{The charge path}

\begin{definition}[Accumulative commutative space and charge path]
\label{def:acs}
The \emph{accumulative commutative space}, abbreviated ACS, is the oriented
plane
\[
    \mathcal A=\mathbb R^2_{(A,M)},
    \qquad \text{with orientation } dA\wedge dM.
\]
An additive step \(\mathsf A_p\) has charge increment \((p,0)\), and a scaling
step \(\mathsf M_q\) has charge increment \((0,q)\).  Starting at
\((A_0,M_0)=(0,0)\), accumulate these increments in chronological order.  The
resulting oriented broken path is denoted by \(C_\gamma\), and its terminal
point by
\[
    (A_\gamma,M_\gamma)
      =\left(\sum_{g_i=\mathsf A_{p_i}}p_i,
              \sum_{g_i=\mathsf M_{q_i}}q_i\right).
\]
\end{definition}

The terminal charge is insensitive to order, whereas the broken path generally
is not.  In particular, two histories may have the same ACS endpoint while
inducing different affine maps.  The missing information is recovered by the
following integral formula.

\begin{proposition}[Direct ACS evaluation]
\label{prop:acs-evaluation}
For every add--scale history \(\gamma\) and every initial value \(x\),
\begin{equation}
    \nu_x(\gamma)
      =e^{M_\gamma}
        \left(x+\int_{C_\gamma}e^{-M}\,dA\right).
    \label{eq:direct-acs-evaluation}
\end{equation}
\end{proposition}

\begin{proof}
Let an additive step \(\mathsf A_{p_i}\) occur when the cumulative
multiplicative charge is \(M_{i-1}\).  Along the corresponding horizontal edge
of \(C_\gamma\),
\[
    \int e^{-M}\,dA=p_i e^{-M_{i-1}}.
\]
After that addition, the remaining multiplicative steps have total charge
\(M_\gamma-M_{i-1}\).  Consequently the contribution of \(p_i\) to the final
value is
\[
    p_i e^{M_\gamma-M_{i-1}}
      =e^{M_\gamma}p_i e^{-M_{i-1}}.
\]
The initial value contributes \(e^{M_\gamma}x\), and vertical ACS edges
contribute nothing to the \(dA\)-integral.  Summing over the additive steps
gives \eqref{eq:direct-acs-evaluation}.  The argument uses oriented edge
integrals, so it also covers negative increments.
\end{proof}

The kernel \(e^{-M}\) is therefore forced by the affine cocycle: it normalizes
an additive contribution to the source frame, before the common terminal scale
\(e^{M_\gamma}\) returns it to the target frame.

\subsection{The history group and the descent of the charges}
\label{subsec:p0-history-group}

The preceding subsections attached charges to words.  To say precisely what the
ACS is, and in particular what it is \emph{not}, it is useful to say which words are
being identified.  The identifications used below are only the ones the paper
has already made implicitly.

\begin{convention}[The history group]
\label{conv:p0-history-group}
Let
\[
  G=(\mathbb R,+)*(\mathbb R,+)
  =\bigl\langle \mathsf A_p,\ \mathsf M_q\ \bigm|\
    \mathsf A_p\mathsf A_{p'}=\mathsf A_{p+p'},\
    \mathsf M_q\mathsf M_{q'}=\mathsf M_{q+q'},\
    \mathsf A_0=\mathsf M_0=1 \bigr\rangle
\]
be the free product of two copies of the additive group of $\mathbb R$, written
multiplicatively, with generators $\mathsf A_p$ (additive steps) and
$\mathsf M_q$ (multiplicative steps).  A \emph{history} is an element of $G$
together with a chosen word representing it.  Two words differing only by
regrouping consecutive steps of one family represent the same element of $G$ and
have the same charge chain and the same evaluation, so nothing is lost by this
convention; words which interleave the two families are \emph{not} identified.
\end{convention}

\begin{proposition}[Charge endpoint and evaluation are homomorphisms]
\label{prop:p0-history-homomorphisms}
The charge endpoint and the evaluation extend uniquely to homomorphisms
\[
  c:G\longrightarrow\mathbb R^2,
  \qquad
  \mathsf A_p\longmapsto(p,0),\quad \mathsf M_q\longmapsto(0,q),
\]
\[
  \nu:G\longrightarrow\operatorname{Aff}^{+}(1,\mathbb R),
  \qquad
  \mathsf A_p\longmapsto T_p,\quad \mathsf M_q\longmapsto D_{e^{q}},
\]
where $T_p(z)=z+p$ and $D_k(z)=kz$.  Both are surjective.  Moreover the charge
chain $C_\gamma$ is a function of the element of $G$ and not only of the word:
regrouping consecutive steps of one family replaces consecutive edges of one
charge path by the single edge with the same endpoints.
\end{proposition}

\begin{proof}
Each family is generated by elements satisfying the only relations imposed within
it, so a homomorphism is determined by its values on the generators and is
well defined; the images stated are themselves homomorphisms of $(\mathbb R,+)$.
Surjectivity of $c$ is clear, and surjectivity of $\nu$ holds because
translations and positive dilations generate
$\operatorname{Aff}^{+}(1,\mathbb R)$.  For the last claim, a regrouping
$\mathsf A_p\mathsf A_{p'}\mapsto\mathsf A_{p+p'}$ joins two consecutive
horizontal edges of $C_\gamma$ into the horizontal edge with the same endpoints
and the same orientation, and the vertical case is identical.
\end{proof}

\begin{proposition}[The ACS endpoint is the abelianization of the history group]
\label{prop:p0-acs-is-abelianization}
The charge homomorphism $c$ is the abelianization of $G$: its kernel is the
commutator subgroup,
\[
  \ker c=[G,G],
  \qquad\text{so}\qquad
  G_{\mathrm{ab}}\;\cong\;\mathbb R^2
\]
and the charge plane of Definition~\ref{def:acs} is the abelianization of the
history group.
\end{proposition}

\begin{proof}
For any groups $F,H$ one has
$(F*H)_{\mathrm{ab}}\cong F_{\mathrm{ab}}\oplus H_{\mathrm{ab}}$, because
abelianization is left adjoint to the inclusion of abelian groups and therefore
preserves coproducts.  With $F=H=(\mathbb R,+)$, which is abelian, this gives
$G_{\mathrm{ab}}\cong\mathbb R\oplus\mathbb R$.  Since $c$ is a surjection onto
the abelian group $\mathbb R^2$, it factors through $G_{\mathrm{ab}}$ as an
isomorphism, so $\ker c=[G,G]$.
\end{proof}

Now the question the review of this paper raised: does the charge pass to the
\emph{evaluated} motion?  The next theorem answers it, and the answer is asymmetric.

\begin{theorem}[Only the multiplicative charge descends]
\label{thm:p0-descent}
Fix $q\ne0$ and $p\ne0$ and put
\begin{equation}\label{eq:p0-transport-element}
  h(p,q)=\mathsf M_q\,\mathsf A_p\,\mathsf M_{-q}\,\mathsf A_{-e^{-q}p}
  \;\in\; G .
\end{equation}
Then:
\begin{enumerate}
  \item $h(p,q)$ is a nontrivial element of $\ker\nu$; that is,
  $h(p,q)$ evaluates to the identity motion while being a nonempty history;
  \item its charges are
  \[
    c\bigl(h(p,q)\bigr)=\bigl(p(1-e^{-q}),\,0\bigr);
  \]
  \item the multiplicative charge $\mathsf M:G\to\mathbb R$,
  $\mathsf M=\mathrm{pr}_2\circ c$, factors through $\nu$: it equals
  $\log\circ L\circ\nu$, where $L:\operatorname{Aff}^{+}(1,\mathbb R)\to
  \mathbb R_{>0}$ is the linear part $(z\mapsto \Phi z+\xi)\mapsto\Phi$;
  \item the additive charge $\mathsf A:G\to\mathbb R$,
  $\mathsf A=\mathrm{pr}_1\circ c$, does \emph{not} factor through $\nu$: there is no
  homomorphism $\varphi:\operatorname{Aff}^{+}(1,\mathbb R)\to\mathbb R^2$ with
  $c=\varphi\circ\nu$.  Equivalently, the additive charge is a property of the
  history and not of the motion it induces.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Apply the motions of $h(p,q)$ in chronological order to an arbitrary $z$:
\[
  z\ \xmapsto{\ \mathsf M_q\ }\ e^{q}z
    \ \xmapsto{\ \mathsf A_p\ }\ e^{q}z+p
    \ \xmapsto{\ \mathsf M_{-q}\ }\ z+e^{-q}p
    \ \xmapsto{\ \mathsf A_{-e^{-q}p}\ }\ z .
\]
Hence $\nu(h(p,q))=\mathrm{id}$.  It is nontrivial in $G$ because a reduced word
of a free product is trivial only if it is empty, and $q\ne0$, $p\ne0$ make
\eqref{eq:p0-transport-element} reduced.

(2) Add the charge increments in the same chronological order:
\[
  (0,q)+(p,0)+(0,-q)+(-e^{-q}p,0)=\bigl(p(1-e^{-q}),\,0\bigr).
\]

(3) $L$ is a homomorphism, and on generators $\log L(T_p)=0=\mathsf M(\mathsf A_p)$
and $\log L(D_{e^{q}})=q=\mathsf M(\mathsf M_q)$; since both sides are
homomorphisms on $G$ agreeing on generators, they agree on $G$.

(4) If $c=\varphi\circ\nu$ for some homomorphism $\varphi$ into the abelian group
$\mathbb R^2$, then $c$ would vanish on $\ker\nu$.  But by (1) and (2),
$h(p,q)\in\ker\nu$ while $c(h(p,q))=(p(1-e^{-q}),0)\ne(0,0)$ for $p\ne0$,
$q\ne0$.  Contradiction.  (The structural reason is
Proposition~\ref{prop:p0-acs-is-abelianization} together with the computation
$\operatorname{Aff}^{+}(1,\mathbb R)_{\mathrm{ab}}\cong\mathbb R_{>0}$ recorded
in the opening of this section: every homomorphism from the motion group to an
abelian group is one-dimensional, whereas the charges are two-dimensional.  The
explicit element $h(p,q)$ is what makes the failure a proof rather than a
dimension count.)
\end{proof}

Three consequences deserve to be stated together, because they are the precise
version of statements that earlier drafts left informal.

\begin{enumerate}
  \item \emph{The ACS is the commutativization of the history language, and the
  sense of that phrase is now fixed.}  It is the abelianization of $G$
  (Proposition~\ref{prop:p0-acs-is-abelianization}), not of the motion group.
  The motion group's abelianization is one-dimensional and keeps the scale alone;
  the additive charge does not survive evaluation at all
  (Theorem~\ref{thm:p0-descent}).
  \item \emph{What the ACS retains beyond its abelianized endpoint is the path.}
  Two histories with the same charge endpoint may have different charge chains;
  the elementary rectangle $\gamma=(\mathsf A_p,\mathsf M_q)$ and
  $\delta=(\mathsf M_q,\mathsf A_p)$ is the smallest example, with equal
  endpoints $(p,q)$ and different chains.  Proposition~\ref{prop:acs-evaluation}
  uses the chain, not the endpoint, and that is why it recovers the evaluated
  motion from commutative data.  A charge \emph{endpoint} observable therefore
  cannot see the difference, exactly as
  Proposition~\ref{prop:p0-characters-cannot-see-tearing} states, while the
  endpoint together with the path can.
  \item \emph{The two failure directions are dual.}  Histories with equal motion
  and different charges are the elements of $\ker\nu$ of
  Theorem~\ref{thm:p0-descent}; histories with equal charges and different
  motions are the pairs measured by the relative torsion of
  Definition~\ref{def:relative-torsion}.  The first failure is why the charge map
  cannot be pushed through evaluation; the second is why the evaluation cannot be
  recovered from the charge endpoint.  The ACS is the object in which both become
  computable, because it carries the endpoint (first failure visible) and the
  path (second failure measured by the weighted area of
  Theorem~\ref{thm:torsion-stokes}).
\end{enumerate}

\subsection{Compatibility and relative torsion}

There are two useful compatibility conditions, and they should not be
conflated.  Histories \(\gamma\) and \(\delta\) are \emph{scale-compatible} if
\[
    M_\gamma=M_\delta.
\]
They are \emph{charge-compatible} if, in addition,
\[
    A_\gamma=A_\delta.
\]
Scale compatibility makes their affine maps have the same linear part.  Charge
compatibility makes their ACS paths have both endpoints in common and hence
makes \(C_\gamma-C_\delta\) a closed oriented one-chain.

\begin{definition}[Relative arithmetic torsion]
\label{def:relative-torsion}
For scale-compatible add--scale histories \(\gamma\) and \(\delta\), their \emph{relative
arithmetic torsion} is
\begin{equation}
    \tau(\gamma,\delta)
       :=\xi_\gamma-\xi_\delta,
    \label{eq:relative-torsion}
\end{equation}
where \(\xi_\gamma\) and \(\xi_\delta\) are the target-frame translation
terms of the two affine operators.  This relative translation defect is the
primary torsion invariant used below.
\end{definition}

\begin{proposition}
\label{prop:relative-torsion-independent}
For every initial value \(x\), relative arithmetic torsion equals the endpoint
difference
\[
    \tau(\gamma,\delta)
      =\nu_x(\gamma)-\nu_x(\delta),
\]
and is therefore independent of \(x\).
If \(M_\gamma=M_\delta=M_*\), then
\begin{equation}
    \tau(\gamma,\delta)
      =e^{M_*}
        \left(
          \int_{C_\gamma}e^{-M}\,dA
          -\int_{C_\delta}e^{-M}\,dA
        \right).
    \label{eq:relative-torsion-boundary-preparation}
\end{equation}
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:acs-evaluation} to both histories.  Their initial
terms are respectively \(e^{M_\gamma}x\) and \(e^{M_\delta}x\), which cancel
under scale compatibility.  The remaining terms give
\eqref{eq:relative-torsion-boundary-preparation}.
\end{proof}

Temporal reversal gives one possible comparison, but it is not built into the
definition.  The pair \((\gamma,\delta)\) may consist of any two
scale-compatible add--scale histories.  This extension is important because order defects
occur between histories that are neither reversals nor planar mirrors of one
another.

\subsection{The torsion--Stokes formula}

Suppose now that \(\gamma\) and \(\delta\) are charge-compatible, with common
terminal charge \((A_*,M_*)\).  Define the target-normalized one-form
\begin{equation}
    \eta_*:=e^{M_*-M}\,dA
    \label{eq:target-normalized-acs-form}
\end{equation}
on the ACS.  Relative torsion is then the integral of \(\eta_*\) over the
closed one-chain \(C_\gamma-C_\delta\).  The chosen order of the two paths
fixes the sign.

\begin{theorem}[Weighted torsion--Stokes theorem]
\label{thm:torsion-stokes}
Let \(\gamma\) and \(\delta\) be charge-compatible add--scale histories with
common terminal multiplicative charge \(M_*\).  Let
\(\Sigma_{\gamma,\delta}\) be any oriented piecewise smooth singular
two-chain in the ACS satisfying
\[
    \partial\Sigma_{\gamma,\delta}=C_\gamma-C_\delta.
\]
Then
\begin{align}
    \tau(\gamma,\delta)
      &=\int_{C_\gamma-C_\delta}\eta_*
        \label{eq:torsion-boundary-integral}\\
      &=\int_{\Sigma_{\gamma,\delta}}
          e^{M_*-M}\,dA\wedge dM.
        \label{eq:torsion-area-integral}
\end{align}
The value of the area integral is independent of the chosen filling chain.
\end{theorem}

\begin{proof}
Equation \eqref{eq:relative-torsion-boundary-preparation} and charge
compatibility give
\[
    \tau(\gamma,\delta)
       =\int_{C_\gamma-C_\delta}e^{M_*-M}\,dA
       =\int_{C_\gamma-C_\delta}\eta_*.
\]
With the orientation \(dA\wedge dM\), direct differentiation yields
\[
    d\eta_*
      =d(e^{M_*-M})\wedge dA
      =-e^{M_*-M}dM\wedge dA
      =e^{M_*-M}dA\wedge dM.
\]
Stokes' theorem for piecewise smooth chains therefore gives
\[
    \int_{C_\gamma-C_\delta}\eta_*
      =\int_{\partial\Sigma_{\gamma,\delta}}\eta_*
      =\int_{\Sigma_{\gamma,\delta}}d\eta_*,
\]
which is \eqref{eq:torsion-area-integral}.  Such a filling exists because the
ACS plane is contractible.  Finally, if \(\Sigma\) and \(\Sigma'\) have the
same boundary, applying Stokes' theorem to each shows
\[
    \int_\Sigma d\eta_*
       =\int_{\partial\Sigma}\eta_*
       =\int_{\partial\Sigma'}\eta_*
       =\int_{\Sigma'}d\eta_*.
\]
This also proves filling independence.  The chain formulation remains valid
when the broken paths self-intersect or carry signed increments; no informal
notion of an enclosed region is required.
\end{proof}

Charge compatibility is needed for the closed-chain and area formulas, but not
for Definition~\ref{def:relative-torsion}.  A merely scale-compatible pair
still has a well-defined translation defect, even when the endpoints of its ACS
paths have different \(A\)-coordinates.

Figure~\ref{fig:acs-compatible-paths-weighted-filling} depicts the chain
orientation used in Theorem~\ref{thm:torsion-stokes}.  It is a schematic of
the theorem's data rather than an argument for filling independence.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1.15cm,y=1.05cm,
  axis/.style={-{Latex[length=2mm]},thick,black!70},
  gamma/.style={-{Latex[length=2mm]},very thick,red!65!black},
  delta/.style={-{Latex[length=2mm]},very thick,blue!65!black},
  every node/.style={font=\small}
]
  \coordinate (O) at (0,0);
  \coordinate (g1) at (2.2,0);
  \coordinate (g2) at (2.2,0.9);
  \coordinate (g3) at (4,0.9);
  \coordinate (P) at (4,2.7);
  \coordinate (d1) at (0,1.5);
  \coordinate (d2) at (1.3,1.5);
  \coordinate (d3) at (1.3,2.7);

  \path[fill=violet!11,draw=none]
    (O)--(g1)--(g2)--(g3)--(P)--(d3)--(d2)--(d1)--cycle;
  \draw[axis] (-0.25,0) -- (4.75,0) node[right] {$A$};
  \draw[axis] (0,-0.25) -- (0,3.25) node[above] {$M$};

  \draw[gamma] (O)--(g1);
  \draw[gamma] (g1)--(g2);
  \draw[gamma] (g2)--(g3);
  \draw[gamma] (g3)--(P);
  \draw[delta] (O)--(d1);
  \draw[delta] (d1)--(d2);
  \draw[delta] (d2)--(d3);
  \draw[delta] (d3)--(P);

  \fill (O) circle (1.7pt) node[below left] {$(0,0)$};
  \fill (P) circle (1.7pt) node[above right] {$(A_*,M_*)$};
  \node[red!65!black,fill=white,inner sep=1pt] at (3.3,0.72) {$C_\gamma$};
  \node[blue!65!black,fill=white,inner sep=1pt] at (0.72,1.75) {$C_\delta$};
  \node[align=center,violet!55!black] at (2.55,1.8)
    {$\Sigma_{\gamma,\delta}$\\
     $e^{M_*-M}\,dA\wedge dM$};
  \node[font=\scriptsize,anchor=west] at (4.35,1.72)
    {$\partial\Sigma=C_\gamma-C_\delta$};

  \draw[-{Latex[length=1.7mm]},black!55] (4.55,0.35)--(4.95,0.35)
    node[right,font=\scriptsize] {$dA$};
  \draw[-{Latex[length=1.7mm]},black!55] (4.55,0.35)--(4.55,0.8)
    node[above,font=\scriptsize] {$dM$};
\end{tikzpicture}
\caption{Two charge-compatible ACS histories.  Both paths run from $(0,0)$
to the common charge endpoint $(A_*,M_*)$.  Traversing $C_\gamma$ forward and
$C_\delta$ backward gives the positive boundary of the displayed filling for
the orientation $dA\wedge dM$; the density is weighted by $e^{M_*-M}$.}
\label{fig:acs-compatible-paths-weighted-filling}
\end{figure}

\subsection{Explicit order comparisons}

\paragraph{The elementary rectangle.}
Let
\[
    \gamma=(\mathsf A_p,\mathsf M_q),
    \qquad
    \delta=(\mathsf M_q,\mathsf A_p).
\]
The path \(C_\gamma-C_\delta\) is the positively oriented boundary of the
rectangle \([0,p]\times[0,q]\) when \(p,q>0\).  Direct evaluation and the
weighted-area formula agree:
\begin{align*}
    \tau(\gamma,\delta)
      &=e^q(x+p)-(e^q x+p)\\
      &=p(e^q-1)\\
      &=\int_0^p\int_0^q e^{q-M}\,dM\,dA.
\end{align*}
Thus ``add, then multiply'' minus ``multiply, then add'' is positive under the
orientation fixed in Definition~\ref{def:acs}.  In the flow notation used in
the next chapter, \(p=\mu h\) and \(q=\lambda k\), so the defect is
\[
    \mu h(e^{\lambda k}-1).
\]

\paragraph{A four-step staircase.}
For
\[
    \gamma=(\mathsf A_p,\mathsf M_r,\mathsf A_q,\mathsf M_s),
    \qquad
    \delta=(\mathsf M_r,\mathsf A_p,\mathsf M_s,\mathsf A_q),
\]
the histories have the same total charge \((p+q,r+s)\), but \(\delta\) is not
the temporal reversal of \(\gamma\).  Their evaluations are
\[
    \nu_x(\gamma)=e^{r+s}x+p e^{r+s}+q e^s,
\]
\[
    \nu_x(\delta)=e^{r+s}x+p e^s+q.
\]
Consequently
\begin{equation}
    \tau(\gamma,\delta)
      =p e^s(e^r-1)+q(e^s-1).
    \label{eq:four-step-staircase-torsion}
\end{equation}
For positive \(p,q,r,s\), both terms are positive weighted strips in an ACS
filling.  Formula \eqref{eq:four-step-staircase-torsion} also shows how a later
scale changes the weight of an earlier commutation defect.

\paragraph{Equal charges without reversal.}
The pair
\[
    (\mathsf A_p,\mathsf M_r,\mathsf A_q),
    \qquad
    (\mathsf A_q,\mathsf M_r,\mathsf A_p)
\]
has common charge \((p+q,r)\), and its relative torsion is
\[
    (p-q)(e^r-1).
\]
It may be positive, negative, or zero.  In particular, equal charge does not
determine torsion, while zero torsion does not imply equality of marked
histories.

\subsection{What the ACS forgets}
\label{subsec:p0-acs-forgets}

At the formal level, the map
\[
    \gamma\longmapsto(A_\gamma,M_\gamma)
\]
is an order-forgetting charge homomorphism from concatenated marked histories
to the additive group \(\mathbb R^2\).  It is therefore analogous to an
abelianization map.  This statement concerns the formal charge language only.
It does not identify the symbolic history space with the evaluated affine
group, and it does not assert that either object is a free group without an
additional choice of formal generators and relations.

The content of Theorem~\ref{thm:torsion-stokes} is precisely what survives this
loss of order: the endpoint charges specify a common frame, while the weighted
filling measures the translation defect between two histories.
Section~\ref{sec:p0-contact} retains the current value as a third coordinate and
identifies the infinitesimal form of the same defect with contact curvature.

\subsection{Tearing}
\label{subsec:p0-tearing}

We can now name the phenomenon that the three preceding chapters have been
describing from three sides.  The name is new here, the mathematics is not: it
is the content of Definition~\ref{def:relative-torsion} and
Theorem~\ref{thm:torsion-stokes} read geometrically.

\begin{definition}[Tearing of arithmetic motion]
\label{def:p0-tearing}
Let $\gamma$ and $\delta$ be two add--scale histories of a regular AES that are
scale-compatible in the sense of Section~\ref{sec:p0-acs-tearing}, and let
$\tau(\gamma,\delta)$ be their relative torsion.  The pair is said to \emph{tear}
the AES by $\tau(\gamma,\delta)$: the two histories induce the same linear part,
hence agree on the multiplicative content of the motion, while their additive
content differs by exactly $\tau(\gamma,\delta)$.
\end{definition}

The identification of that scalar defect with an area requires a second
hypothesis, and the two must not be merged.  By
Theorem~\ref{thm:torsion-stokes}, if $\gamma$ and $\delta$ are in addition
\emph{charge-compatible}, then $\tau(\gamma,\delta)$ equals the integral of the
weighted area form over any oriented filling of the closed chain
$C_\gamma-C_\delta$.  For a merely scale-compatible pair the chain
$C_\gamma-C_\delta$ is not closed, because the two paths have different
additive endpoints, so there is no such filling; the scalar defect
\eqref{eq:relative-torsion} remains defined, but it is not yet an area.

Three properties justify treating tearing as a geometric notion rather than a
bookkeeping defect.

\begin{enumerate}
  \item \emph{It exists only relative to the commutativization.}  In the AES
  itself, $\gamma$ and $\delta$ are simply two motions; there is no region
  bounded by them, because the AES is where the two rulers fail to commute.  The
  region appears only after passing to the ACS, and the weight of the filling is
  forced by the evaluation formula \eqref{eq:direct-acs-evaluation}.
  \item \emph{For charge-compatible pairs it is measured, not merely detected.}
  There $\tau(\gamma,\delta)$ is an exact weighted area
  \eqref{eq:torsion-area-integral}; for the elementary rectangle it is
  $\mu h(e^{\lambda k}-1)$, which is the discrete Baumslag--Solitar transport of
  \eqref{eq:p0-bs-relation} read as a defect.
  \item \emph{It is infinitesimally rigid.}  Its density is the constant
  $\mu\lambda$ of \eqref{eq:infinitesimal-order-defect}, which is also the
  bracket coefficient of the arithmetic frame
  \eqref{eq:arithmetic-frame-bracket-on-a}.  Section~\ref{sec:p0-contact}
  shows that this coefficient is the curvature of the specified horizontal
  connection, hence
  that tearing cannot be removed by any local recalibration of the two
  arithmetic directions in which both remain horizontal.
\end{enumerate}

The word \emph{tearing} is chosen because the two-dimensional picture is that of
a surface cut along the two motions: an additive edge and a multiplicative edge
that close up on the level of total charge but not on the level of motion.  The
standard description of a rip in a material is also a pair of paths that agree
far away and separate inside; the arithmetic version of that picture is
Definition~\ref{def:p0-tearing}.  As with ripple geometry, the terminology is
descriptive and asserts nothing beyond the displayed identities; what it adds is
a single name for the phenomenon whose exact measure is the ACS area, whose
infinitesimal density is $\mu\lambda$, and whose carrier in a punctured model is
the subject of Section~\ref{sec:p0-holed}.

\section{The Contact Structure of Tearing}\label{sec:p0-contact}
Section~\ref{sec:p0-acs-tearing} measured tearing by a weighted area in the
commutativization of the arithmetic motions.  That measurement is exact at every
finite scale, but it is stated in a space that has forgotten the current value.
This section recovers the local picture: a three-dimensional state space that
retains the value and distinguishes the two infinitesimal arithmetic directions,
carrying an Ehresmann connection over the two-dimensional direction plane and,
in the nondegenerate case, a contact form.  Tearing then appears a third time,
with the same density: as the curvature of that connection.

Fix real constants \(\mu\) and \(\lambda\), and let
\[
    \mathcal C=\mathbb R^3_{(u,v,a)},
    \qquad
    \pi:\mathcal C\longrightarrow\mathbb R^2_{(u,v)}.
\]
Here \(a\) is the current assignment value, while \(u\) and \(v\) parametrize
additive and multiplicative motion.  We orient \(\mathcal C\) by
\[
    du\wedge da\wedge dv.
\]

\subsection{The arithmetic contact form}

Define
\begin{equation}
    \alpha:=da-\mu\,du-\lambda a\,dv.
    \label{eq:arithmetic-contact-form}
\end{equation}
The equation \(\alpha=0\) says that a lifted base motion obeys the affine
propagation law.

\begin{proposition}[Contact nondegeneracy]
\label{prop:contact-form}
With the orientation \(du\wedge da\wedge dv\),
\begin{equation}
    \alpha\wedge d\alpha
       =\mu\lambda\,du\wedge da\wedge dv.
    \label{eq:contact-volume-sign}
\end{equation}
Hence \(\alpha\) is a contact form if and only if \(\mu\lambda\ne0\).
\end{proposition}

\begin{proof}
Since \(\mu\) and \(\lambda\) are constant,
\[
    d\alpha=-\lambda\,da\wedge dv.
\]
It follows that
\begin{align*}
    \alpha\wedge d\alpha
      &=(da-\mu\,du-\lambda a\,dv)
        \wedge(-\lambda\,da\wedge dv)\\
      &=\mu\lambda\,du\wedge da\wedge dv.
\end{align*}
This three-form is nowhere zero exactly when \(\mu\lambda\ne0\).
\end{proof}

The contact-isomorphism class is the standard local one; the arithmetic content
lies in the coordinates and in the preferred horizontal frame introduced
next.  Even in a degenerate case, \(\ker\alpha\) remains a well-defined
horizontal distribution, although it is then not contact.

\subsection{Horizontal lifts and the affine flow}

Set
\begin{equation}
    D_u:=\partial_u+\mu\partial_a,
    \qquad
    D_v:=\partial_v+\lambda a\partial_a.
    \label{eq:horizontal-arithmetic-fields}
\end{equation}
Then
\[
    \alpha(D_u)=\alpha(D_v)=0,
\]
and the two fields project respectively to \(\partial_u\) and \(\partial_v\).
Thus
\[
    \mathcal D:=\ker\alpha
       =\operatorname{span}\{D_u,D_v\}
\]
is an Ehresmann connection for \(\pi\).  Its additive and multiplicative flows
are
\begin{align}
    \Phi_u^h(u,v,a)&=(u+h,v,a+\mu h),
       \label{eq:additive-horizontal-flow}\\
    \Phi_v^k(u,v,a)&=(u,v+k,e^{\lambda k}a).
       \label{eq:multiplicative-horizontal-flow}
\end{align}

For a direction angle \(\theta\), define
\[
    D_\theta=\cos\theta\,D_u+\sin\theta\,D_v.
\]
If \((u(s),v(s),a(s))\) is tangent to \(D_\theta\), then
\[
    \frac{du}{ds}=\cos\theta,
    \qquad
    \frac{dv}{ds}=\sin\theta,
\]
and
\begin{equation}
    \frac{da}{ds}
       =\mu\cos\theta+\lambda a\sin\theta.
    \label{eq:contact-realizes-affine-flow}
\end{equation}
Thus the horizontal lift reproduces the continuous affine flow rather than
postulating a separate dynamics.

\subsection{Horizontal curvature}

\begin{theorem}[Curvature of the specified horizontal connection]
\label{thm:contact-curvature}
The preferred horizontal fields satisfy
\begin{equation}
    [D_u,D_v]=\mu\lambda\partial_a.
    \label{eq:horizontal-curvature-bracket}
\end{equation}
In particular, when \(\mu\lambda\ne0\), the horizontal distribution is not
integrable.  Its bracket defect is vertical and has constant coefficient
\(\mu\lambda\) in the arithmetic frame.
\end{theorem}

\begin{proof}
Using \eqref{eq:horizontal-arithmetic-fields},
\begin{align*}
    [D_u,D_v]
      &=[\partial_u+\mu\partial_a,
          \partial_v+\lambda a\partial_a]\\
      &=\mu\,\partial_a(\lambda a)\partial_a
        -\lambda a\,\partial_a(\mu)\partial_a\\
      &=\mu\lambda\partial_a.
\end{align*}
All remaining coordinate brackets vanish.  Since \(\partial_a\) is vertical
and is not contained in \(\ker\alpha\), the bracket is the vertical failure of
horizontal closure.
\end{proof}

The sign in \eqref{eq:horizontal-curvature-bracket} agrees with the
chronological convention of the preceding chapter.  Equivalently,
\[
    \alpha([D_u,D_v])=\mu\lambda,
    \qquad
    d\alpha(D_u,D_v)=-\mu\lambda.
\]
The two formulas have opposite signs by the identity
\(d\alpha(X,Y)=-\alpha([X,Y])\) for horizontal fields \(X,Y\).

\subsection{Open defects and closed horizontal loops}

The bracket is infinitesimal.  At finite scale there are two related, but
different, quantities.  First compare the two open lifts from \((u,v)\) to
\((u+h,v+k)\):
\begin{align*}
    \Phi_v^k\circ\Phi_u^h(u,v,a)
      &=(u+h,v+k,e^{\lambda k}(a+\mu h)),\\
    \Phi_u^h\circ\Phi_v^k(u,v,a)
      &=(u+h,v+k,e^{\lambda k}a+\mu h).
\end{align*}
Their assignment difference, with ``add then multiply'' taken first, is
\begin{equation}
    T_{\mathrm{open}}(h,k)
      =\mu h(e^{\lambda k}-1).
    \label{eq:exact-open-contact-defect}
\end{equation}
This is exactly the elementary ACS rectangle torsion with charge increments
\((\mu h,\lambda k)\).

Now perform the chronological four-step history
\[
    \mathsf A_h,\quad \mathsf M_k,\quad
    \mathsf A_{-h},\quad \mathsf M_{-k},
\]
where \(\mathsf A_h\) denotes the flow \(\Phi_u^h\) and
\(\mathsf M_k\) denotes \(\Phi_v^k\).  The base point returns to \((u,v)\),
and direct substitution gives
\begin{align*}
    a&\longmapsto a+\mu h
      \longmapsto e^{\lambda k}(a+\mu h)\\
     &\longmapsto e^{\lambda k}(a+\mu h)-\mu h
      \longmapsto a+\mu h(1-e^{-\lambda k}).
\end{align*}
The closed-loop vertical drift is therefore
\begin{equation}
    T_{\mathrm{closed}}(h,k)
       =\mu h(1-e^{-\lambda k})
       =e^{-\lambda k}T_{\mathrm{open}}(h,k).
    \label{eq:exact-closed-contact-drift}
\end{equation}
Thus the finite open comparison and the finite closed holonomy are not equal.
Here \(T_{\mathrm{closed}}\) is the source-normalized relative translation.
Converting it to the target frame gives
\(e^{\lambda k}T_{\mathrm{closed}}=T_{\mathrm{open}}\) exactly.

Figure~\ref{fig:contact-open-closed-commutator} keeps the two finite
constructions visually separate.  The square is drawn in the $(u,v)$ base;
the short vertical segments represent assignment fibers, not additional base
edges.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,
  openone/.style={-{Latex[length=2mm]},very thick,red!65!black},
  opentwo/.style={-{Latex[length=2mm]},very thick,blue!65!black},
  loop/.style={-{Latex[length=2mm]},very thick,green!45!black},
  fiber/.style={thick,black!55},
  every node/.style={font=\small}
]
  \node[font=\bfseries] at (-3.6,2.0) {open two-path comparison};
  \coordinate (o) at (-5,-0.45);
  \coordinate (ou) at (-3.45,-0.45);
  \coordinate (ouv) at (-3.45,1.1);
  \coordinate (ov) at (-5,1.1);
  \draw[openone] (o)--node[below,font=\scriptsize] {$\mathsf A_h$} (ou);
  \draw[openone] (ou)--node[right,font=\scriptsize] {$\mathsf M_k$} (ouv);
  \draw[opentwo] (o)--node[left,font=\scriptsize] {$\mathsf M_k$} (ov);
  \draw[opentwo] (ov)--node[below,font=\scriptsize] {$\mathsf A_h$} (ouv);
  \fill (o) circle (1.6pt) node[below left] {$(u,v)$};
  \fill (ouv) circle (1.6pt)
    node[above left,yshift=3pt,font=\scriptsize] {$(u+h,v+k)$};
  \draw[densely dotted,black!45] (ouv)--(-2.72,1.1);
  \draw[fiber] (-2.62,0.35)--(-2.62,1.45);
  \fill[blue!65!black] (-2.62,0.62) circle (1.7pt)
    node[right,font=\scriptsize] {$a_{\mathsf M\mathsf A}$};
  \fill[red!65!black] (-2.62,1.2) circle (1.7pt)
    node[right,font=\scriptsize] {$a_{\mathsf A\mathsf M}$};
  \draw[{Latex[length=1.6mm]}-{Latex[length=1.6mm]},black!60]
    (-2.82,0.62)--(-2.82,1.2)
    node[midway,left,font=\scriptsize] {$T_{\mathrm{open}}$};

  \node[font=\bfseries] at (2.6,2.0) {closed chronological lift};
  \coordinate (c0) at (1.2,-0.45);
  \coordinate (cu) at (2.75,-0.45);
  \coordinate (cuv) at (2.75,1.1);
  \coordinate (cv) at (1.2,1.1);
  \draw[loop] (c0)--node[below,font=\scriptsize] {$\mathsf A_h$} (cu);
  \draw[loop] (cu)--node[right,font=\scriptsize] {$\mathsf M_k$} (cuv);
  \draw[loop] (cuv)--node[above,font=\scriptsize] {$\mathsf A_{-h}$} (cv);
  \draw[loop] (cv)--node[left,font=\scriptsize] {$\mathsf M_{-k}$} (c0);
  \fill (c0) circle (1.6pt) node[below left] {$(u,v)$};
  \draw[densely dotted,black!45] (c0)--(3.48,-0.45);
  \draw[fiber] (3.58,-0.75)--(3.58,0.55);
  \fill (3.58,-0.48) circle (1.7pt)
    node[right,font=\scriptsize] {$a$};
  \fill[green!45!black] (3.58,0.25) circle (1.7pt)
    node[right,font=\scriptsize] {$a+T_{\mathrm{closed}}$};
  \draw[{Latex[length=1.6mm]}-{Latex[length=1.6mm]},black!60]
    (3.36,-0.48)--(3.36,0.25)
    node[midway,left,font=\scriptsize] {$T_{\mathrm{closed}}$};
  \node[align=center,font=\scriptsize] at (2.45,-1.5)
    {$T_{\mathrm{closed}}=e^{-\lambda k}T_{\mathrm{open}}$\\
     same infinitesimal density $\mu\lambda$};
\end{tikzpicture}
\caption{Open defect and closed holonomy in the contact model.  The two open
horizontal lifts have the same base endpoint but different assignment values.
The four-step closed base loop returns to its starting base point with a raw
vertical drift.  These finite quantities differ by the displayed scale factor;
converting the closed drift to the target frame gives the open defect, while
their infinitesimal densities agree as stated in the text.}
\label{fig:contact-open-closed-commutator}
\end{figure}

\subsection{The scalar horizontal differential}

For a smooth scalar field \(F\in C^\infty(\mathcal C)\), define
\begin{equation}
    \delta_HF
       :=dF-(\partial_aF)\alpha
       =(D_uF)\,du+(D_vF)\,dv.
    \label{eq:scalar-horizontal-differential}
\end{equation}
This is the ordinary differential restricted to horizontal directions and
written on the base coframe.  In particular,
\[
    \delta_Ha=\mu\,du+\lambda a\,dv.
\]

For scalar fields only, define the antisymmetrized second horizontal derivative
by
\begin{equation}
    \mathcal R_H(F)
      :=(D_uD_vF-D_vD_uF)\,du\wedge dv.
    \label{eq:horizontal-scalar-curvature-definition}
\end{equation}
This notation deliberately avoids presupposing an extension of \(\delta_H\) to
a graded complex.

\begin{proposition}[Curvature on scalar fields]
\label{prop:horizontal-differential-curvature}
For every \(F\in C^\infty(\mathcal C)\),
\begin{equation}
    \mathcal R_H(F)
      =\mu\lambda(\partial_aF)\,du\wedge dv.
    \label{eq:horizontal-scalar-curvature}
\end{equation}
In particular,
\[
    \mathcal R_H(a)=\mu\lambda\,du\wedge dv.
\]
\end{proposition}

\begin{proof}
By definition and Theorem~\ref{thm:contact-curvature},
\[
    \mathcal R_H(F)
       =[D_u,D_v](F)\,du\wedge dv
       =\mu\lambda(\partial_aF)\,du\wedge dv.
\]
Taking \(F=a\) proves the final formula.
\end{proof}

One may use \(\delta_H^2F\) as shorthand for
\(\mathcal R_H(F)\) after declaring this antisymmetrization convention.  It
does not mean that \(\delta_H\) has been defined on horizontal forms, nor does
it assert the existence of a nilpotent differential complex.  No such graded
calculus is required for the foundational result.

\subsection{Three levels of the same order defect}

\begin{proposition}[Finite and infinitesimal comparison]
\label{prop:torsion-curvature-synthesis}
For the elementary rectangle with additive side \(\mu h\) and logarithmic
multiplicative side \(\lambda k\), the following statements hold.
\begin{enumerate}
    \item The open affine defect equals the ACS weighted area exactly:
    \[
        T_{\mathrm{open}}(h,k)
          =\int_{[0,\mu h]\times[0,\lambda k]}
              e^{\lambda k-M}\,dA\wedge dM
          =\mu h(e^{\lambda k}-1),
    \]
    with oriented-chain interpretation when a side is negative.
    \item The closed chronological lift has exact drift
    \[
        T_{\mathrm{closed}}(h,k)
          =e^{-\lambda k}T_{\mathrm{open}}(h,k).
    \]
    Thus \(T_{\mathrm{closed}}\) is the source-normalized relative translation;
    its target-frame conversion agrees with the open defect, but the raw finite
    values generally differ.
    \item Both defects have the common infinitesimal density
    \[
        \lim_{(h,k)\to(0,0)}
          \frac{T_{\mathrm{open}}(h,k)}{hk}
        =\lim_{(h,k)\to(0,0)}
          \frac{T_{\mathrm{closed}}(h,k)}{hk}
        =\mu\lambda,
    \]
    where the quotients are taken for \(hk\ne0\).  This is the coefficient of
    \([D_u,D_v]\) and of \(\mathcal R_H(a)\).
\end{enumerate}
\end{proposition}

\begin{proof}
The first identity is Theorem~\ref{thm:torsion-stokes} applied to the elementary
rectangle, and its integral evaluates to
\[
    \mu h\int_0^{\lambda k}e^{\lambda k-M}\,dM
       =\mu h(e^{\lambda k}-1).
\]
The second identity is \eqref{eq:exact-closed-contact-drift}.  Finally,
\[
    \frac{e^{\lambda k}-1}{k}\longrightarrow\lambda,
    \qquad
    \frac{1-e^{-\lambda k}}{k}\longrightarrow\lambda,
\]
which proves the two limits.  The curvature identifications follow from
Theorem~\ref{thm:contact-curvature} and
Proposition~\ref{prop:horizontal-differential-curvature}.
\end{proof}

The synthesis has three layers, not one finite equality: exact target-frame open
affine torsion is measured by ACS weighted area; source-normalized closed horizontal
holonomy differs by an exact frame-conversion factor; and contact curvature is their common
infinitesimal limit.  The contact distribution alone supplies neither a
preferred complex structure nor a full analytic function theory.  The present
paper uses only the horizontal connection, its scalar differential, and its
curvature.

\begin{remark}[What the coefficient $\mu\lambda$ is and is not]
\label{rem:p0-curvature-not-contact-invariant}
The number $\mu\lambda$ is the bracket coefficient of the \emph{specified} horizontal
connection in the \emph{specified} arithmetic frame, and it is not a
contact-isomorphism invariant: by the Darboux theorem every contact form on a
three-manifold is locally equivalent to $dz-y\,dx$, and Appendix~\ref{app:p0-acs-contact}
exhibits that coordinate change explicitly for $\alpha$.  The arithmetic content
of \eqref{eq:arithmetic-contact-form} therefore lies in the coordinates, the
projection, the assignment, and the preferred horizontal frame, not in a new
local contact-isomorphism class.  In particular $\mu\lambda$ must not be
confused with the Gaussian curvature $K=-\lambda^2$ of the basic model
(Theorem~\ref{thm:basic-hyperbolic-aes}): the two numbers have different
dimensions, different carriers, and different invariance groups.  What
\eqref{eq:horizontal-curvature-bracket} does assert is intrinsic \emph{relative to
the declared structure}: the horizontal distribution is not integrable, so no
choice of coordinates can make both arithmetic directions straight while
keeping them horizontal.

A standard account of the local theory of contact structures, used only for this
comparison, is \cite{Etnyre2001IntroductoryLectures}; the elementary Darboux
computation needed here is carried out in the appendix and does not depend on
it.
\end{remark}

\begin{proposition}[The curvature form of the horizontal distribution]
\label{prop:p0-curvature-form}
Let $\mathcal D=\ker\alpha$ be the horizontal distribution of the arithmetic
contact model, and let $\pi(u,v,a)=(u,v)$ be the charge projection, whose
vertical bundle $\ker d\pi$ is spanned by $\partial_a$.  For horizontal vector
fields $X,Y$ define $\omega(X,Y)$ by the congruence
\begin{equation}\label{eq:p0-curvature-form-congruence}
  [X,Y]\equiv\omega(X,Y)\,\partial_a \pmod{\mathcal D} .
\end{equation}
Then:
\begin{enumerate}
  \item $\omega$ is a well-defined smooth $2$-form on $\mathcal D$: it is
  bilinear, alternating, and $C^\infty(\mathcal C)$-linear in each argument;
  \item in the arithmetic frame, $\omega(D_u,D_v)=\mu\lambda$;
  \item $\omega$ is unchanged when $\alpha$ is replaced by $\kappa\alpha$ for
  $\kappa\ne0$, and it is invariant under every diffeomorphism of $\mathcal C$
  that preserves the distribution, the charge projection, and the orientation of
  the vertical line;
  \item if a horizontal metric $h$ is declared and $h$ is rescaled to $\rho^2h$,
  then an $h$-orthonormal positively oriented frame scales by $\rho^{-1}$ and the
  number $\omega(e_u,e_v)$ scales by $\rho^{-2}$, while the form $\omega$ itself
  is unchanged.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $f\in C^\infty(\mathcal C)$ one has $[fX,Y]=f[X,Y]-Y(f)X$, and $Y(f)X$
is horizontal, so the class of $[X,Y]$ modulo $\mathcal D$ is unchanged;
alternation is immediate.  The vertical bundle is trivialized by $\partial_a$,
so the congruence determines a single smooth coefficient.  (2) is
Theorem~\ref{thm:contact-curvature}: $[D_u,D_v]=\mu\lambda\partial_a$, whose
class is already vertical, so $\omega(D_u,D_v)=\mu\lambda$.  (3) Replacing
$\alpha$ by $\kappa\alpha$ does not change $\ker\alpha$, and no factor of
$\alpha$ appears in \eqref{eq:p0-curvature-form-congruence}; a diffeomorphism
preserving the distribution maps horizontal fields to horizontal fields and
preserves the trivialization of $\ker d\pi$ up to the orientation sign.  (4) If
$h'=\rho^2h$ then $e'_u=\rho^{-1}e_u$ and $e'_v=\rho^{-1}e_v$ are
$h'$-orthonormal and positively oriented, so
$\omega(e'_u,e'_v)=\rho^{-2}\omega(e_u,e_v)$.
\end{proof}

\begin{remark}[What the curvature scalar is invariant under]
\label{rem:p0-curvature-invariance}
Proposition~\ref{prop:p0-curvature-form} answers precisely the question that
Remark~\ref{rem:p0-curvature-not-contact-invariant} raised.  The coefficient
$\mu\lambda$ is not a contact-isomorphism invariant, but neither is it a gauge
artifact of coordinates.  Two statements hold, and they concern different
invariance groups.

\begin{enumerate}
  \item On the contact side the canonical object is the $2$-form $\omega$ of
  \eqref{eq:p0-curvature-form-congruence}: it is determined by the distribution
  and the charge projection, and it is insensitive to the normalization of
  $\alpha$.  The \emph{number} $\mu\lambda$ is the value of $\omega$ on the
  $h$-orthonormal frame for the declared horizontal metric $h=du^2+dv^2$; it is
  therefore invariant under every transformation preserving the triple
  $(\mathcal D,h,\pi)$ together with the orientation and the horizontal area
  normalization, and its only residual freedom is the rescaling of $h$, with the
  explicit law $\rho^{-2}$ of (4).  A general contact transformation need not
  preserve $h$, and that is exactly why the number is not a contact invariant.
  \item On the arithmetic side the same number is a functional of the AES data
  alone: the canonical frame satisfies
  \[
    da\bigl([X_u,X_v]\bigr)=X_u(\lambda a)-X_v(\mu)=\mu\lambda
  \]
  by \eqref{eq:arithmetic-frame-bracket-on-a}, an identity that mentions no
  chart, no projection, and no normalization of any contact form.  Here the
  freedom is the choice of the pair $(\mu,\lambda)$ itself, which is part of the
  structure in Definition~\ref{def:regular-aes} rather than a choice of frame.
\end{enumerate}

So the correct phrase is not ``the curvature of the contact structure'' but
``the curvature scalar of the declared arithmetic frame and horizontal metric''.
Rescaling the arithmetic units changes $(\mu,\lambda)$: for instance
$(u,v,a)\mapsto(cu,dv,\kappa a)$ replaces $(\mu,\lambda)$ by
$(\mu c/\kappa,\lambda d)$ and multiplies $\mu\lambda$ by $cd/\kappa$.  Such a
rescaling changes the AES data, hence the model, rather than expressing one model
in another frame, which is the sense in which the theorem of
Section~\ref{sec:p0-contact} concerns a specified connection.
\end{remark}

\subsection{The contact model as a quotient of the basic model}
\label{subsec:p0-contact-quotient}

Sections~\ref{sec:p0-aes} and~\ref{sec:p0-contact} describe one object from two
sides: intrinsically, by the frame and metric of a regular AES, and locally, by
the three coordinates $(u,v,a)$ and the contact form.  The following five
relations make the correspondence exact for the basic model.  (The comparison
was proposed in a review of this paper's first version; it is stated here with
proofs, and it supersedes the earlier informal remark that the two descriptions
``describe one object''.)

Define
\begin{equation}\label{eq:p0-contact-quotient-map}
  Q:\mathcal C=\mathbb R^3_{(u,v,a)}\longrightarrow\mathbb H^2,
  \qquad
  Q(u,v,a)=(-ae^{-\lambda v},\,e^{-\lambda v})=(x,y).
\end{equation}

\begin{proposition}[The basic model is the Reeb quotient of the contact model]
\label{prop:p0-contact-quotient}
Let $\mu,\lambda>0$, and let $\alpha$, $D_u$, $D_v$, $\mathcal C$ be as in
\eqref{eq:arithmetic-contact-form} and \eqref{eq:horizontal-arithmetic-fields}.
Then:
\begin{enumerate}
  \item \emph{assignment compatibility:} $a_{\mathfrak E_0}\circ Q=a$, that is,
  $-x/y=a$ along $Q$;
  \item \emph{frame descent:} $Q_*D_u=X_u$ and $Q_*D_v=X_v$, where
  $X_u=-\mu y\partial_x$ and $X_v=-\lambda y\partial_y$ are the canonical frame
  \eqref{eq:hyperbolic-arithmetic-frame};
  \item \emph{horizontal length:}
  \[
    Q^*g_{\mu,\lambda}
    =\frac{(da-\lambda a\,dv)^2}{\mu^2}+dv^2,
    \qquad\text{so}\qquad
    \bigl.Q^*g_{\mu,\lambda}\bigr|_{\ker\alpha}=du^2+dv^2 ;
  \]
  \item \emph{the fibers of $Q$ are the Reeb lines:}
  $\ker dQ=\operatorname{span}(\partial_u)
  =\operatorname{span}(R_\alpha)$ with $R_\alpha=-\tfrac1\mu\partial_u$, and
  $Q$ is surjective with global section
  $(x,y)\mapsto\bigl(0,-\tfrac1\lambda\log y,\,-\tfrac xy\bigr)$;
  \item \emph{curvature is the hyperbolic area form:}
  \[
    d\alpha=-\mu\lambda\,Q^*\bigl(d\mathrm{vol}_{g_{\mu,\lambda}}\bigr),
    \qquad
    d\mathrm{vol}_{g_{\mu,\lambda}}=\frac{dx\wedge dy}{\mu\lambda y^2}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is immediate: $-x/y=ae^{-\lambda v}/e^{-\lambda v}=a$.

(2) Since $Q$ is independent of $u$ and $\partial_a Q=(-e^{-\lambda v},0)$,
$\partial_v Q=(a\lambda e^{-\lambda v},-\lambda e^{-\lambda v})$, we get
\[
  Q_*D_u=Q_*(\partial_u+\mu\partial_a)=\mu(-e^{-\lambda v},0)
        =(-\mu y,0)=X_u ,
\]
and
\[
  Q_*D_v=Q_*(\partial_v+\lambda a\partial_a)
        =(a\lambda e^{-\lambda v},-\lambda e^{-\lambda v})
         +\lambda a(-e^{-\lambda v},0)
        =(0,-\lambda e^{-\lambda v})=X_v .
\]

(3) Differentiating \eqref{eq:p0-contact-quotient-map},
\[
  dx=e^{-\lambda v}\bigl(-da+\lambda a\,dv\bigr)=y\bigl(-da+\lambda a\,dv\bigr),
  \qquad
  dy=-\lambda e^{-\lambda v}\,dv=-\lambda y\,dv .
\]
Substituting into $g_{\mu,\lambda}=(dx^2/\mu^2+dy^2/\lambda^2)/y^2$ gives the
first identity.  On $\ker\alpha$ one has $da=\mu\,du+\lambda a\,dv$, hence
$da-\lambda a\,dv=\mu\,du$ and the restriction is $du^2+dv^2$.

(4) The map $Q$ does not depend on $u$, and the pair
$(\partial_v Q,\partial_a Q)$ is independent because
$\det\begin{pmatrix}a\lambda e^{-\lambda v}&-\lambda e^{-\lambda v}\\
-e^{-\lambda v}&0\end{pmatrix}
=\lambda e^{-2\lambda v}\ne0$.  Hence $\ker dQ=\operatorname{span}(\partial_u)$.
Since $\alpha(R_\alpha)=-\mu\cdot(-1/\mu)=1$, $R_\alpha$ spans the same line, and
it is the Reeb field of $\alpha$.  Surjectivity and the displayed section follow
by solving $x=-ae^{-\lambda v}$, $y=e^{-\lambda v}$.

(5) By (3), $dx\wedge dy=y(-da+\lambda a\,dv)\wedge(-\lambda y\,dv)
=\lambda y^2\,da\wedge dv$.  Hence
\[
  Q^*\bigl(d\mathrm{vol}_{g_{\mu,\lambda}}\bigr)
  =\frac{dx\wedge dy}{\mu\lambda y^2}
  =\frac{da\wedge dv}{\mu},
\]
and $-\mu\lambda$ times it is $-\lambda\,da\wedge dv=d\alpha$, as computed in
the proof of Proposition~\ref{prop:contact-form}.
\end{proof}

Three points about the proposition deserve emphasis.  First, $Q$ is not the
charge projection $\pi(u,v,a)=(u,v)$ of the ACS discussion: $Q$ forgets the
Reeb direction $u$, whereas the ACS forgets the assignment $a$.  The two
projections have different fibers and different images, and neither factors
through the other.  Second, relation (2) says that the horizontal flow of the
contact model and the arithmetic motion of the basic model are the \emph{same}
curves, which is what makes the two derivations of
$\frac{da}{ds}=\mu\cos\theta+\lambda a\sin\theta$ --- the intrinsic one in
Theorem~\ref{thm:continuous-affine-flow} and the coordinate one in
\eqref{eq:contact-realizes-affine-flow} --- statements about one object rather
than two analogies.  Relation (3) adds that the horizontal metric pulled back to
the base coordinates is Euclidean, so the direction angle $\theta$ has the same
meaning in both derivations.  Third, the proposition is proved for the basic
model; it must not be read as asserting that every regular AES is a Reeb
quotient of a contact three-manifold, or that every AES carries such a
quotient.


\subsection{Legendre duality between the charge and Reeb quotients}
\label{subsec:legendre-duality}

Proposition~\ref{prop:p0-contact-quotient} places the charge projection
$\pi(u,v,a)=(u,v)$ of Section~8 and the Reeb quotient
$Q(u,v,a)=(-ae^{-\lambda v}, e^{-\lambda v})=(x,y)$ on a common three-dimensional
carrier $\mathcal{C}=\mathbb{R}^3_{(u,v,a)}$. The two maps forget complementary
directions: $\pi$ forgets the assignment fiber $\partial_a$, whereas $Q$ forgets
the Reeb direction $\partial_u$. We now record the exact sense in which they form
a conjugate Legendre pair for horizontal lifts of arithmetic histories.

In the natural charge coordinates $A=\mu u$ and $M=\lambda v$, the arithmetic
contact form~\eqref{eq:arithmetic-contact-form} and its rescaled companion $e^{-M}\alpha$
satisfy the two exact decompositions
\begin{align}
  \alpha &= da - dA - a\,dM, \label{eq:legendre-hamilton} \\
  e^{-M}\alpha &= d\!\left(e^{-M}a\right) - e^{-M}dA. \label{eq:legendre-lagrange}
\end{align}
Since $e^{-M}>0$ everywhere on $\mathcal{C}$, both one-forms define the same
horizontal distribution $\mathcal{D}=\ker\alpha$. Along any piecewise smooth
horizontal curve $\tilde{\gamma}$ in $\mathcal{C}$, both~\eqref{eq:legendre-hamilton}
and~\eqref{eq:legendre-lagrange} vanish identically. Notice that the quantity
$\hat{a}:=e^{-M}a=-x$ in~\eqref{eq:legendre-lagrange} is simultaneously the
source-normalized assignment and minus the horizontal coordinate of the basic
hyperbolic model $\mathfrak{E}_0$ under $Q$.

\begin{theorem}[Dual tearing and Reeb drift]
\label{thm:legendre-dual-tearing}
Let $\tilde{\gamma}_1$ and $\tilde{\gamma}_2$ be piecewise smooth horizontal lifts
in $\mathcal{C}$ starting at a common initial state $(u_0,v_0,a_0)$, with projected
charge chains $C_i=\pi\circ\tilde{\gamma}_i$ in $\mathcal{A}$ and projected state
paths $\bar{\gamma}_i=Q\circ\tilde{\gamma}_i$ in $\mathbb{H}^2$.
\begin{enumerate}
  \item \emph{(Fixed-charge comparison in $\mathcal{A}$).} Suppose $\tilde{\gamma}_1$
  and $\tilde{\gamma}_2$ are charge-compatible, so that $C_1$ and $C_2$ share their
  terminal point $(A_*,M_*)$. Then their terminal states lie in the same $\pi$-fiber
  and their vertical assignment defect is
  \begin{equation}\label{eq:dual-value-tearing}
    a(\tilde{\gamma}_1(1)) - a(\tilde{\gamma}_2(1))
    = e^{M_*}\int_{C_1 - C_2} e^{-M}\,dA
    = \int_{\Sigma_{12}} e^{M_* - M}\,dA\wedge dM,
  \end{equation}
  for any oriented piecewise smooth two-chain $\Sigma_{12}$ in $\mathcal{A}$ with
  $\partial\Sigma_{12}=C_1-C_2$.

  \item \emph{(Fixed-state comparison in $\mathbb{H}^2$).} Suppose instead that
  $\tilde{\gamma}_1$ and $\tilde{\gamma}_2$ are state-compatible under $Q$, so that
  $\bar{\gamma}_1$ and $\bar{\gamma}_2$ reach the same terminal point
  $p_*=(x_*,y_*)\in\mathbb{H}^2$, equivalently the same terminal pair $(M_*,a_*)$.
  Then their terminal states lie in the same Reeb fiber $Q^{-1}(p_*)$, and their
  additive charge drift $\Delta A := A(\tilde{\gamma}_1(1)) - A(\tilde{\gamma}_2(1))
  = \mu\big(u(\tilde{\gamma}_1(1)) - u(\tilde{\gamma}_2(1))\big)$ satisfies
  \begin{equation}\label{eq:dual-reeb-drift}
    \Delta A
    = -\int_{\bar{\gamma}_1 - \bar{\gamma}_2} a\,dM
    = -\int_{\Omega_{12}} da\wedge dM
    = -\mu\lambda \int_{\Omega_{12}} d\mathrm{vol}_{g_{\mu,\lambda}},
  \end{equation}
  for any oriented piecewise smooth two-chain $\Omega_{12}$ in $\mathbb{H}^2$ with
  $\partial\Omega_{12}=\bar{\gamma}_1-\bar{\gamma}_2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Integrating $e^{-M}\alpha=0$ in the form~\eqref{eq:legendre-lagrange} along
each horizontal lift gives
\[
  e^{-M_*}a(\tilde{\gamma}_i(1)) - e^{-M_0}a_0 = \int_{C_i} e^{-M}\,dA, \qquad i=1,2.
\]
Subtracting the two identities cancels the initial term, and multiplying by $e^{M_*}$
gives the first equality in~\eqref{eq:dual-value-tearing}. The second equality follows
by Stokes' theorem as in Theorem~\ref{thm:torsion-stokes}.

(2) Integrating $\alpha=0$ in the form~\eqref{eq:legendre-hamilton} along each
horizontal lift gives
\[
  A(\tilde{\gamma}_i(1)) - A_0 = \big(a(\tilde{\gamma}_i(1)) - a_0\big) - \int_{\bar{\gamma}_i} a\,dM, \qquad i=1,2.
\]
Under state compatibility in $\mathbb{H}^2$, both lifts terminate at the same
$y_*=e^{-M_*}$ and the same $a_*=-x_*/y_*$, so the boundary term $a_*-a_0$ cancels
upon subtraction. This proves the line-integral formula in~\eqref{eq:dual-reeb-drift}.
Applying Stokes' theorem on $\mathbb{H}^2$ gives the integral of $-da\wedge dM =
-\lambda\,da\wedge dv$. By Proposition~\ref{prop:p0-contact-quotient}(5),
$-\lambda\,da\wedge dv = d\alpha = -\mu\lambda\,Q^*(d\mathrm{vol}_{g_{\mu,\lambda}})$,
which yields the hyperbolic area identity.
\end{proof}

\begin{remark}[Unification of Theorem~8.6 and Theorem~8.9]
Theorem~\ref{thm:legendre-dual-tearing} shows that the two basic non-commutativity
phenomena of Section~8 are Legendre-conjugate readings of the same contact curvature:
\begin{itemize}
  \item Holding the commutative charge endpoint $(A_*,M_*)$ fixed projects the
  order defect onto the assignment fiber $\ker d\pi = \mathrm{span}(\partial_a)$,
  recovering the weighted ACS area of Theorem~\ref{thm:torsion-stokes}.
  \item Holding the evaluated hyperbolic state $p_*\in\mathbb{H}^2$ fixed projects
  the order defect onto the Reeb fiber $\ker dQ = \mathrm{span}(\partial_u)$,
  measuring the failure of the additive charge to descend to the motion group.
  For the elementary kernel word $h(p,q)=M_q A_p M_{-q} A_{-e^{-q}p}\in\ker\nu$
  of Theorem~\ref{thm:p0-descent}, the two prefixes $\gamma_1=(M_q,A_p)$ and
  $\gamma_2=(A_{e^{-q}p},M_q)$ connect $(0,a_0)$ to the same state $(q, e^q a_0 + p)$
  in $\mathbb{H}^2$, and~\eqref{eq:dual-reeb-drift} evaluates their Reeb drift
  $-\int_{\bar{\gamma}_1-\bar{\gamma}_2} a\,dM = p(1-e^{-q})$ as the hyperbolic area
  of the enclosed strip.
\end{itemize}
Notice also the structural complement to Proposition~\ref{prop:p0-surface-does-not-close}:
whereas a charge-compatible rectangle remains open on $\mathbb{H}^2$, a state-compatible
pair closes on $\mathbb{H}^2$ and opens instead along the Reeb fiber in $\mathcal{C}$.
\end{remark}

\section{Beyond Linear Language}\label{sec:p0-beyond-linear}
The picture developed so far is deliberately written in the language of
surfaces, metrics, vector fields, and contact forms.  That language is
convenient, and it is also, in a precise sense, too small.  This section records
two elementary obstructions that explain why we do not take linear language
(manifolds, tangent spaces, Lie groups, and character theory built on modules)
as the foundation of AEG, and it records the alternative that a companion
programme, process geometry, has begun to develop.  The obstructions are
theorems; the alternative is a structural proposal, and the two are kept apart
throughout.

\subsection{Two obstructions to linear language}

The first obstruction concerns the Lie-algebraic reading of the arithmetic
tower.  Addition and multiplication are the first two ranks of that tower: an
additive step moves the assignment by a constant, a multiplicative step scales
it.  On the positive assignment line $a>0$ these two kinds of motion are
generated by
\[
  A=\partial_a,
  \qquad
  M=a\partial_a .
\]
Together with the third rank, multiplication viewed as an endomorphism of
addition, they generate more than a three-dimensional Lie algebra.

\begin{proposition}[The arithmetic generators do not close]
\label{prop:p0-arithmetic-generators}
Let
\[
  A=\partial_a,
  \qquad
  M=a\partial_a,
  \qquad
  P=a\log a\,\partial_a
\]
be defined for $a>0$.  Then
\[
  [A,M]=A,
  \qquad
  [M,P]=M,
  \qquad
  [A,P]=(1+\log a)\partial_a .
\]
The last field does not lie in the real span of $A,M,P$, and the Lie algebra
generated by $A,M,P$ is infinite-dimensional.
\end{proposition}

\begin{proof}
The three brackets are direct: for any smooth $f$,
\[
  [A,M]f=\partial_a\!\left(a f'\right)-a\partial_a f'=f' ,
\]
\[
  [M,P]f=a\partial_a\!\left(a\log a\,f'\right)
        -a\log a\,\partial_a\!\left(a f'\right)
        =a f' ,
\]
\[
  [A,P]f=\partial_a\!\left(a\log a\,f'\right)
        -a\log a\,\partial_a f'
        =\left(1+\log a\right)f' .
\]

For the last claim, suppose first that $(1+\log a)\partial_a=\alpha A+\beta M+\gamma P$
for constants $\alpha,\beta,\gamma$.  Equivalently
$1+\log a=\alpha+\beta a+\gamma a\log a$ for all $a>0$.  Letting
$a\to0^{+}$ makes the left-hand side tend to $-\infty$ while the right-hand
side tends to $\alpha$, a contradiction.  Hence the generated Lie algebra is
strictly larger than $\operatorname{span}\{A,M,P\}$.

More is true, and the argument is shorter than the one just given: it suffices
to iterate $\operatorname{ad}_A$ on $P$.  The derived algebra is closed under
$\operatorname{ad}_A$, and $P=a\log a\,\partial_a$ belongs to it, so it contains
\[
  \operatorname{ad}_A^{\,n}(P)
  =\frac{d^n}{da^n}\bigl(a\log a\bigr)\,\partial_a
  =(-1)^n(n-2)!\,a^{1-n}\,\partial_a,
  \qquad n\ge2 ,
\]
where the derivative is computed for $a>0$.  Hence the derived algebra contains
$a^{-1}\partial_a,\ a^{-2}\partial_a,\ a^{-3}\partial_a,\ldots$, and these
fields are real-linearly independent on every nonempty open subinterval of
$a>0$: multiplying a finite linear relation by a sufficiently high power of $a$
turns it into the vanishing of a polynomial.  Therefore the Lie algebra
generated by $A$ and $P$ alone is infinite-dimensional, and so is the algebra
generated by $A,M,P$; the dilation $M$ is not needed for this conclusion.
\end{proof}

The three generators have the following arithmetic readings, which fix the
calibration of this section.  $A$ generates translation of the assignment
($a\mapsto a+s$).  $M$ generates multiplication by a positive constant
($a\mapsto e^{s}a$), so its parameter is the logarithm of the multiplier, which
is why the multiplicative data enter the ACS as a logarithmic charge.  $P$
generates the one-parameter group of power maps: its flow solves
$\dot a=a\log a$, hence
\[
  a(t)=a(0)^{\,e^{t}} .
\]
Thus $P$ moves the \emph{exponent} of the assignment, and it is the infinitesimal
form of the third rank of the arithmetic tower, in which multiplication is
iterated.  We use ``third rank'' here as a name for this calibration only; no
classification of arithmetic ranks is attempted in this paper.

The consequence for this paper is narrow but decisive.  A finite-dimensional Lie
group acting locally near the assignment line has a finite-dimensional Lie
algebra of fundamental vector fields.  If the rank-one, rank-two, and rank-three
motions above were all fundamental vector fields of one such action, then their
Lie closure — infinite-dimensional by Proposition~\ref{prop:p0-arithmetic-generators}
— would have to be finite-dimensional.  Hence no finite-dimensional Lie group
action realizes all three motions simultaneously.

Two weaker statements must not be confused with that one, and the distinction
matters for everything that follows.  First, a finite-dimensional \emph{manifold} can
carry infinitely many vector fields: the three fields above are defined on the
one-dimensional half-line $a>0$, and every smooth manifold has an
infinite-dimensional space of vector fields.  What is excluded is a
finite-dimensional Lie \emph{algebra of fundamental fields}, not a finite-dimensional
carrier.  Second, linear language is not thereby refuted.  The affine sector has
the faithful two-dimensional matrix representation
$\bigl(\begin{smallmatrix}\Phi&\xi\\0&1\end{smallmatrix}\bigr)$ used throughout
Section~\ref{sec:p0-affine-cocycles}, and it does detect order defects; the
non-abelian representation theory of that group is not touched by
Proposition~\ref{prop:p0-arithmetic-generators}.  The boundary established here
is the boundary of finite-dimensional Lie-group closure, and it says only that
the arithmetic tower cannot be \emph{linearized into a finite-dimensional Lie
algebra without loss}.

The second obstruction concerns what an observable of the \emph{commutativized} data
can see.  It is the obstruction that makes the tearing of
Section~\ref{sec:p0-acs-tearing} irreducible in that class of descriptions.

\begin{proposition}[Observables of the charge endpoint cannot see tearing]
\label{prop:p0-characters-cannot-see-tearing}
Let $f:\mathbb R^2\to X$ be any function whatsoever of the charge endpoint, and
let $\gamma,\delta$ be charge-compatible add--scale histories with common charge
$(A_*,M_*)$.  Then
\[
  f(A_\gamma,M_\gamma)=f(A_\delta,M_\delta),
\]
while their evaluation defect is the relative torsion
\[
  \nu_x(\gamma)-\nu_x(\delta)=\tau(\gamma,\delta),
\]
which is independent of $x$ and need not vanish.  Consequently no observable
that factors through the charge endpoint can detect tearing.
\end{proposition}

\begin{proof}
The first display is immediate from charge compatibility.  The second is
Proposition~\ref{prop:relative-torsion-independent}.  Nonvanishing is witnessed
by the elementary rectangle: for $\gamma=(\mathsf A_p,\mathsf M_q)$ and
$\delta=(\mathsf M_q,\mathsf A_p)$ one has $\tau(\gamma,\delta)=p(e^{q}-1)$,
which is nonzero whenever $p\ne0$ and $q\ne0$.
\end{proof}

Characters of the charge group are the special case $X=S^1$ with $f$
multiplicative, so Proposition~\ref{prop:p0-characters-cannot-see-tearing}
subsumes them; but the statement is deliberately stated for arbitrary functions,
because its content is not about representation theory.  It is about a
forgetting map: the charge endpoint is the image of the history under the
map \eqref{eq:direct-acs-evaluation}'s charges, and any observable of the image
loses whatever the map forgot.  Two consequences should be stated together to
avoid overreading the proposition.

First, the proposition does \emph{not} say that no linear description can see
tearing.  On the contrary, the affine matrix
$\bigl(\begin{smallmatrix}\Phi&\xi\\0&1\end{smallmatrix}\bigr)$ of
Section~\ref{sec:p0-affine-cocycles} is faithful on the affine sector, the
target-frame translation $\xi$ is precisely the coordinate in which the
two-history defect is measured, and $\xi$ is \emph{not} a function of the charge
endpoint: the charge endpoint gives the scale coordinate alone.  What is
excluded is a description that first passes to the commutative charges and then
reads a (scalar or vectorial) observable of them.

Second, the measure of what such a description loses is exactly the ACS area of
Theorem~\ref{thm:torsion-stokes}: for charge-compatible pairs the defect equals
the weighted area between the two charge paths.  So the correct summary is not
that characters fail, but that the commutativization has a price, and the price
is computable.

\subsection{What process geometry proposes instead}
\label{subsec:p0-beyond-linear-proposals}

The companion programme process geometry develops a vocabulary for exactly this
situation, and the vocabulary is quotable \cite{Yuan2026ProcessGeometry}.  Its
central methodological statement is that geometry is not supplied in advance but
generated by the process and by what its observers can distinguish; and that no
familiar structure may be imported into a \emph{native} description merely because it
is familiar:

\begin{itemize}
  \item geometry enters "because process generation and observer-relative
  distinguishability acquire stable relational, local, and compositional
  structure---not because a manifold, metric, coordinate system, or arithmetic
  model was supplied in advance";
  \item "no level should be imported merely because the next level is
  mathematically familiar";
  \item the public vocabulary deliberately contains \emph{no} group or Lie-group
  hierarchy, \emph{no} general representation hierarchy, and \emph{no} spectrum or
  eigenmode ontology; those "may become justified later, but only after an
  executable vignette requires it";
  \item where a classical mechanism (power series, ordinary polynomial algebra,
  matrix linearization, Fourier or spectral methods, generic computer algebra)
  is used, it must be declared as such and accompanied by a \emph{lowering witness}
  scoped to the exact task and lane, rather than silently acquiring the status
  of native structure.
\end{itemize}

Two features of that programme are relevant to AEG, and only two are claimed
here.

\emph{First, it introduces structure without presupposing a linear carrier.}  A
process is a generation rule; a history is what that rule produces; a task
selects which distinctions matter; and the resulting quotient, when it is
stable, may be \emph{objectified} into a new primitive of the next rank.  The
vocabulary is deliberately non-linear: it speaks of presentations, semantic
compression, rank raising, and rank lowering, and its stated obligations are
compositional (a higher-rank composition must remain interpretable at the lower
rank) rather than algebraic in the module-theoretic sense.

\emph{Second, it records an obstruction of the same shape as
Proposition~\ref{prop:p0-characters-cannot-see-tearing}.}  Its finite-family
layer introduces families with a parameter composition law, together with
one-dimensional response objects, and then states plainly that such
one-dimensional scalar response is \emph{not} sufficient to encode the additive
--multiplicative interaction while retaining a nontrivial translation response;
the layer stops at that obstruction instead of enlarging the ambient linear
structure.  The shape is the same as ours: a \emph{scalar} observable of a
commutative label fails, while a non-scalar description succeeds.  In our
setting the non-scalar description is the affine matrix of
Section~\ref{sec:p0-affine-cocycles}; the finite-family layer's declaration
that its object "does not require inverses, topology, Haar measure, Lie algebra,
commutativity, or even a group structure" is a statement about what that layer
deliberately does \emph{not} assume, not evidence that such structures are
unavailable.

\subsection{Exact calibrations that meet this paper's laws}

The proposals above would be of little use if they did not meet the identities
proved here.  They do, and in one case the match is literal.

\begin{enumerate}
  \item \emph{The discrete transport law.}  In the calibration of the companion
  programme, the objectified multiplication acts on translation by
  \[
    D_kT_a=T_{ka}D_k ,
  \]
  and the mixed language generated by both is the positive affine monoid
  $\mathbb Z\rtimes\mathbb N_{>0}$.  This is exactly the relation
  \eqref{eq:p0-bs-relation} of Section~\ref{sec:p0-aes}, read in the equivalent
  direction convention:
  \[
    \mathsf Y_k\,\mathsf X_s\,\mathsf Y_k^{-1}=\mathsf X_{ks},
  \]
  with $D_k=\mathsf Y_k$ and $T_a=\mathsf X_a$.  The two programmes therefore
  meet at the same discrete law, one derived from the arithmetic grid and the
  other from a rank-lowering obligation.
  \item \emph{The infinitesimal transport law.}  In the continuous form the same
  structure appears as $S_sT_t=T_{e^st}S_s$ together with the algebra relation
  $[A,M]=A$ for $A=\partial_a$ and $M=\partial_v+a\partial_a$.  This is the
  affine structure equation already used in Section~\ref{sec:p0-aes}.  It must
  not be confused with the horizontal bracket
  \eqref{eq:horizontal-noncommutation}: the latter is the curvature of the
  horizontal distribution in the three-dimensional contact model of
  Section~\ref{sec:p0-contact}, whereas $[A,M]=A$ is a bracket on the base
  algebra of the two arithmetic motions.  The two are related --- both have the
  same coefficient $\mu\lambda$ in the arithmetic frame --- but they are
  different objects, and the identification is not made here.
  \item \emph{Non-integrability in a second calibration.}  The companion
  programme also records the exact local obstruction
  \[
    \vartheta=dz-x\,dy,
    \qquad
    X=\partial_x,
    \qquad
    Y=\partial_y+x\partial_z,
    \qquad
    [X,Y]=\partial_z,
    \qquad
    \vartheta([X,Y])=1 .
  \]
  Since $d\vartheta=-dx\wedge dy$, one has
  $\vartheta\wedge d\vartheta=\pm\,dx\wedge dy\wedge dz\ne0$: $\vartheta$ is a
  contact form whose kernel does not close, exactly as for the arithmetic
  contact form \eqref{eq:arithmetic-contact-form}.  The two forms are not the
  same object --- in $\alpha$ the multiplier of the multiplicative direction is
  the assignment $a$ itself, whereas in $\vartheta$ the coefficient $x$ is an
  independent coordinate --- but the non-integrability pattern is identical:
  a Pfaffian form on a three-dimensional space whose kernel is spanned by two
  fields that fail to close, with a nonzero constant bracket component.  The
  same pattern therefore appears in a calibration where no arithmetic assignment
  is present at all, which is evidence that the phenomenon belongs to the two
  directions rather than to the assignment.
\end{enumerate}

These three items are exact computations, not proposals.  Their status is
nevertheless local to their own calibration: they are recorded in a research
repository whose own maturity labels are, for the items cited, of the kind
"precise conjecture" and "research calibration", and this paper does not promote
them.

\subsection{Status and non-claims}

For the avoidance of doubt, this section claims the following and nothing more.

\begin{itemize}
  \item Proposition~\ref{prop:p0-arithmetic-generators} and
  Proposition~\ref{prop:p0-characters-cannot-see-tearing} are proved above, by
  elementary computation, in this paper.
  \item The vocabulary of Subsection~\ref{subsec:p0-beyond-linear-proposals} is a
  \emph{structural proposal}: it is a way of organizing the construction of
  non-linear descriptions, imported from a companion programme and used here as
  a language, not as a theorem about AEG.
  \item This section does not claim that manifolds, metrics, Lie groups,
  modules, or characters are illegitimate in AEG.  Sections~\ref{sec:p0-aes},
  \ref{sec:p0-acs-tearing}, and~\ref{sec:p0-contact} use all of them, and use
  them with proofs.  What is refused is their status as ontology: no linear
  structure is imported into a foundational claim without a derivation of its
  transport at the arithmetic rank in question.
  \item This section does not claim any universality of arithmetic-generated
  geometry, and it does not import the companion programme's own open
  conjectures.  Where that programme states that a claim is not established, the
  same claim is not established here.
  \item No efficiency, complexity, or approximation statement is made.  The two
  propositions above are structural obstructions, and an obstruction is not a
  lower bound: no conclusion about computational cost follows from them, in
  either direction.
\end{itemize}

\section{Holed Arithmetic Expression Spaces and the Language of Tearing}\label{sec:p0-holed}
The geometry of Section~\ref{sec:p0-aes} is developed on the basic model, which
is complete and unpunctured: $\mathfrak E_0$ has no point at which the
arithmetic structure fails.  (The one-puncture model $\mathfrak E_1$ of
Example~\ref{ex:p0-e1-model} already leaves the regular category, and is the
case this chapter generalizes.)  This chapter develops the opposite situation through explicit punctured
models and the vocabulary proposed for them.  Its exact local constructions
are kept distinct from a register of six computed witnesses, each with its
own status.  The finite-type construction and reconstruction interface follow
in Section~\ref{sec:p0-compactification}.  The interpretive reading of those
witnesses --- the language of tearing --- is presented as a structural proposal,
and Subsection~\ref{subsec:p0-holed-nonclaims} lists what is not established.

\subsection{Punctured arithmetic expression spaces}
\label{subsec:p0-holed-definition}

\begin{definition}[Punctured arithmetic expression space]
\label{def:p0-punctured-aes}
Let $\overline M$ be an oriented smooth surface, let $S\subset\overline M$ be a
finite set of points, and put $M=\overline M\setminus S$.  Suppose given a
smooth Riemannian metric $g$ on $M$, a function $a:M\to\mathbb R$ that is smooth
on $M$, and constants $\mu\ne0$, $\lambda$, such that
\begin{enumerate}
  \item $(M,g,a;\mu,\lambda)$ is a regular AES in the sense of
  Definition~\ref{def:regular-aes}, and
  \item for every $p\in S$, no neighbourhood $U$ of $p$ in $\overline M$ admits
  extensions of $g|_{U\cap M}$ and $a|_{U\cap M}$ to smooth data
  $\widetilde g,\widetilde a$ on $U$ for which
  $(U,\widetilde g,\widetilde a;\mu,\lambda)$ is a regular AES.
\end{enumerate}
Then $(\overline M,S,g,a;\mu,\lambda)$ is called a \emph{punctured arithmetic
expression space}, and the points of $S$ are its \emph{punctures}.  When
$|S|=k$ we write $\mathfrak E_k$ for it, in the descriptive sense of
Convention~\ref{conv:p0-model-labels}.
\end{definition}

The ambient surface and the data are deliberately separated: the regular AES is
given only on the punctured surface $M$, so that condition (ii) is a genuine
requirement rather than a contradiction.  A puncture is not any point that has
been deleted, but a point at which the regular structure genuinely cannot be
continued.  This is the finite-point case of the singular arithmetic expression
space of Paper~I; the general singular theory, the classification of singular
germs, and everything concerning tubes, braids, and knot invariants belong to
Paper~I and Paper~III.  The notion is specialized here for one reason only: the
arithmetic motions of Subsection~\ref{subsec:p0-point-paths} are defined on the
punctured surface, and the question of what happens to them at a puncture is a
question about AES.

The first example is the one-puncture model of Example~\ref{ex:p0-e1-model}: the
unit disc with the complete Poincar\'e metric and the radial assignment
$a_{\mathbb D}=\frac{2\mu}{\lambda}\rho/(1-\rho^2)$, whose metric extends
smoothly across the centre while the assignment does not.  There $S=\{0\}$ and
the regular locus is $\mathbb D\setminus\{0\}$.  Two features of that example
are worth recording here, because they are typical of punctured models.  First,
the extended metric is complete on $\mathbb D$ while its restriction to
$\mathbb D\setminus\{0\}$ is \emph{not} complete: the puncture is at finite
distance from every interior point, so the incompleteness is caused by the
deletion and not by the geometry.  Second, the assignment has a finite limit at
the puncture (here $0$) but no $C^1$ extension, so the failure is a failure of
differentiability rather than of continuity.  Both statements are verified in
Paper~I together with the model.

\subsection{The local shape of a puncture}
\label{subsec:p0-holed-tangent-cone}

A puncture is not merely a missing point; at least in the example that has been
computed in detail, it carries a definite local shape.  The following statement
is exact.

\begin{proposition}[Tangent cone of the four limiting circles]
\label{prop:p0-puncture-tangent-cone}
Fix $\rho>0$ and consider the four circles through the origin
\[
  C_\pm:\ x^2+y^2\mp2\rho y=0,
  \qquad
  D_\pm:\ x^2+y^2\mp2\rho x=0 .
\]
Write $S_2=x^2+y^2$ and let
\[
  P=\bigl(S_2^2-4\rho^2y^2\bigr)\bigl(S_2^2-4\rho^2x^2\bigr)
\]
be the defining polynomial of their union.  Then
\[
  P=S_2^4-4\rho^2S_2^3+16\rho^4x^2y^2 ,
\]
so the lowest-degree homogeneous part of $P$ is $16\rho^4x^2y^2$.  Consequently
the tangent cone of the union at the origin is
\[
  (xy)^2=0 ,
\]
that is, the two coordinate axes, each with multiplicity two.
\end{proposition}

\begin{proof}
The four circles are $S_2=\pm2\rho y$ and $S_2=\pm2\rho x$, whose defining
polynomials are $S_2^2-4\rho^2y^2$ and $S_2^2-4\rho^2x^2$ respectively; the
product is $P$.  Expanding,
\[
  \bigl(S_2^2-4\rho^2y^2\bigr)\bigl(S_2^2-4\rho^2x^2\bigr)
  =S_2^4-4\rho^2S_2^2(x^2+y^2)+16\rho^4x^2y^2
  =S_2^4-4\rho^2S_2^3+16\rho^4x^2y^2 ,
\]
since $S_2^2(x^2+y^2)=S_2^3$.  The terms have degrees eight, six, and four, so
the lowest-degree part is $16\rho^4x^2y^2$, whose zero set is $xy=0$ counted
twice.
\end{proof}

Two remarks, both used below.  First, the two circles of the same family are
tangent at the origin, so the origin is a degenerate point of each family, while
circles of different families cross there with tangent lines $x=0$ and $y=0$;
the tangent cone is the union of those two lines.  Second, the tangent cone is
\emph{reducible with multiplicity}: it is the square of a product of two distinct
linear forms.  The computation is recorded in the exploration register of the
programme \cite{Yuan2026AEGHoleRegister}; the identity above is verified here
directly.

\subsection{An explicit punctured model with four zero branches}
\label{subsec:p0-four-circle-model}

The review of this paper observed, correctly, that the tangent cone above was a
statement about a curve configuration with no arithmetic expression space
attached to it.  The gap is now closed: the configuration is exactly the zero
locus of an explicit punctured AES.  We need one general fact first.

\begin{lemma}[The gradient never vanishes in a regular AES]
\label{lem:p0-gradient-nonvanishing}
In a regular AES $\mathfrak E=(M,g,a;\mu,\lambda)$ one has $\nabla a\ne0$
everywhere on $M$; indeed $|\nabla a|_g^2=\mu^2+\lambda^2a^2\ge\mu^2>0$.  Hence,
when $M$ is boundaryless, \emph{every} level set of $a$ is a smooth embedded
curve.  The regular-zero theorem of Paper~I is the case of level zero.
\end{lemma}

\begin{proof}
Both sides of the eikonal identity are non-negative and the right-hand side is at
least $\mu^2>0$, so $\nabla a$ does not vanish.  The regular-value theorem then
applies at every level, not only at $0$.
\end{proof}

The next theorem gives a conditional answer to the canonicality question.
Both smooth extension of the assignment and extension of the conformal
background are required.  The latter hypothesis repairs the statement printed
in the September 22 version: constructing a new AES metric does not by itself
extend the prescribed metric.

\begin{theorem}[Critical punctures with an extending conformal background]
\label{thm:p0-punctures-are-critical}
Let $(\overline M,S,g,a;\mu,\lambda)$ be a punctured AES in the sense of
Definition~\ref{def:p0-punctured-aes}, and suppose that $a$ extends to a smooth
function $\widetilde a$ on $\overline M$.  Suppose in addition that, near each
$p\in S$, the given metric $g$ is conformal on $U\setminus S$ to a smooth
Riemannian metric $g_0$ on a neighbourhood $U$ of $p$, with $g_0$ non-degenerate
at $p$.  Then
\begin{equation}\label{eq:p0-punctures-are-critical}
  S=\bigl\{p\in\overline M:\ d\widetilde a(p)=0\bigr\} .
\end{equation}
Within this conformal-background class, the puncture set is determined by the
assignment and its cardinality is the number of critical points of
$\widetilde a$ in $\overline M$.
\end{theorem}

\begin{proof}
For the inclusion $S\subseteq\{d\widetilde a=0\}$, let $p\in S$ and suppose
$d\widetilde a(p)\ne0$.  Use the extending background metric $g_0$ supplied by the hypothesis on a
neighbourhood $U$ of $p$.  Writing $g=f g_0$ on $U\setminus S$, the eikonal
identity forces
\[
  f=\frac{|d\widetilde a|_{g_0}^2}{\mu^2+\lambda^2\widetilde a^2}.
\]
Thus the extension constructed below agrees with the \emph{given} metric.
After shrinking $U$ we have $|d\widetilde a|^2_{g_0}>0$ on $U$, because
$|d\widetilde a|^2_{g_0}$ is continuous and positive at $p$, and also
$\mu^2+\lambda^2\widetilde a^2>0$ on $U$, because $\mu\ne0$.  Define
\[
  \widetilde g=\frac{|d\widetilde a|_{g_0}^2}{\mu^2+\lambda^2\widetilde a^2}\,g_0
  \qquad\text{on }U .
\]
Then $\widetilde g$ is a smooth Riemannian metric on $U$, and
\[
  |d\widetilde a|^2_{\widetilde g}
  =\frac{\mu^2+\lambda^2\widetilde a^2}{|d\widetilde a|_{g_0}^2}
   \,|d\widetilde a|_{g_0}^2
  =\mu^2+\lambda^2\widetilde a^2 ,
\]
so $(U,\widetilde g,\widetilde a;\mu,\lambda)$ is a regular AES extending
$(g,a)$ across $p$.  This contradicts condition (ii) of
Definition~\ref{def:p0-punctured-aes}.  Hence $d\widetilde a(p)=0$.

For the reverse inclusion, let $p\in\overline M$ with $d\widetilde a(p)=0$ and
suppose $p\notin S$.  Then $p\in M$ and the eikonal identity at $p$ reads
\[
  0=|da(p)|_g^2=\mu^2+\lambda^2a(p)^2\ge\mu^2>0 ,
\]
a contradiction.  Hence $p\in S$.
\end{proof}

\begin{remark}[The hypothesis is active]
\label{rem:p0-puncture-hypothesis}
The theorem requires the assignment to extend smoothly.  The isolated-zero disc
model imported from Paper~I (Example~\ref{ex:p0-e1-model}) does not satisfy the
hypothesis: there the metric extends smoothly across the centre while the
assignment is only continuous, and not $C^1$, so $d\widetilde a$ does not exist
at the puncture and \eqref{eq:p0-punctures-are-critical} has no meaning.  The two
verified punctured models are therefore of different kinds: in the disc model the
\emph{assignment} fails at the puncture, while in the model below the assignment is
smooth everywhere and the \emph{metric} is what cannot be non-degenerately extended.
The critical-set conclusion applies to the second kind only with the theorem's
extending-conformal-background hypothesis.  Without it even a smoothly
extending assignment need not determine the punctures.  For example, on a
punctured disc, $a=x$, $\mu=1$, $\lambda=0$, and
\[
  g=dx^2+(x^2+y^2)^{-1}dy^2
\]
satisfy $|da|_g^2=1$, while $g$ cannot extend at the origin and $da$ never
vanishes.  In every smoothly extending case only
$\operatorname{Crit}(\widetilde a)\subseteq S$ holds without further hypotheses.
\end{remark}

\begin{theorem}[A punctured AES whose zero locus is the four-circle configuration]
\label{thm:p0-four-circle-model}
Fix $\rho>0$ and $0<r<\rho$, let
\[
  \overline M=D_r=\{(x,y):x^2+y^2<r^2\},
  \qquad
  S=\{0\},
  \qquad
  M=\overline M\setminus S ,
\]
let $P$ be the union polynomial of
Proposition~\ref{prop:p0-puncture-tangent-cone}, put $a=P|_M$, fix
$\mu\ne0$ and $\lambda$, and define the conformal metric
\begin{equation}\label{eq:p0-four-circle-metric}
  g=\frac{|\nabla a|^2}{\mu^2+\lambda^2a^2}\,
    \bigl(dx^2+dy^2\bigr)
  \qquad\text{on }M .
\end{equation}
Then:
\begin{enumerate}
  \item $g$ is a smooth Riemannian metric on $M$, and $(M,g,a;\mu,\lambda)$ is a
  regular AES;
  \item the zero locus of $a$ in $\overline M$ is exactly the union of the four
  circles, so the configuration is the zero set of the assignment and not an
  auxiliary curve family;
  \item the origin is locally essential: no neighbourhood of $0$ admits a smooth
  non-degenerate extension of $(g,a)$ to a regular AES;
  \item consequently $(\overline M,S,g,a;\mu,\lambda)$ is a punctured arithmetic
  expression space in the sense of Definition~\ref{def:p0-punctured-aes}, whose
  zero locus has four branches meeting at the puncture;
  \item the metric is incomplete on $M$, and the puncture lies at finite distance.
\end{enumerate}
\end{theorem}

\begin{proof}
Throughout, write $S_2=x^2+y^2$ and
\[
  f(t)=S_2^2\bigl(S_2-3\rho^2\bigr)+4\rho^4t^2 ,
\]
so that, differentiating $P=S_2^4-4\rho^2S_2^3+16\rho^4x^2y^2$,
\begin{equation}\label{eq:p0-union-polynomial-gradient}
  \partial_xP=8x\,f(y),
  \qquad
  \partial_yP=8y\,f(x).
\end{equation}

\emph{(1)} The denominator $\mu^2+\lambda^2a^2$ is bounded below by $\mu^2>0$ on
$M$ and $|\nabla a|^2$ is smooth, so $g$ is smooth and positive definite.  Its
eikonal identity is immediate:
\[
  |\nabla a|_g^2
  =\frac{\mu^2+\lambda^2a^2}{|\nabla a|^2}\,|\nabla a|^2
  =\mu^2+\lambda^2a^2 .
\]
We must also check that $\nabla a$ does not vanish on $M$, so that the conformal
factor is strictly positive there.  Suppose $\nabla P=0$ at a point of
$\overline M$.  If $x=0$ then $S_2=y^2>0$ at a punctured point and
$f(0)=y^4(y^2-3\rho^2)$, which is nonzero because $y^2=S_2<r^2<\rho^2<3\rho^2$;
then $\partial_yP=8y\,f(0)\ne0$, a contradiction.  The case $y=0$ is symmetric.
If $x\ne0$ and $y\ne0$, then \eqref{eq:p0-union-polynomial-gradient} forces
$f(x)=f(y)=0$.  Here $S_2<3\rho^2$, so $f$ is strictly increasing in $t^2$ for
fixed $S_2$; hence $f(x)=f(y)$ gives $x^2=y^2$, so $S_2=2x^2$ and
\[
  0=f(x)=4x^2\Bigl[x^2\bigl(2x^2-3\rho^2\bigr)+\rho^4\Bigr],
\]
that is $2u^2-3u+1=0$ for $u=x^2/\rho^2$, whose roots are $u=1$ and
$u=\tfrac12$.  These give $S_2=2\rho^2$ and $S_2=\rho^2$, both at least $r^2$,
so no such point lies in $\overline M$.  Therefore $\nabla P\ne0$ on $M$.

\emph{(2)} $P$ factors as $\bigl(S_2^2-4\rho^2y^2\bigr)\bigl(S_2^2-4\rho^2x^2\bigr)$,
and each quadratic factor splits into two circles through the origin:
\[
  S_2=2\rho y \iff x^2+(y-\rho)^2=\rho^2,
  \qquad
  S_2=-2\rho y \iff x^2+(y+\rho)^2=\rho^2 ,
\]
and similarly with $x$ and $y$ exchanged.  Inside $\overline M$ the only common
point of any two of these circles is the origin: two circles of the same family
are tangent there, and two of different families meet again only at radius
$\sqrt2\,\rho>r$, as one checks by solving $S_2=2\rho y$, $S_2=-2\rho x$ or
$S_2=2\rho y$, $S_2=2\rho x$.  Hence the zero locus in $\overline M$ consists of
four arcs, two tangent to the $x$-axis and two to the $y$-axis, meeting only at
the origin --- which is exactly the tangent cone computed in
Proposition~\ref{prop:p0-puncture-tangent-cone}.

\emph{(3)} Let $U$ be a neighbourhood of the origin and let $\widetilde g$,
$\widetilde a$ be smooth extensions to $U$ of $g|_{U\cap M}$ and $a|_{U\cap M}$
for which $(U,\widetilde g,\widetilde a;\mu,\lambda)$ is a regular AES.  Since
$\widetilde a$ is continuous on $U$ and agrees with $a$ off the origin, while $a$
extends continuously to the origin with value $P(0)=0$, we have
$\widetilde a(0)=0$, and $\nabla\widetilde a(0)=\nabla a(0)=0$ because $a$ is
smooth on $\overline M$.  Evaluating the eikonal identity at the origin by
continuity gives
\[
  0=\widetilde g^{ij}(0)\,\partial_i a(0)\,\partial_j a(0)
   =\mu^2+\lambda^2a(0)^2=\mu^2\ne0 ,
\]
a contradiction.  So no such extension exists, which is condition (ii) of
Definition~\ref{def:p0-punctured-aes}.  (Equivalently: by
Lemma~\ref{lem:p0-gradient-nonvanishing} a regular AES has no critical point of
its assignment, whereas the origin is a critical point of $P$.)

\emph{(4)} Conditions (i) and (ii) of Definition~\ref{def:p0-punctured-aes} are
(1) and (3), so the tuple is a punctured AES.  By (2) its zero locus is the
four-circle configuration, and by the local structure computed there the four
arcs meet only at the puncture.

\emph{(5)} On the $x$-axis and away from the origin, $\partial_yP=0$ and
$f(0)=x^4(x^2-3\rho^2)$, so $|\nabla P|=8|x|\,|f(0)|=8|x|^5|3\rho^2-x^2|$, which
is $24\rho^2|x|^5+O(|x|^7)$ as $x\to0$.  Hence along the axis
\[
  \sqrt{g_{xx}}\;dx
  =\frac{|\nabla P|}{\sqrt{\mu^2+\lambda^2P^2}}\,dx
  =\frac{24\rho^2}{|\mu|}\,|x|^5\,dx\,(1+o(1)),
\]
whose integral from $0$ to $\varepsilon$ is finite; so the puncture lies at
finite distance and the metric on $M$ is incomplete.  The distance is not zero:
on the annulus $\varepsilon/2\le S_2^{1/2}\le r$ the conformal factor is bounded
below by a positive constant, so every path from a point of radius $\varepsilon$
to the puncture has length bounded below.
\end{proof}

The theorem answers the question the review posed, and it is worth noting what it
does \emph{not} do.  Its puncture set is not stipulated: by
Theorem~\ref{thm:p0-punctures-are-critical}, applied to the extending Euclidean
background of this construction, the set $S$ must equal the critical set, and the proof above computes that critical set on
$\overline M=D_r$ to be $\{0\}$ alone, so the model's puncture is forced by $a$.
What the theorem does not do is attach the
configuration to the arithmetic motions rather than to the assignment, or treat
more than one puncture.  Finally it makes the interface with
Paper~I visible rather than implicit: the zero locus of a regular AES is a smooth
curve (Lemma~\ref{lem:p0-gradient-nonvanishing}), the complete-splitting theorem
of Paper~I forbids branching on a connected complete boundaryless regular space,
and here branching occurs exactly at the puncture --- with the metric incomplete,
which is one of the ways the theorem's hypotheses can fail.

\begin{corollary}[Puncture counts in the conformal-background class]
\label{cor:p0-puncture-count}
Under all the hypotheses of Theorem~\ref{thm:p0-punctures-are-critical},
$|S|=|\operatorname{Crit}(\widetilde a)|$.  Conversely, if a smooth function
$\widetilde a$ on an oriented smooth surface $\overline M$ has a finite critical
set $S$, then for every smooth background metric $g_0$ the formula
\[
 g=\frac{|d\widetilde a|_{g_0}^2}{\mu^2+\lambda^2\widetilde a^2}\,g_0
 \quad\text{on }\overline M\setminus S
\]
constructs a punctured AES with precisely that declared puncture set.
\end{corollary}

\begin{proof}
The equality follows from the theorem with its conformal hypothesis.  For the
converse, the factor is positive off $S$ and the eikonal identity follows by
inverting the factor.  At each point of $S$ a non-degenerate regular extension
would give $0=\mu^2+\lambda^2\widetilde a^2$, which is impossible.  This proves
essentiality for the constructed metric, not a classification of arbitrary
prescribed metrics.
\end{proof}

\begin{remark}[A construction rather than a classification]
\label{rem:p0-multi-puncture}
The corollary supplies models from assignments with finitely many critical
points.  It does not make an arbitrary AES metric extendible and does not
identify all punctures with critical points.  Section~\ref{sec:p0-compactification}
constructs compactified carriers with every positive finite puncture count;
the point at infinity in that family is essential because the assignment
diverges, so it is not an additional critical point of a smooth extension.
\end{remark}

\subsection{Tearing across a puncture}
\label{subsec:p0-tearing-at-puncture}

The tearing of Definition~\ref{def:p0-tearing} is a defect between two
add--scale histories.  On a punctured space a further question arises: a
comparison of two motions may have to be performed around a puncture rather than
through it, and one may ask whether the tearing is then measured by an ACS area,
by a holonomy of a loop around the puncture, or by neither.  The answer proved
below is that it is measured by the ACS area in every case, that no canonical
holonomy exists in the AES data, and that what the puncture changes is the
admissibility of a \emph{comparison on the surface} rather than the value of the
tearing.

\begin{proposition}[The tearing does not see the puncture]
\label{prop:p0-tearing-puncture-independent}
Let $\gamma,\delta$ be scale-compatible add--scale histories over a field $K$,
with translation coordinates $\xi_\gamma,\xi_\delta$ as in
Section~\ref{sec:p0-affine-cocycles}.  Then
\[
  \tau(\gamma,\delta)=\xi_\gamma-\xi_\delta
\]
depends only on the two words.  Consequently $\tau(\gamma,\delta)$ is unchanged
by puncturing the space in which the histories are realized, by changing that
space, or by choosing a different realization of the same words; and the area
formula of Theorem~\ref{thm:torsion-stokes} applies verbatim on a punctured
model, with the filling taken in the charge plane rather than on the surface.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:affine-cocycle-formulas} the target-frame translation
$\xi$ is a function of the chronological word alone, and
Definition~\ref{def:relative-torsion} defines $\tau$ as the difference of the two
$\xi$'s.  Nothing in either statement mentions a surface, a metric, or a puncture.
The area formula is Theorem~\ref{thm:torsion-stokes}, whose data are the two
charge chains.
\end{proof}

The next statement explains why the charge plane is the canonical place for the
comparison, and it has nothing to do with punctures: on a surface the two orders
of a rectangle never close up.

\begin{proposition}[The surface never closes the comparison]
\label{prop:p0-surface-does-not-close}
Let $\mathfrak E$ be a regular AES with canonical frame $(X_u,X_v)$, let
$p\in M$, and let $h,k>0$ be such that the flows $\Phi_u^h$ and $\Phi_v^k$ of
$X_u$ and $X_v$ are defined at $p$ and along both compositions.  Then the two
chronological compositions end at points whose assignments differ by
\begin{equation}\label{eq:p0-surface-comparison-defect}
  a\bigl(\Phi_v^k\Phi_u^h(p)\bigr)-a\bigl(\Phi_u^h\Phi_v^k(p)\bigr)
  =\mu h\bigl(e^{\lambda k}-1\bigr)\ne0 ,
\end{equation}
whenever $\mu h\ne0$ and $\lambda k\ne0$.  Hence the two flow paths alone bound
no region of $M$: closing them requires a further path along which the
assignment changes by that amount.

Consequently the ACS comparison of Section~\ref{sec:p0-acs-tearing} is not a
device for avoiding punctures.  It is the canonical comparison for every regular
AES, punctured or not, and the puncture changes nothing about it.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:continuous-affine-flow}, the flows satisfy
$\frac{d}{ds}(a\circ\Phi_u^s)=\mu$ and
$\frac{d}{ds}(a\circ\Phi_v^s)=\lambda\,(a\circ\Phi_v^s)$; hence
$a\circ\Phi_u^h=a+\mu h$ and $a\circ\Phi_v^k=e^{\lambda k}a$.  Composing in the
two orders,
\[
  a\circ\Phi_v^k\circ\Phi_u^h=e^{\lambda k}(a+\mu h),
  \qquad
  a\circ\Phi_u^h\circ\Phi_v^k=e^{\lambda k}a+\mu h ,
\]
whose difference is $\mu h(e^{\lambda k}-1)$.  This is nonzero under the stated
hypotheses, so the two endpoints are distinct; two paths that do not share both
endpoints bound no region.
\end{proof}

\begin{proposition}[No canonical holonomy around a puncture]
\label{prop:p0-no-puncture-holonomy}
Let $\mathfrak E$ be a regular AES.
\begin{enumerate}
  \item The horizontal structure determined by the assignment is the foliation
  by the level sets of $a$, whose tangent distribution $\ker da$ is integrable;
  it is therefore flat, and it has no holonomy.
  \item The AES data determine no further connection on $M$.  A connection with
  curvature requires a choice of splitting beyond $(M,g,a;\mu,\lambda)$; the
  contact model of Section~\ref{sec:p0-contact} is one such choice, and relative
  to its added charge projection the curvature form $\omega$ of
  Proposition~\ref{prop:p0-curvature-form} is canonical.
  \item Since the assignment is a globally single-valued function on $M$, no loop
  around a puncture can change the value of $a$: there is no monodromy of the
  assignment.
\end{enumerate}
Hence no tearing is measured by a holonomy of a loop around a puncture.  The
natural holonomy in this theory lives in the contact model, over a loop in the
charge plane, where it is the closed horizontal drift
$T_{\mathrm{closed}}=e^{-\lambda k}T_{\mathrm{open}}$ of
Section~\ref{sec:p0-contact} --- a holonomy of the added structure, not of the
puncture.
\end{proposition}

\begin{proof}
(1) The level sets of a smooth function foliate the open set where its
differential does not vanish, and by
Lemma~\ref{lem:p0-gradient-nonvanishing} that is all of $M$; the tangent
distribution of a foliation is integrable by definition.  (2) The canonical
frame supplies two global directions, but a splitting of the tangent bundle is
not part of the data; §9 fixes one by declaring the coordinates $(u,v,a)$ and the
charge projection.  (3) A single-valued function has no monodromy along any loop.
\end{proof}

\paragraph{What the puncture does change.}  It changes which comparisons can be
performed \emph{on the surface}.  In the model of
Theorem~\ref{thm:p0-four-circle-model} the local picture is computed as follows.

\begin{proposition}[The zero-set germ and the metric at the puncture]
\label{prop:p0-puncture-local-picture}
In the model of Theorem~\ref{thm:p0-four-circle-model}, with $0<\varepsilon<\rho$:
\begin{enumerate}
  \item the circle $S_2=\varepsilon^2$ meets the zero locus in exactly eight
  points, four on the pair of circles tangent to the $x$-axis and four on the
  pair tangent to the $y$-axis;
  \item the assignment changes sign at each of them, and the punctured disc is
  divided into eight sectors, four with $a>0$ and four with $a<0$; the negative
  sectors are the cusps $|y|<x^2/(2\rho)$ and $|x|<y^2/(2\rho)$ along the
  coordinate axes;
  \item $g$ is conformal to the Euclidean metric with conformal factor vanishing
  at the puncture, so the \emph{conformal class} of $g$ extends across the puncture
  although the metric does not; angles at the puncture are therefore well
  defined and equal those of the tangent cone of
  Proposition~\ref{prop:p0-puncture-tangent-cone};
  \item the puncture lies at finite $g$-distance from every interior point, so a
  path that approaches it does so with finite $g$-length, and $M$ is incomplete.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) On the circle $S_2=\varepsilon^2$ the union polynomial restricts to
\[
  P=\varepsilon^4\bigl(\varepsilon^2-4\rho^2y^2\bigr)
              \bigl(\varepsilon^2-4\rho^2x^2\bigr),
\]
whose zeros are $y=\pm\varepsilon^2/(2\rho)$ and $x=\pm\varepsilon^2/(2\rho)$,
each giving two points of the circle since $\varepsilon<\rho$ implies
$\varepsilon^2/(2\rho)<\varepsilon$.  (2) The sign of $P$ on a small punctured
neighbourhood is the sign of the product of the two factors
$S_2^2-4\rho^2y^2$ and $S_2^2-4\rho^2x^2$, and near the origin
$P=S_2^3(S_2-4\rho^2)+16\rho^4x^2y^2$ is dominated by $-4\rho^2S_2^3$ exactly
where $|y|<x^2/(2\rho)$ and by $-4\rho^2S_2^3$ with the roles of $x$ and $y$
exchanged exactly where $|x|<y^2/(2\rho)$.  (3) and (4) are parts (1) and (5) of
Theorem~\ref{thm:p0-four-circle-model}, the conformal factor being
$|dP|^2/(\mu^2+\lambda^2P^2)$.
\end{proof}

So the answer to the question of this subsection is the following.  A tearing is
always the ACS area of Theorem~\ref{thm:torsion-stokes}, and its value is
independent of the model and of its punctures; the admissible fillings are the
oriented two-chains of the charge plane with the given boundary, and by that
theorem the value does not depend on which filling is chosen.  A comparison that
would have to pass through a puncture is simply not available on the surface, and
in the computed model the puncture is exactly where the surface stops being
metric (though not conformal) and where the zero-set germ has eight
sign-changing branches.  These scalar statements do not determine whether an assignment-preserving
word moves the full surface state; Section~\ref{sec:p0-compactification}
retains that distinction explicitly.

\subsection{Six computed witnesses}
\label{subsec:p0-holed-witnesses}

The exploratory work recorded in \cite{Yuan2026AEGHoleRegister} produced six
separately computed statements about punctured configurations.  They are
reproduced here in the register's own order, each with its exact content and its
status.  None of them is promoted by appearing in this paper: the register
carries no authoritative status, and the items below are classified according to
the labels of this repository.

\begin{enumerate}
  \item \emph{A topological witness.}  Cut a disc carrying four right-angle
  sectors along the two diagonal seams and the four coordinate rays; eight
  triangular pieces result, each with a left radial edge, an outer arc, and a
  right radial edge.  Regluing is a permutation $\sigma$ of the eight left edges
  onto the eight right edges.  If $C$ is the number of cycles of $\sigma$, then
  the centre vertex has $C$ orbits, the outer vertices form eight orbits, and
  $V=C+8$, $E=16$, $F=8$, whence
  \[
    \chi=V-E+F=C=b ,
  \]
  the number of boundary components.  Consequently every gluing of this family
  produces either one disc or a disjoint union of $C$ discs, and the compact
  three-holed sphere ($\chi=-1$ with three boundary components) is unreachable
  in this family.  A surface of Euler characteristic $-1$ is obtained instead by
  removing two points from the disc: it has one boundary component, two
  punctures, and hence three ends, so its Euler characteristic agrees with that
  of the compact pair of pants while its boundary structure does not.  An
  exhaustive check of all $40320$ permutations confirms the
  distribution $5040,13068,13132,6769,1960,322,28,1$ for $C=1,\ldots,8$.
  \emph{Status:} the identity $\chi=C$ is elementary and provable as above; the
  enumeration is a computationally verified example.  The topological
  conclusion holds for the stated gluing rule, not for arbitrary gluings of the
  eight pieces.

  \item \emph{A combinatorial witness.}  If three components interact pairwise,
  the interaction sites are the three unordered pairs, and each site carries two
  directions of exchange, giving six directed transitions in total.
  \emph{Status:} counting, given the definition of a hole as an interaction
  site.  The definition is a choice, not a theorem.

  \item \emph{A frame witness.}  Let the state of a three-component frame be
  $(c,\sigma,\varphi)$ with component label $c\in\mathbb Z_3$, direction
  $\sigma\in\{\pm1\}$, and phase $\varphi\in\mathbb Z_4$, and let one step act by
  \[
    (c,\sigma,\varphi)\longmapsto(c+\sigma,\sigma,\varphi+\sigma).
  \]
  Since $\gcd(3,4)=1$, the Chinese remainder theorem identifies
  $(c,\varphi)$ with a single counter $k$ modulo $12$, and the orbit of each
  direction has length $12$.  Within one such orbit the component label
  advances in the direction $\sigma$, so the transitions realized are the three
  pairs of that direction, each occurring four times --- once per phase class.
  The six directed transitions of the combinatorial witness therefore appear
  four times each only over the two orbits together, that is, over $24$ steps;
  a single $12$-step orbit cannot contain $24$ transitions.  Since one full
  phase period is four steps and $4\equiv1\pmod3$, one period of the phase
  returns the phase to its initial value while advancing the component label by
  \[
    c\longmapsto c+\sigma \pmod 3 ;
  \]
  for the fixed direction $\sigma=+1$ this is the advance by one used in the
  register, and for $\sigma=-1$ it is the advance by two.  In either case the
  phase loop is not closed in the total state: its monodromy is the generator
  $-\sigma$ of $\mathbb Z_3$.  \emph{Status:} exact arithmetic (Chinese
  remainder theorem), verified exhaustively on the two $12$-state orbits and by
  replay.

  \item \emph{An observer witness.}  Let a frame be described by an angle
  $\theta$ and three joint offsets $\delta_1,\delta_2,\delta_3$, and let the
  residuals available to an observer be
  \[
    r_i=\bigl|2\sin\delta_i\bigr| \quad (i=1,2,3),
    \qquad
    r_4=\bigl|2\sin\bigl(2\theta+\tfrac12(\delta_1+\delta_2+\delta_3)\bigr)\bigr| .
  \]
  All four residuals vanish exactly at the ideal frame
  $(\theta,\delta)=(\pi/2,0,0,0)$.  Suppose an observer sees only residuals of
  magnitude at least $\varepsilon$, and that an iterative procedure stops as
  soon as every visible residual is below that threshold.  At the halt one then
  has the following bound.  From $r_i<\varepsilon$ we get
  $|\delta_i|<\arcsin(\varepsilon/2)=\varepsilon/2+O(\varepsilon^3)$, and from
  $r_4<\varepsilon$ together with
  $r_4=\bigl|4(\theta-\pi/2)+(\delta_1+\delta_2+\delta_3)\bigr|+O(\lVert(\theta-\pi/2,\delta)\rVert^2)$
  we get
  \[
    \bigl|\theta-\pi/2\bigr|
    <\frac58\,\varepsilon+O(\varepsilon^2).
  \]
  The halting offset is therefore of order $\varepsilon$ and decreases linearly
  in $\varepsilon$; it is not zero, and it is the best that a procedure obeying
  this stopping rule can report.  \emph{Status:} the residual functions, their
  exact common zero at the ideal frame, and the bound are proved above.  The
  particular iteration counts and offsets recorded in the register depend on the
  implementation of the update step, which the register does not fix, and they
  are accordingly \emph{not} reproduced here.  The witness is \emph{not} an
  obstruction: nothing in the computation shows that no procedure can do better,
  and the exact zero of the residuals at the ideal frame shows the opposite.

  \item \emph{A semantic witness.}  Model the three interaction sites by
  vocabularies built from four terms common to all three components, four
  further control terms distributed over the pairs as two, one, and one, and
  three terms private to the individual components (which therefore enter no
  site vocabulary).  The three site vocabularies then have sizes
  \[
    6=4+2,\qquad 5=4+1,\qquad 5=4+1 .
  \]
  Filling the three sites independently --- one word chosen from
  each site's own vocabulary --- gives $6\cdot5\cdot5=150$ possibilities;
  filling them so that the same core word is used at all three sites gives
  $4^3=64$.  The difference $86$ is carried by the adapters at the sites.  On
  the control layer the pairwise intersections are non-empty while the common
  intersection is empty; on the full vocabularies the common intersection is the
  four-term core, so the emptiness statement is layer-dependent.
  \emph{Status:} the arithmetic is verified given the model; the model is a
  modelling choice, and the "Borromean" description is an analogy with no
  link-theoretic content.

  \item \emph{A phase-geometry witness.}  With components at phases
  $\{0,+1,-1\}$ modulo $n$, a forward motion of $k$ steps and a reverse motion of
  $m$ steps meet exactly when $k+m\equiv0\pmod n$.  A meeting phase different
  from the three component phases exists precisely for $n\ge4$; at $n=4$ it is
  the first case in which the meeting is simultaneously balanced ($k=m$) and
  antipodal ($\varphi=n/2$), namely $k=m=2$, $\varphi=2$.  \emph{Status:}
  computationally verified example over the stated finite model, exhaustive for
  $n=3,\ldots,8$.  The value $n=4$ is minimal, not unique: $n=6$ and $n=8$ also
  admit balanced antipodal meetings.
\end{enumerate}

\begin{remark}[Register bookkeeping]
\label{rem:p0-holed-register-bookkeeping}
The exploration register introduces these items as five classes while tabulating
six rows; the sixth row is the phase-geometry witness listed last above.  This
paper follows the table and counts six, recording the discrepancy rather than
resolving it silently \cite{Yuan2026AEGHoleRegister}.
\end{remark}

\subsection{What the witnesses do not establish}
\label{subsec:p0-holed-nonclaims}

The register's own summary sentence is that a hole "is not a defect to be
removed but the position that carries exchange".  That sentence is the
motivation for this chapter, and it is not proved by any of the six witnesses.
The following list of non-claims is part of the content of this section.

\begin{itemize}
  \item No witness shows that punctures are unavoidable in AES.  The witnesses
  are about chosen finite models: a chosen gluing family, a chosen frame, a
  chosen vocabulary, a chosen stopping rule.  Changing the model changes the
  count, and the register says so for its own semantic witness.
  \item No witness establishes an obstruction of AEG.  The monodromy of the
  frame witness is a monodromy of a stipulated finite flow; the calibration
  witness is a property of a stipulated halting rule; the gluing witness is a
  statement about one gluing family.
  \item The $\mathbb Z_3$ monodromy of the frame witness is not identified with
  any $\mathbb Z_4$ twist of sheet labels appearing elsewhere in the register.
  Those are different groups, and no computation in the register relates them;
  the identification asserted there is recorded as unproved.
  \item The word "hole" in this chapter means a puncture in the sense of
  Definition~\ref{def:p0-punctured-aes}, or an interaction site in the sense of
  the combinatorial witness.  It is not the "one-hole context" of
  Section~\ref{sec:p0-expansion}, which is a placeholder in an expression, and
  the two must not be conflated.
  \item The engineering study that accompanies the register is explicitly
  recorded by its author as an analogy and not as a mathematical assertion; one
  of its three language prototypes was never compiled.  It contributes
  motivation only.
  \item Nothing here changes the status of Paper~I's regular-zero theorems or of
  Paper~III's singular theory.  A punctured AES is a specialization of the
  singular notion, and its classification is not attempted.
\end{itemize}

\subsection{Open problems}
\label{subsec:p0-holed-open}

The register closes with the author's own verdict that this route is not yet
free, for three reviewable reasons: the family of cuts depends on a chosen
permutation, the covering sheets are defined by the cut, and the graded
description depends on an externally supplied frame.  It registers three
directions that have not been attempted, and they are the natural open problems
of this chapter.

\begin{enumerate}
  \item Replace the tangent cone of Proposition~\ref{prop:p0-puncture-tangent-cone}
  by the formal neighbourhood of the puncture: compute the successive jets at
  $p$ and test whether the description ceases to depend on the choice of tangent
  directions.
  \item Blow up the puncture and rewrite the cut-and-glue construction as a
  canonical construction on the exceptional divisor, so that the seam is
  replaced by a construction the data itself determines.
  \item Replace the cut-and-glue calculus by an operadic composition, in which
  the gluing of punctured surfaces is intrinsic and contains no chosen seam.
\end{enumerate}

Each of these is a programme, not a result.  Four further problems arise
directly from the discussion above; the first of them is the natural
generalization of the construction now proved, and the second is the comparison
question raised in Subsection~\ref{subsec:p0-tearing-at-puncture}.

\begin{enumerate}
  \item \label{op:p0-four-circle}\emph{Generalize the model of
  Theorem~\ref{thm:p0-four-circle-model}.}  The construction there produces one
  puncture and a zero locus with four branches from a prescribed polynomial
  assignment and the metric that the eikonal identity forces.  Two questions
  follow.  Which curve configurations arise as zero loci of punctured AES in this
  way?  The existence of some compactifiable model for each $k\ge1$ is settled
  in Theorem~\ref{thm:p0-arbitrary-k-punctures}; prescribed zero configurations,
  puncture locations, and conformal moduli remain separate questions.  And does the construction survive if the
  assignment is required to come from the arithmetic motions rather than being
  prescribed as a polynomial?  A negative answer to the last question would mean
  that the configuration is realizable as a zero locus but not as an expression.
  \item \label{op:p0-canonical-punctures}\emph{Classify full-state residue across
  punctured models.}  The scalar affine defect is word-dependent and hence
  puncture-independent, while Proposition~\ref{prop:p0-k4-motion-residue}
  exhibits a level-set displacement invisible to that scalar observation.
  Determine which residual data and admissible motion domains suffice for
  continuation across recorded collars, especially when the assignment does
  not extend to a puncture.  The scalar statement alone does not answer this
  full-state question.
  \item \emph{Canonicalize the punctures when the assignment does not extend.}
  For smoothly extending assignments with an extending conformal background,
  Theorem~\ref{thm:p0-punctures-are-critical} gives the critical set.  Outside
  that class, metric singularities may occur where $da\ne0$.  When the
  assignment is not differentiable at the puncture, as in the disc model of
  Paper~I, the critical set is not even defined there.  Determine useful
  intrinsic end data in both cases.  This is the first
  unfinished item of the exploration register's own programme.
  \item \emph{Carry ripple geometry across a puncture.}  Decide whether a
  punctured model carries a pullback structure, in the sense of
  Section~\ref{sec:p0-ripples}, that survives at the puncture; in the model of
  Theorem~\ref{thm:p0-four-circle-model} the pole would have to be placed at the
  critical point, where the conformal factor of the metric vanishes.
\end{enumerate}

A solution of any of them would turn the language of this chapter from a
description into a theory.

\section{Finite-Type Compactification and Three-Ended Reconstruction}\label{sec:p0-compactification}
The punctured models of Section~\ref{sec:p0-holed} can be organized by their
ends without identifying a singular point, a boundary circle, and a computational
input.  We first specify which structure is compactified, then construct a
model for every finite positive puncture count, and finally state the collar
data needed to cut and reconstruct the original AES.

The results concern existence and reconstruction under explicit hypotheses.
They neither classify all AES metrics nor identify the complete hyperbolic
metric of an auxiliary uniformization with the arithmetic metric.  The port
binding and execution layer is developed in Paper~IV
\cite{Yuan2026AEGCondensation}; its inputs do not alter the geometry defined here.

\subsection{End data and three meanings of completion}
\label{subsec:p0-end-data}

\begin{definition}[Finite-type carrier and conformal point compactification]
\label{def:p0-finite-type-carrier}
A finite-type carrier of genus $\gamma$ with $k$ punctures is a connected
oriented surface $M$ diffeomorphic to $\overline M\setminus S$, where
$\overline M$ is a closed oriented surface of genus $\gamma$ and $|S|=k$.
It is a punctured AES carrier when $(g,a;\mu,\lambda)$ also satisfies
Definition~\ref{def:p0-punctured-aes}, including essentiality at every point of
$S$.  Its oriented conformal structure is the one determined by $g$.
A \emph{conformal point compactification} adds one point at each end and
extends that conformal structure; it does not assert extension of $g$ or $a$.
\end{definition}

\begin{proposition}[The local condition for conformal filling]
\label{prop:p0-conformal-end-filling}
A finite-type conformal surface admits such a point compactification if and
only if every end has a neighbourhood conformally equivalent to a punctured
disc $0<|z|<\epsilon$.  A topological puncture alone does not impose this
condition.
\end{proposition}

\begin{proof}
If a conformal compactification exists, a disc coordinate at each added point
restricts to the required end coordinate.  Conversely, attach $z=0$ in each
of finitely many disjoint end charts.  Their overlap maps are already
holomorphic away from the added points, and no other chart contains those
points; hence these charts extend the conformal atlas.  The finite-type
compact core together with the finitely many closed smaller end discs is
compact.  A finite-modulus annular end, for example, is not conformally a
punctured-disc end although it is topologically annular.
\end{proof}

For a complete hyperbolic cusp, the quotient of $\{\operatorname{Im}z>Y\}$
by $z\mapsto z+1$ has coordinate $q=e^{2\pi iz}$.  Direct substitution gives
\[
 h=\frac{|dq|^2}{|q|^2(\log|q|)^2}.
\]
Thus $q=0$ fills the conformal puncture, while the cusp remains at infinite
$h$-distance.  Topological point filling, conformal point filling, and metric
completion are different operations.  Removing an open disc instead leaves a
boundary circle; an oriented real blow-up can retain directions at a puncture,
but does not automatically extend the arithmetic data.  Markings, end germs,
and any chosen angular or port data must be retained explicitly.

For a genus-zero complete finite-area hyperbolic surface with $k\ge3$ cusps,
the conformal compactification is a sphere with $k$ distinct marked points.
Normalizing three points to $0,1,\infty$ leaves $k-3$ complex parameters,
modulo any explicitly chosen label symmetries.  This is a statement about the
carrier's conformal moduli, not a count of AES assignments or metrics.

\subsection{An explicit family with every puncture count}

\begin{theorem}[Compactifiable AES with any positive finite puncture count]
\label{thm:p0-arbitrary-k-punctures}
Let $k\ge1$.  For $k>1$ choose distinct real numbers $r_1,\ldots,r_{k-1}$;
for $k=1$ use the empty product.  Choose a polynomial $P_k$ with
\[
 P_k'(x)=\prod_{j=1}^{k-1}(x-r_j),\qquad
 a(x,y)=P_k(x)+y^2,
\]
and set $S=\{r_1,\ldots,r_{k-1},\infty\}\subset\PP^1(\CC)$,
$M=\PP^1(\CC)\setminus S$.  For $\mu\ne0$ and real $\lambda$, put
\begin{equation}
 g=\frac{(P_k'(x))^2+4y^2}{\mu^2+\lambda^2a^2}(dx^2+dy^2).
 \label{eq:p0-arbitrary-k-metric}
\end{equation}
Then $(\PP^1(\CC),S,g,a;\mu,\lambda)$ is a punctured AES with exactly
$k$ essential punctures and conformal compactification $\PP^1(\CC)$.
\end{theorem}

\begin{proof}
The Euclidean differential of $a$ is $(P_k'(x),2y)$, whose zeros are precisely
$(r_j,0)$.  The numerator in \eqref{eq:p0-arbitrary-k-metric} is consequently
positive on $M$ and the denominator is at least $\mu^2>0$.  Inverting its
positive conformal factor gives $|da|_g^2=\mu^2+\lambda^2a^2$.
At a finite point of $S$ the polynomial assignment has vanishing differential;
any smooth non-degenerate extension of the given AES would therefore contradict
that identity.  At infinity, along $x=0$ and $|y|\to\infty$, the assignment
$P_k(0)+y^2$ diverges, so it admits no continuous real-valued extension.
These prove essentiality directly.  The conformal class on $M$ is the
Euclidean class, which extends in the standard coordinate $1/z$ at infinity
and at all finite punctures.  For $k=1$, $P_1'=1$ and the only puncture is
infinity.  No critical-set theorem at infinity is used.
\end{proof}

This proves existence for every $k$, including the low-complexity cases
$k=1,2$; it does not supply every marked conformal structure or a prescribed
zero set.  The notation $\mathfrak E_k$ remains descriptive, not a unique
model determined by $k$.  In the four-puncture calibration we take
\begin{equation}
 a=\frac{x^4}{4}-\frac{x^2}{2}+y^2,
 \qquad S=\{-1,0,1,\infty\},\qquad \mu=\lambda=1.
 \label{eq:p0-k4-calibration}
\end{equation}
The finite puncture values are $-1/4,0,-1/4$.  They are fixed by this assignment;
arbitrary later computational inputs cannot be interpreted as arbitrary end
limits without constructing a different parameterized AES family.

\subsection{Three-ended blocks and exact geometric reconstruction}

For $2\gamma-2+k>0$, a finite-type carrier has a pants decomposition into
three-ended blocks.  An external end can remain a puncture, while an internal
end of a cut block is a boundary circle with a collar.  If $N$ is the number
of blocks and $E$ the number of internal seams, Euler characteristic and end
counting give
\begin{equation}
 N=2\gamma-2+k,\qquad 3N=k+2E,\qquad E=3\gamma-3+k.
 \label{eq:p0-pants-counts}
\end{equation}
Indeed each block has Euler characteristic $-1$, and gluing circles changes
no Euler characteristic.  Existence of the decomposition and its hyperbolic
coordinate interpretation are standard; see \cite[\S2]{Wolpert2003Completion}.
In genus zero the adjacency graph is a tree with $k-2$ vertices and $k-3$
internal edges.  If instead $k$ counts extra operational ends in addition to
three permanent ends, substitute $k+3$ in these formulas.  The exceptional
sphere, plane, and cylinder cases are not assigned negative numbers of blocks.

\begin{definition}[AES collar contract]
\label{def:p0-collar-contract}
A collar contract specifies the paired seam sides, their parametrizations and
markings, and smooth two-sided collar charts for the proposed quotient.
On overlapping collar charts, transition diffeomorphisms $\phi_e$ preserve the
surface orientation and satisfy
\begin{equation}
 \phi_e^*g_2=g_1,\qquad a_2\circ\phi_e=a_1,
 \label{eq:p0-collar-matching}
\end{equation}
with identical signed constants $\mu,\lambda$.  Inverse and cocycle identities
are required wherever transitions overlap.  Boundary orientations of paired
cut circles are opposite.  The contract includes the complete seam inventory,
external end labels and germs, and the requirement that the quotient atlas is
a Hausdorff smooth oriented surface.
\end{definition}

The conditions concern full collar germs, not just equal values on the seam.
Equivalently, one may specify compatible smooth tensors in one signed collar
coordinate and restrict them to its two sides.  Arbitrary boundary
identifications do not automatically satisfy the definition.

\begin{proposition}[Cutting and descent of the original AES]
\label{prop:p0-aes-collar-descent}
Cut a finite-type regular AES along a pants decomposition and retain its full
collar contracts and external end data.  Reassembly reconstructs the original
AES up to the recorded marked isomorphism.  More generally, AES blocks with
contracts as in Definition~\ref{def:p0-collar-contract} descend to a regular
AES on the smooth quotient.  Their canonical arithmetic frames agree across
the seams.  A finite motion trajectory crossing the seams transversely away
from punctures is carried to the same trajectory in the quotient.
\end{proposition}

\begin{proof}
The matching identities glue the metric tensors to a smooth positive-definite
metric and the assignments to a smooth function on the quotient atlas.  The
eikonal identity is local and invariant under change of chart, so it holds on
the quotient.  Orientation-preserving isometries preserving $a$ preserve its
gradient and the rotation $J$; with the same signed $\mu,\lambda$, the formula
in Proposition~\ref{prop:canonical-arithmetic-frame} therefore matches both
frame fields.  Uniqueness for smooth local ordinary differential equations
matches their flows on overlaps, hence each finite admissible transverse
crossing.  In the case obtained by cutting an existing AES, the quotient charts
are its original charts and the seam identifications restore exactly the same
points, tensors and function.  Retained end germs restore the same essential
punctures; no extension across them is asserted.
\end{proof}

For \eqref{eq:p0-k4-calibration}, the circles
$|z+1/2|=3/4$ and $|z-1/2|=3/4$ give two different single-seam decompositions.
The first separates $\{-1,0\}$ from $\{1,\infty\}$; the second separates
$\{0,1\}$ from $\{-1,\infty\}$.  Neither seam meets $S$.  Restricting the
same $a,g$ to either pair of blocks and retaining the original collar charts
reconstructs exactly the same four-puncture AES by the proposition.  This is a
reconstruction result for the recorded atlas, not independence from erased
seam data or a canonical choice of decomposition.

\subsection{Auxiliary hyperbolic geometry and three-cusp compatibility}

When the carrier admits a complete finite-area hyperbolic uniformization $h$,
its pants carry internal geodesic boundary lengths $\ell_e>0$ and twists
$\tau_e$.  With fixed marking and fixed external cusp types, these are
Fenchel--Nielsen coordinates on Teichm\"uller space.  They reconstruct $h$,
not the original AES tensors $(g,a)$.  On pinching every internal seam of a
chosen genus-zero decomposition, the limiting nodal curve consists of
$k-2$ thrice-punctured components, paired at $k-3$ nodes.  Local plumbing
$uv=q_e$ smooths a node when $q_e\ne0$; $q_e=0$ is its nodal limit
\cite[\S3]{Wolpert2003Completion}.  Local coordinates and any marking or
orbifold identifications must be specified.  This standard geometric
compatibility provides no AES deformation unless a compatible family
$(g_{\mathbf q},a_{\mathbf q})$ and its end data are also constructed.

\begin{warning}[The arithmetic metric is not the complete cusp metric]
\label{warn:p0-hyperbolic-auxiliary}
A connected, complete, boundaryless regular AES with a globally single-valued
assignment has underlying surface diffeomorphic to a plane or a cylinder.
Indeed the rectified assignment
$t(a)=\int_0^a(\mu^2+\lambda^2s^2)^{-1/2}\,ds$ has unit gradient; its complete
flow gives $M\cong a^{-1}(0)\times\mathbb R$, and a connected one-dimensional
level is a line or a circle.  This is the complete-splitting theorem of
Paper~I \cite{Yuan2026AEGFoundations}.  Consequently a complete three-cusp
hyperbolic metric cannot itself be the regular AES metric for such an
assignment.  Boundary, incompleteness, or a change of semantic category is an
active hypothesis, not a removable inconvenience.
\end{warning}

There is also an explicit special family covering the three-cusp sphere.
For $k\ge3$, put $d=k-2$ and
\[
 X_k=\PP^1(\CC)\setminus(\{0,\infty\}\cup\{z:z^d=1\}).
\]
The map $z\mapsto z^d$ is an unramified degree-$d$ cover from $X_k$ to
$\PP^1\setminus\{0,1,\infty\}$: any critical points lie in the removed set
$\{0,\infty\}$, and each retained target has exactly $d$ distinct preimages.
It extends to a branched map between the compact spheres.  This proves a
compatible conformal model for each count, not a covering for every prescribed
conformal structure.  For a four-puncture unramified cover the degree must be
$2$ by Euler characteristic; its compact extension has two simple branch
values among the three marked targets, and the four source punctures have
cross-ratio orbit $\{-1,2,1/2\}$.  Generic four-puncture moduli are excluded.
This covering construction by itself specifies no arithmetic metric.

\subsection{An assignment identity can retain motion residue}
\label{subsec:p0-motion-residue}

The scalar tearing of Section~\ref{sec:p0-acs-tearing} compares induced affine
operators.  A word inducing the identity on the assignment need not be the
identity on the full AES state.  Here is an exact local certificate in
\eqref{eq:p0-k4-calibration}, independent of a numerical trajectory plot.

\begin{proposition}[A nonzero level-set residue in the four-puncture model]
\label{prop:p0-k4-motion-residue}
Let $A_s$ and $M_t$ be the local flows of the canonical fields $X_u,X_v$ in
\eqref{eq:p0-k4-calibration}.  For sufficiently small $s,t$, the chronological
word $A_s,M_t,A_{-e^t s},M_{-t}$ defines
\[
 W_{s,t}=M_{-t}\circ A_{-e^t s}\circ M_t\circ A_s,
 \qquad a\circ W_{s,t}=a.
\]
At $p=(0,1)$ it has nonzero mixed displacement:
\[
 \left.\partial_s\partial_t W_{s,t}(p)\right|_{s=t=0}
 =([X_u,X_v]-X_u)(p)=(-3/4,0).
\]
Thus for sufficiently small nonzero $s=t$ the full state moves while its
assignment is unchanged.
\end{proposition}

\begin{proof}
The flow identities are $a\circ A_s=a+s$ and $a\circ M_t=e^t a$.
Their displayed composition gives the identity on $a$ exactly.  Write
$v=\nabla_{\mathrm{Eucl}}a$, $Jv=(-a_y,a_x)$, and $G=|v|^2$.  The canonical
fields are
\[
 X_u=(v-aJv)/G,\qquad X_v=(av+Jv)/G.
\]
At $p$, $a=1$, $v=(0,2)$ and $G=4$.  Differentiating the polynomial and these
rational fields gives
$[X_u,X_v](p)=(-1/4,1/2)$ and $X_u(p)=(1/2,1/2)$.
The usual two-parameter Taylor expansion of the four smooth local flows
has mixed term $st[X_u,X_v]$; the extra factor $e^t$ in the third flow
subtracts $stX_u$.  Since $W_{s,0}=W_{0,t}=\id$, its remainder along $s=t$
is $O(s^3)$, proving the nonzero displacement.  Finally
$da([X_u,X_v]-X_u)=\mu\lambda-\mu=1-1=0$,
so the infinitesimal residue is tangent to a level set, as required by the
exact assignment identity.
\end{proof}

An interface that retains only the endpoint number can therefore discard a
geometrically observable residue.  Whether that residue is needed for a
particular computation is a question about its declared future observations,
answered by Paper~IV's contextual residual criterion.  Neither pants counts,
circle packings, nor scalar assignment identities prove a faithful
realization of Adva's triadic computation.  The local circle surgery and
sheet constructions that motivated this programme, with their precise
non-equivalences, are recorded in Appendix~\ref{app:p0-circle-surgery}.

\section{Interfaces to Papers I--IV}\label{sec:p0-interface}
This paper was enlarged to become the geometric foundation of the series.  The
division of labour between Paper~0 and Paper~I is fixed by the authoritative
amendment \path{governance/00b-paper-0-geometric-foundation-amendment.md}, and this
section records the resulting interface without restating either paper's
theorems.

\subsection{What Paper 0 establishes}

The proved spine of this paper is
\[
\begin{gathered}
  \text{left and right comb grammars}
  \longrightarrow
  \text{slot-$(1)$/slot-$(2)$ one-hole maps},\\
  \text{distributive expansion}
  \longrightarrow
  \text{same operator, different charges},\\
  \text{arithmetic motions on an AES}
  \longrightarrow
  \text{point path in } \mathfrak E_0,\\
  \text{projective operator}
  \longrightarrow
  \text{pole, fixed points, ripple pencil},\\
  \text{affine cocycles}
  \longrightarrow
  \text{relative defect}
  \longrightarrow
  \text{ACS weighted area},\\
  \text{contact form}
  \longrightarrow
  \text{non-integrable horizontal distribution}
  \longrightarrow
  \text{curvature } \mu\lambda,\\
  \Aff(1,K)=\Stab(\infty)
  \subset
  \PGL_2(K).
\end{gathered}
\]
The paper also supplies four laboratories: the basic hyperbolic model
$\mathfrak E_0$, the one-puncture model $\mathfrak E_1$, the pulled-back
horocycle pencil, and the three-dimensional contact model.  The finite
geometric-series and continued-fraction examples are exact at every truncation;
their infinite values are asserted only under the stated formal or analytic
convergence hypotheses.

Two statements in the paper are not theorems about AES and are labelled as
proposals where they occur: the descriptive name \emph{ripple geometry} for the dual
reading of Section~\ref{sec:p0-ripples}, and the language of \emph{tearing} of
Section~\ref{sec:p0-acs-tearing} together with the punctured reading of
Section~\ref{sec:p0-holed}.  Both rest on proved computations --- the
line-to-circle theorem, the weighted torsion--Stokes theorem, and the contact
curvature --- and neither claims a new isomorphism class of geometry.

\subsection{What remains in Paper I}

Paper~I begins one level earlier and keeps the history layer.  It retains
responsibility for:

\begin{enumerate}
  \item the intrinsic dependency-poset classification of all sequential binary
  trees, including mixed slot words;

  \item marked planar sequential trees and bounded/free marked spinal
  histories, with operand-slot chirality, mirror, temporal reversal, and path
  inverse kept distinct;

  \item projective evaluation of chronological marked histories, including
  ordinary-domain data and the affine sector;
  
  \item the $q=4$ Hecke sublanguage and its history-level relations;

  \item the regular-zero theorems, the complete splitting theorem, the
  foundational definition of a singular arithmetic expression space, the
  verified isolated-zero model, and the smooth parameter-family zero-set lemma;

  \item the interfaces to Papers~II, III, and~IV.
\end{enumerate}

Paper~I states the definition of a regular AES and its canonical frame as a
concise imported interface, because its zero theorems are stated in those terms;
everything else that moved here is referenced rather than repeated.  The earlier
version of that interface, which ran in the opposite direction, is superseded.

Two chapters of this paper are deliberately \emph{not} offered as stable interfaces
to the later papers.  Section~\ref{sec:p0-beyond-linear} states two proved
boundaries --- the boundary of finite-dimensional Lie-group closure and the
boundary of observables of the charge endpoint --- together with a vocabulary
imported from a companion programme; the boundaries are theorems, the vocabulary
is a research stance, and the later papers depend on neither.  Similarly, the
\emph{witness register} of Section~\ref{subsec:p0-holed-witnesses} and the two
registered problems of Subsection~\ref{subsec:p0-holed-open} are research
reports.  The new Section~\ref{sec:p0-compactification}, in contrast, provides
the stable finite-type construction and collar interface.  Section~\ref{sec:p0-holed}
is not without proved content: the definition of
a punctured space, the non-vanishing of the assignment gradient in a regular AES,
and the explicit punctured model realizing the four-circle configuration
(Theorem~\ref{thm:p0-four-circle-model}) are theorems, and the last of them may be
imported wherever a concrete punctured instance is needed in place of the disc
model of Paper~I.

\subsection{The dependency architecture}

The series dependency is
\[
  \boxed{
  \text{Paper 0}
  \longrightarrow
  \text{Paper I}
  \longrightarrow
  \{\text{Papers II, III, IV}\}.
  }
\]
The first arrow exports the following interfaces:

\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{ll}
\toprule
Paper 0 object & use in later papers \\
\midrule
comb and slot conventions & operand-slot chirality on sequential spines \\
distributive expansion & comparison of expansions with equal operator \\
regular AES and canonical frame & imported definition for zero theory \\
arithmetic motions and $\mathfrak E_0$ & model for analysis and for the flow \\
one-puncture model $\mathfrak E_1$ & first punctured instance \\
point path & bounded marked-history evaluation in the affine sector \\
ripple pencil and pole & motivation for bilateral projective continuation \\
affine cocycles & discrete order defect \\
history group and charge descent & what the ACS is, and what the motions keep \\
ACS and relative torsion & global torsion and its measures \\
contact form and horizontal curvature & horizontal calculus and function theory \\
the Reeb-quotient identification & the two models are one object \\
punctured models and their zero loci & verified finite-puncture instances \\
finite-type carrier and collar contracts & geometric input for Paper IV ports\\
tearing and the hole witnesses & research report; not yet an interface \\
\bottomrule
\end{tabular}
\end{center}

Papers~II and~III import the regular-AES definition, the canonical frame, the
basic hyperbolic model, the contact model, and the elementary bilateral
operators from this paper; they do not redefine them.  Paper~IV imports the
history layer from Paper~I and the affine torsion, finite-type carriers and
collar-reconstruction theorem from this paper.  Its finite program substitution
and numerical evaluation do not establish that every gate is an AES motion.

\subsection{Open extensions}

Several genuine problems remain, and they are recorded here rather than
advertised as results.

\begin{enumerate}
  \item Construct a projective analogue of the affine arithmetic expression
  space in which the pole and the ripple pencil are intrinsic rather than chosen
  through one upper-half-plane chart, and decide which path or ripple data
  descend through relations among history words.

  \item Decide whether the contact structure of Section~\ref{sec:p0-contact}
  admits a canonical compatible structure beyond the horizontal distribution,
  and if so which.  Neither a complex structure nor a horizontal metric is
  determined by the contact form alone.

  \item Determine whether the choice of punctures in Section~\ref{sec:p0-holed}
  can be made canonical, and whether a punctured model carries a ripple
  structure that survives at the puncture; the three registered programmes of
  Subsection~\ref{subsec:p0-holed-open} are the concrete routes.

  \item Extend the one-hole analysis to multi-wire expression networks while
  retaining ordinary-domain, pole, and fixed-point information, and develop a
  controlled theory of infinite arithmetic expressions that separates formal,
  analytic, projective, and computational convergence.

  \item Determine whether the non-linear algebraic structures proposed in
  Section~\ref{sec:p0-beyond-linear} can be defined intrinsically for AES, so
  that the two proved obstructions of that section are replaced by a positive
  description rather than a refusal.
\end{enumerate}

None of these problems is solved merely by the matrix representation or by the
existence of the contact form.  The stable conclusion of the present paper is
more elementary: the four arithmetic operations act as motions of one space,
their order defect is measured in the commutativization of that space, and the
contact structure of the same defect is what prevents the two motions from being
calibrated independently.

\section*{Acknowledgements and provenance}
\addcontentsline{toc}{section}{Acknowledgements and provenance}
The research direction, the choice of objects, and the mathematical statements
of this paper are the work of Mingli Yuan, who is the author, the corresponding
author, and the sole holder of scientific responsibility for the text.

The manuscript was produced in a hybrid workflow that must be named explicitly
rather than hidden.  DeepSeek Harness, an artificial-intelligence research agent
running the model \texttt{deepseek-v4-flash-vision-exp}, assisted with proof
drafting, with the formalization and machine checking of finite statements under
\texttt{paper-0/formal}, with the exact computations under
\texttt{paper-0/scripts}, with red-team reading of the claim statuses, and with
the preparation of \LaTeX{} source.  An agent is not a natural person: it cannot
hold copyright, cannot sign a transfer, and cannot correspond, so it appears on
the title page as assistance and not as a coauthor.  Contribution-level
provenance, including the commits and model identities where they are known, is
maintained in \texttt{AUTHORSHIP\_AND\_PROVENANCE.md}; the same document records
the standing rule that machine cross-checking is not independent human review.
The mathematical statuses used throughout, and the boundary between proved
statements and structural proposals, are those registered in
\texttt{governance/05b-paper-0-status-register.md}.

\appendix
\section{Elementary Calculations}\label{app:p0-calculations}
This appendix records calculations used in the main text.  They are included
to keep the elementary claims reproducible and to fix chronology and sign
conventions.

\subsection{Chronological products and one-hole recursion}

Let
\[
  F_k(z)=\frac{A^{(k)}z+B^{(k)}}{C^{(k)}z+D^{(k)}}
\]
have matrix representative
\[
  M_k=
  \begin{pmatrix}
    A^{(k)}&B^{(k)}\\
    C^{(k)}&D^{(k)}
  \end{pmatrix}.
\]
If $F_1$ acts first, the two-step action is
\[
  F_2(F_1(z)),
\]
and direct substitution gives the matrix $M_2M_1$.  Induction therefore gives
\[
  F_k\circ\cdots\circ F_1
  \longleftrightarrow
  M_k\cdots M_1.
\]
This is the convention used in \eqref{eq:p0-prefix-matrices}.

For affine matrices
\[
  M_k=\begin{pmatrix}\alpha_k&\beta_k\\0&1\end{pmatrix},
  \qquad
  P_{k-1}=\begin{pmatrix}A_{k-1}&B_{k-1}\\0&1\end{pmatrix},
\]
one has
\[
  M_kP_{k-1}
  =\begin{pmatrix}
     \alpha_kA_{k-1}&\alpha_kB_{k-1}+\beta_k\\
     0&1
   \end{pmatrix},
\]
which is the recursion \eqref{eq:p0-affine-prefix-recursion}.

\subsection{The ripple circle calculation}

For
\[
  F(z)=\frac{Az+B}{Cz+D},
  \qquad
  \Delta=AD-BC>0,
\]
one computes
\begin{align*}
  F(z)-\overline{F(z)}
  &=\frac{(Az+B)(C\bar z+D)-(A\bar z+B)(Cz+D)}{|Cz+D|^2}\\
  &=\frac{(AD-BC)(z-\bar z)}{|Cz+D|^2}.
\end{align*}
Dividing by $2i$ gives
\[
  \im F(z)=\frac{\Delta\,\im z}{|Cz+D|^2}.
\]
Writing $z=x+iy$ and imposing $\im F(z)=t$ gives
\[
  \Delta y=t\bigl((Cx+D)^2+C^2y^2\bigr).
\]
When $C\ne0$, division by $tC^2$ yields
\[
  \left(x+\frac DC\right)^2+y^2
  -\frac{\Delta}{tC^2}y=0,
\]
and completing the square yields \eqref{eq:p0-ripple-circle}.

For $J(z)=-1/z$, one has $A=D=0$, $B=-1$, $C=1$, and
$\Delta=1$.  Hence
\[
  x^2+\left(y-\frac1{2t}\right)^2=\left(\frac1{2t}\right)^2.
\]

\subsection{Powers of an affine map}

Let $T(z)=az+b$ with $a\ne0$.  Matrix multiplication gives
\[
  \begin{pmatrix}a&b\\0&1\end{pmatrix}^n
  =\begin{pmatrix}
     a^n&b(1+a+\cdots+a^{n-1})\\
     0&1
   \end{pmatrix}.
\]
If $a\ne1$, this is
\[
  \begin{pmatrix}
     a^n&b(1-a^n)/(1-a)\\
     0&1
   \end{pmatrix}.
\]
Writing $q=b/(1-a)$, the induced map becomes
\[
  T^n(z)=a^nz+q(1-a^n)=q+a^n(z-q).
\]
If $a=1$, the matrix power is
\[
  \begin{pmatrix}1&nb\\0&1\end{pmatrix},
\]
so $T^n(z)=z+nb$.

For the geometric-series update $T_r(s)=rs+1$, apply the same formula with
$a=r$, $b=1$, and $s=0$:
\[
  T_r^n(0)=\frac{1-r^n}{1-r}
\]
when $r\ne1$.

\subsection{Continued-fraction matrices}

Let
\[
  F_k(z)=a_k+\frac{b_k}{z},
  \qquad
  M_k=\begin{pmatrix}a_k&b_k\\1&0\end{pmatrix},
  \qquad b_k\ne0.
\]
Write
\[
  P_k=M_k\cdots M_1
     =\begin{pmatrix}p_k&r_k\\q_k&s_k\end{pmatrix}.
\]
Then
\[
  P_k
  =\begin{pmatrix}a_k&b_k\\1&0\end{pmatrix}
   \begin{pmatrix}p_{k-1}&r_{k-1}\\q_{k-1}&s_{k-1}\end{pmatrix}
  =\begin{pmatrix}
      a_kp_{k-1}+b_kq_{k-1}&a_kr_{k-1}+b_ks_{k-1}\\
      p_{k-1}&r_{k-1}
    \end{pmatrix}.
\]
Thus
\[
  q_k=p_{k-1},
  \qquad
  p_k=a_kp_{k-1}+b_kp_{k-2},
\]
with the analogous recurrence for the second column.  The $k$th truncation at
an initial value $z_0$ is
\[
  F_k\circ\cdots\circ F_1(z_0)
  =\frac{p_kz_0+r_k}{q_kz_0+s_k}.
\]
An ordinary truncation is admissible precisely when each intermediate
denominator is nonzero; the projective formula also records the stages at
which the orbit reaches infinity.

In the stationary golden-ratio case $a_k=b_k=1$, the first-column recurrence is
\[
  p_k=p_{k-1}+p_{k-2},
\]
which is the Fibonacci recurrence.  This gives the ratios displayed in
Example~\ref{ex:p0-golden-ratio}.

\subsection{The constructive projective factorization}

For completeness, assume $C\ne0$ and put
\[
  q=\frac DC,
  \qquad
  s=\frac{AD-BC}{C^2},
  \qquad
  t=\frac AC.
\]
Then
\begin{align*}
  T_t\circ D_s\circ J\circ T_q(z)
  &=t-\frac{s}{z+q}\\
  &=\frac{t(z+q)-s}{z+q}\\
  &=\frac{(A/C)z+AD/C^2-(AD-BC)/C^2}{z+D/C}\\
  &=\frac{(A/C)z+B/C}{z+D/C}\\
  &=\frac{Az+B}{Cz+D}.
\end{align*}
This verifies \eqref{eq:p0-projective-factorization} with the signs used in
the main text.

\section{Hyperbolic-Model Calculations}\label{app:p0-hyperbolic}
This appendix records the coordinate checks used for the basic hyperbolic
arithmetic expression space.  Throughout, \(\mu,\lambda>0\),
\[
 G=\{(x,y):x\in\mathbb R,\ y>0\},
 \qquad
 (x,y)(x',y')=(x+yx',yy'),
\]
and
\[
 g_{\mu,\lambda}
 =\frac1{y^2}
  \left(\frac{dx^2}{\mu^2}+\frac{dy^2}{\lambda^2}\right),
 \qquad
 a=-\frac xy.
\]
The elementary grid-map and Baumslag--Solitar calculations formerly included
here are now owned by Paper~0.

\subsection{Group coordinates and the invariant frame}

The identity of \(G\) is \((0,1)\), and
\[
 (x,y)^{-1}=\left(-\frac xy,\frac1y\right).
\]
For \(g_0=(x_0,y_0)\), left translation and its differential are
\[
 L_{g_0}(x,y)=(x_0+y_0x,y_0y),
 \qquad
 dL_{g_0}(\partial_x)=y_0\partial_x,
 \qquad
 dL_{g_0}(\partial_y)=y_0\partial_y.
\]
It follows that \(y\partial_x\) and \(y\partial_y\) are left-invariant.
The normalized arithmetic frame
\[
 X_u=-\mu y\partial_x,
 \qquad
 X_v=-\lambda y\partial_y
\]
is therefore left-invariant, and its dual coframe is
\[
 -\frac{dx}{\mu y},
 \qquad
 -\frac{dy}{\lambda y}.
\]
The sum of their squares is \(g_{\mu,\lambda}\).  The bracket is
\begin{align*}
 [X_u,X_v]
 &=[-\mu y\partial_x,-\lambda y\partial_y]\\
 &=-\mu\lambda y\partial_x
 =\lambda X_u,
\end{align*}
and hence \([X_u,X_v]a=\mu\lambda\), as required by the general
arithmetic-frame identity.

The same invariance can be checked directly:
\begin{align*}
 L_{(x_0,y_0)}^*g_{\mu,\lambda}
 &=
 \frac1{(y_0y)^2}
 \left(
  \frac{(y_0dx)^2}{\mu^2}
  +\frac{(y_0dy)^2}{\lambda^2}
 \right)\\
 &=g_{\mu,\lambda}.
\end{align*}

For a horocyclic chart, set
\[
 u=x,\qquad y=e^{\lambda v}.
\]
Then
\[
 (u,v)(u',v')
 =\bigl(u+e^{\lambda v}u',v+v'\bigr),
\]
and
\[
 X_u=-\mu e^{\lambda v}\partial_u,
 \qquad
 X_v=-\partial_v,
\]
while
\[
 g_{\mu,\lambda}
 =e^{-2\lambda v}\frac{du^2}{\mu^2}+dv^2,
 \qquad
 a=-u e^{-\lambda v}.
\]
The letters \(u,v\) in this chart are genuine coordinates, but the arithmetic
frame is not the coordinate frame.

\subsection{Inverse metric, gradient, and the eikonal identity}

In the \((x,y)\)-chart,
\[
 (g_{ij})
 =
 \begin{pmatrix}
  \dfrac1{\mu^2y^2}&0\\[5pt]
  0&\dfrac1{\lambda^2y^2}
 \end{pmatrix},
 \qquad
 (g^{ij})
 =
 \begin{pmatrix}
  \mu^2y^2&0\\
  0&\lambda^2y^2
 \end{pmatrix},
\]
and
\[
 \det(g_{ij})=\frac1{\mu^2\lambda^2y^4},
 \qquad
 d\operatorname{vol}_g
 =\frac{dx\wedge dy}{\mu\lambda y^2}.
\]
Since
\[
 a_x=-\frac1y,
 \qquad
 a_y=\frac{x}{y^2}=-\frac ay,
\]
the gradient is
\begin{align*}
 \nabla a
 &=g^{xx}a_x\partial_x+g^{yy}a_y\partial_y\\
 &=-\mu^2y\,\partial_x+\lambda^2x\,\partial_y.
\end{align*}
Its squared norm is
\begin{align*}
 |\nabla a|_g^2
 &=g^{xx}a_x^2+g^{yy}a_y^2\\
 &=\mu^2+\lambda^2\frac{x^2}{y^2}\\
 &=\mu^2+\lambda^2a^2.
\end{align*}
Alternatively,
\[
 X_u a=(-\mu y)\left(-\frac1y\right)=\mu,
 \qquad
 X_v a=(-\lambda y)\left(\frac{x}{y^2}\right)=\lambda a,
\]
so the framed and eikonal verifications agree.

\subsection{Curvature and completeness}

Two calculations give the curvature normalization.  First set
\[
 X=\frac{\lambda}{\mu}x.
\]
This is a global diffeomorphism of upper half-planes, and
\[
 g_{\mu,\lambda}
 =\frac1{\lambda^2}
  \frac{dX^2+dy^2}{y^2}.
\]
The standard metric \((dX^2+dy^2)/y^2\) is complete with curvature
\(-1\).  Constant rescaling by \(\lambda^{-2}\) gives a complete metric
of curvature \(-\lambda^2\).

For a direct Cartan calculation, use the positively oriented orthonormal coframe
\[
 \omega^1=\frac{dx}{\mu y},
 \qquad
 \omega^2=\frac{dy}{\lambda y}.
\]
Then
\[
 d\omega^1=\lambda\,\omega^1\wedge\omega^2,
 \qquad
 d\omega^2=0.
\]
The Levi--Civita connection form
\(\omega^1_{\ 2}=-\lambda\omega^1\) satisfies
\[
 d\omega^1=-\omega^1_{\ 2}\wedge\omega^2,
 \qquad
 d\omega^2=\omega^1_{\ 2}\wedge\omega^1.
\]
Its curvature form is
\[
 d\omega^1_{\ 2}
 =-\lambda\,d\omega^1
 =-\lambda^2\,\omega^1\wedge\omega^2.
\]
Thus \(K=-\lambda^2\), consistently with the coordinate rescaling.

\subsection{The Laplace--Beltrami operator}

With the divergence-of-gradient convention,
\[
 \Delta_g f
 =\frac1{\sqrt{\det g}}\,
  \partial_i\!\left(\sqrt{\det g}\,g^{ij}\partial_jf\right).
\]
Here
\[
 \sqrt{\det g}=\frac1{\mu\lambda y^2},
 \quad
 \sqrt{\det g}\,g^{xx}=\frac{\mu}{\lambda},
 \quad
 \sqrt{\det g}\,g^{yy}=\frac{\lambda}{\mu}.
\]
The last two coefficients are constant, so
\begin{equation}\label{eq:appendix-hyperbolic-laplacian}
 \Delta_{g_{\mu,\lambda}}f
 =\mu^2y^2f_{xx}+\lambda^2y^2f_{yy}.
\end{equation}
For \(a=-x/y\),
\[
 a_{xx}=0,
 \qquad
 a_{yy}=-\frac{2x}{y^3}=\frac{2a}{y^2}.
\]
Equation~\eqref{eq:appendix-hyperbolic-laplacian} therefore gives
\[
 \Delta_{g_{\mu,\lambda}}a=2\lambda^2a.
\]

\section{Affine Cocycle Calculations}\label{app:p0-affine-cocycles}
This appendix supplements Proposition~\ref{prop:affine-cocycle-formulas} with
expanded calculations.  All discrete formulas hold over an arbitrary field
$K$, and every multiplier is assumed nonzero.

\subsection{Alternating expressions: the elementary arithmetic origin}
\label{subsec:appendix-alternating-origin}

Early drafts called these objects \emph{alternating threadlike expressions}
\cite{Yuan2023AEGAlternatingExpressions}.  The elementary observation behind
them is that an addition changes a value, whereas each subsequent
multiplication transports that change to a new scale.  We recover that
calculation before using affine coordinates or a continuous model.

\begin{definition}[Alternating arithmetic expression]
\label{def:appendix-alternating-expression}
Fix $q_i\in K^\times$ and $\mu_i\in K$ for $i=1,\ldots,n$.  An
\emph{alternating expression} $\alpha$ is the chronological slot-$(1)$ word that,
in each pair, first multiplies by $q_i$ and then adds $\mu_i$.  Applied to
the initial value $\mu_0$, its successive values are
\begin{equation}
  w_0=\mu_0,\qquad w_i=q_iw_{i-1}+\mu_i.
  \label{eq:appendix-alternating-arithmetic-recursion}
\end{equation}
The two operations in a pair remain distinct marked events, even when the
pair is evaluated as one affine map.
\end{definition}

A finite word consisting of additions and nonzero scalings can be padded to
this alternating pattern by inserting $+0$ or $\times1$.  This preserves its
operator, not its literal tree or full marked history, and supplies no unique
normal form.  Slot-$(1)$ subtraction and division by a nonzero constant can
first be interpreted as addition of a negative constant and multiplication by
an inverse.  A slot-$(2)$ reciprocal $c/z$ is not covered by this argument.

\begin{proposition}[Arithmetic expansion and exact perturbation]
\label{prop:appendix-alternating-arithmetic-perturbation}
With the empty product equal to $1$, the recurrence
\eqref{eq:appendix-alternating-arithmetic-recursion} has value
\begin{equation}
  w_n=\mu_0\prod_{j=1}^n q_j
      +\sum_{i=1}^n\mu_i\prod_{j=i+1}^n q_j.
  \label{eq:appendix-alternating-arithmetic-expansion}
\end{equation}
Keep the same operations and constants, but replace the initial value by
$\widetilde\mu_0$, obtaining values $\widetilde w_i$.  Then, at every prefix,
\begin{equation}
  \widetilde w_i-w_i
    =\left(\prod_{j=1}^i q_j\right)(\widetilde\mu_0-\mu_0).
  \label{eq:appendix-alternating-arithmetic-perturbation}
\end{equation}
If $\widetilde\mu_0\ne\mu_0$, the exact difference quotient is
\begin{equation}
  \frac{\widetilde w_i-w_i}{\widetilde\mu_0-\mu_0}
    =\prod_{j=1}^i q_j.
  \label{eq:appendix-alternating-arithmetic-ratio}
\end{equation}
\end{proposition}

\begin{proof}
The first two steps, using only distributivity, give
\[
  w_1=q_1\mu_0+\mu_1,\qquad
  w_2=q_2q_1\mu_0+q_2\mu_1+\mu_2.
\]
At each next step multiplication by $q_{n+1}$ extends every displayed product,
and the final addition supplies the term $\mu_{n+1}$ with empty suffix
product.  Induction, starting at $n=0$, proves
\eqref{eq:appendix-alternating-arithmetic-expansion}.  For the perturbation,
subtract the two recurrences directly:
\[
  \widetilde w_i-w_i
   =(q_i\widetilde w_{i-1}+\mu_i)-(q_iw_{i-1}+\mu_i)
   =q_i(\widetilde w_{i-1}-w_{i-1}).
\]
Iterating from $\widetilde w_0-w_0=\widetilde\mu_0-\mu_0$ proves
\eqref{eq:appendix-alternating-arithmetic-perturbation}; division by the
nonzero initial difference proves
\eqref{eq:appendix-alternating-arithmetic-ratio}.
\end{proof}

No smallness hypothesis, derivative or limit is used.  For example, the rational
word ``multiply by $2$, add $1$, multiply by $3$, add $4$'' sends $5$ to $37$
and $6$ to $43$.  The difference $6$ is exactly $2\cdot3$ times the initial
difference $1$.  It is an exact gain formula, not a truncation of a Taylor
expansion.  With $q_i=s_i$ and $\mu_i=t_i$, the same calculation is the
elementary source of the general affine formulas below.

\subsection{Prefix recursion and closed form}

For the prefix history $(f_1,\ldots,f_k)$, write
\[
  F_k=f_k\circ\cdots\circ f_1,
  \qquad
  F_k(x)=\Phi_kx+\xi_k,
\]
with $F_0(x)=x$.  If $f_{k+1}(x)=s_{k+1}x+t_{k+1}$, then
\begin{equation}
  \Phi_{k+1}=s_{k+1}\Phi_k,
  \qquad
  \xi_{k+1}=s_{k+1}\xi_k+t_{k+1}.
  \label{eq:appendix-prefix-affine-recursion}
\end{equation}
Iterating the first recursion gives
\[
  \Phi_k=s_k\cdots s_1.
\]
Iterating the second one gives
\begin{align*}
  \xi_1&=t_1,\\
  \xi_2&=s_2t_1+t_2,\\
  \xi_3&=s_3s_2t_1+s_3t_2+t_3,\\
  \xi_4&=s_4s_3s_2t_1+s_4s_3t_2+s_4t_3+t_4.
\end{align*}
The pattern is
\[
  \xi_k=\sum_{i=1}^{k}t_i\prod_{j=i+1}^{k}s_j.
\]
Substitution in \eqref{eq:appendix-prefix-affine-recursion} proves this formula
inductively, including the final term through the empty-product convention.

The source-normalized prefix coordinate
$\widehat\xi_k=\Phi_k^{-1}\xi_k$ obeys a different recursion.  From
\eqref{eq:appendix-prefix-affine-recursion},
\begin{align}
  \widehat\xi_{k+1}
  &=\frac{s_{k+1}\xi_k+t_{k+1}}
          {s_{k+1}\Phi_k}
   =\widehat\xi_k+\frac{t_{k+1}}{\Phi_{k+1}}.
  \label{eq:appendix-normalized-prefix-recursion}
\end{align}
Starting from $\widehat\xi_0=0$ therefore gives
\[
  \widehat\xi_k
  =\sum_{i=1}^{k}\frac{t_i}{\Phi_i}
  =\sum_{i=1}^{k}\frac{t_i}{\prod_{j=1}^{i}s_j}.
\]
This second derivation makes the past normalization explicit at every prefix.

\subsection{Suffix transport and the future-weight kernel}

For $0\le i\le n$, define the scale of the strict suffix after step $i$ by
\[
  S_{i\to n}=\prod_{j=i+1}^{n}s_j,
  \qquad S_{n\to n}=1.
\]
Then the target-frame translation is simply
\begin{equation}
  \xi_n=\sum_{i=1}^{n}S_{i\to n}t_i.
  \label{eq:appendix-suffix-transport}
\end{equation}
To verify the interpretation, replace only $t_i$ by $t_i+\epsilon$.  All
states before step $i$ are unchanged.  At step $i$ the output gains
$\epsilon$, and every later affine map multiplies this change by its scale.
Thus the final endpoint changes by
\[
  \epsilon s_{i+1}\cdots s_n
  =\epsilon S_{i\to n}.
\]
The coefficient in \eqref{eq:appendix-suffix-transport} is therefore exactly
the transport of an additive event to the target frame.

\subsection{Alternating addition--scale histories}
\label{subsec:appendix-alternating-logarithmic}

Now specialize the arithmetic multipliers to $q_i=e^{m_i}>0$ over
$\mathbb R$.  This positivity concerns the multipliers; the initial value
and additive increments may have either sign.  The pairs become
\[
  x\xmapsto{\,e^{m_i}\,}e^{m_i}x
  \xmapsto{\,+\mu_i\,}e^{m_i}x+\mu_i,
  \qquad i=1,\ldots,n,
\]
applied from $i=1$ to $i=n$.  At the level of affine steps this has
$s_i=e^{m_i}$ and $t_i=\mu_i$.  Define prefix and suffix logarithmic
scales by
\[
  M_i=\sum_{j=1}^{i}m_j,
  \qquad
  M_{i+1:n}=\sum_{j=i+1}^{n}m_j.
\]
Proposition~\ref{prop:affine-cocycle-formulas} becomes
\begin{align}
  \Phi_n&=e^{M_n},
  \label{eq:appendix-alternating-scale}\\
  \xi_n&=\sum_{i=1}^{n}\mu_i e^{M_{i+1:n}},
  \label{eq:appendix-alternating-target}\\
  \widehat\xi_n&=\sum_{i=1}^{n}\mu_i e^{-M_i}.
  \label{eq:appendix-alternating-source}
\end{align}
For $n=3$, direct expansion checks the target formula:
\begin{align*}
  x
  &\longmapsto e^{m_1}x+\mu_1\\
  &\longmapsto e^{m_2+m_1}x
      +e^{m_2}\mu_1+\mu_2\\
  &\longmapsto e^{m_3+m_2+m_1}x
      +e^{m_3+m_2}\mu_1
      +e^{m_3}\mu_2+\mu_3.
\end{align*}
Dividing the translation line by
$e^{m_1+m_2+m_3}$ gives
\[
  \widehat\xi_3
  =\mu_1e^{-m_1}
   +\mu_2e^{-(m_1+m_2)}
   +\mu_3e^{-(m_1+m_2+m_3)},
\]
in agreement with \eqref{eq:appendix-alternating-source}.

The convention in this example is ``scale, then add'' within each pair.  If a
source instead groups the elementary operations as ``add, then scale'', the
translation attached to that pair is $e^{m_i}\mu_i$, not $\mu_i$.
Converting the pair to the common affine form $s_ix+t_i$ before using the
cocycle formulas prevents this convention change from being hidden.

For the original initial perturbation
$\widetilde\mu_0=e^{\eta_0}\mu_0+\epsilon_0$, the arithmetic identity gives
\[
  \widetilde w_n-w_n
   =e^{M_n}\bigl((e^{\eta_0}-1)\mu_0+\epsilon_0\bigr).
\]
The first recurrence starts at $w_0=\mu_0$, and its companion starts at
$\widetilde w_0=\widetilde\mu_0$.  Any ratio by their initial difference
requires that difference to be nonzero.

\subsection{From arithmetic weights to ACS and scale normalization}
\label{subsec:appendix-alternating-acs-scale}

For this same word, draw the ACS path of Definition~\ref{def:acs}.  The $i$th
vertical edge adds $m_i$ to $M$, and the following horizontal edge adds
$\mu_i$ to $A$ at height $M_i$.  Thus direct integration along the horizontal
edges gives
\begin{equation}
  \int_{C_\alpha}e^{-M}\,dA
    =\sum_{i=1}^n\mu_i e^{-M_i}=\widehat\xi_n,
  \qquad
  w_n=e^{M_n}(\mu_0+\widehat\xi_n).
  \label{eq:appendix-alternating-acs-bridge}
\end{equation}
This recovers Proposition~\ref{prop:acs-evaluation} for alternating words.
The initial perturbation is multiplied by the total scale $e^{M_n}$; an
additive increment $\mu_i$ is multiplied only by its remaining suffix scale
$e^{M_n-M_i}$.  These are distinct quantities forced by the same expansion.
The charge endpoint $(\sum_i\mu_i,M_n)$ forgets the heights at which the
additions occurred, whereas the weighted integral retains their effect.

Grouping consecutive pairs into blocks uses the chronological cocycle law
below: each block has an exact effective scale and translation.  Retaining
the original events distinguishes this operator summary from the full
history.  Accumulated scale and the normalization $e^{-M_n}$ supplied an
arithmetic starting point for the later renormalization discussion
\cite{Yuan2025AEGScaleRenormalization}.  The finite identities proved here
support that motivation; identifying a particular blocking and rescaling
procedure with a renormalization transformation requires further definitions.
The historical interpretation is recorded separately from those identities.

\subsection{Concatenation in target and normalized coordinates}

Let
\[
  \rho(\gamma)=g(\Phi_\gamma,\xi_\gamma),
  \qquad
  \rho(\delta)=g(\Phi_\delta,\xi_\delta),
\]
where $g(\Phi,\xi)(x)=\Phi x+\xi$.  Since $\gamma\delta$ performs $\gamma$
first,
\begin{align*}
  \rho(\gamma\delta)(x)
  &=\rho(\delta)(\rho(\gamma)(x))\\
  &=\Phi_\delta(\Phi_\gamma x+\xi_\gamma)+\xi_\delta\\
  &=\Phi_\delta\Phi_\gamma x
    +\Phi_\delta\xi_\gamma+\xi_\delta.
\end{align*}
This yields the target-coordinate pair
\[
  (\Phi_{\gamma\delta},\xi_{\gamma\delta})
  =(\Phi_\delta\Phi_\gamma,
    \Phi_\delta\xi_\gamma+\xi_\delta).
\]
For normalized coordinates,
\begin{align*}
  \widehat\xi_{\gamma\delta}
  &=\frac{\Phi_\delta\xi_\gamma+\xi_\delta}
          {\Phi_\delta\Phi_\gamma}\\
  &=\widehat\xi_\gamma
    +\Phi_\gamma^{-1}\widehat\xi_\delta.
\end{align*}
The first formula transports the earlier translation forward by the later
scale.  The second transports the later normalized translation back through
the earlier scale.

For three histories, repeated use gives
\begin{align*}
  \xi_{\gamma\delta\epsilon}
  &=\Phi_\epsilon\Phi_\delta\xi_\gamma
    +\Phi_\epsilon\xi_\delta+\xi_\epsilon,\\
  \widehat\xi_{\gamma\delta\epsilon}
  &=\widehat\xi_\gamma
    +\Phi_\gamma^{-1}\widehat\xi_\delta
    +(\Phi_\delta\Phi_\gamma)^{-1}
      \widehat\xi_\epsilon.
\end{align*}
These are the block-history versions of future weighting and past
normalization.

\subsection{Inverse histories and relative comparison}

The affine inverse is
\begin{equation}
  g(\Phi,\xi)^{-1}
  =g(\Phi^{-1},-\Phi^{-1}\xi).
  \label{eq:appendix-affine-inverse}
\end{equation}
Indeed,
\begin{align*}
  g(\Phi^{-1},-\Phi^{-1}\xi)
  \bigl(\Phi x+\xi\bigr)
  &=x+\Phi^{-1}\xi-\Phi^{-1}\xi=x.
\end{align*}
Using \eqref{eq:appendix-affine-inverse}, the relative affine defect is
\begin{align}
  \rho(\delta)^{-1}\rho(\gamma)
  &=g\left(
      \frac{\Phi_\gamma}{\Phi_\delta},
      \frac{\xi_\gamma-\xi_\delta}{\Phi_\delta}
    \right).
  \label{eq:appendix-relative-affine-matrix}
\end{align}
In matrices, the same computation is
\[
  \begin{pmatrix}
    \Phi_\delta^{-1}&-\Phi_\delta^{-1}\xi_\delta\\0&1
  \end{pmatrix}
  \begin{pmatrix}
    \Phi_\gamma&\xi_\gamma\\0&1
  \end{pmatrix}
  =
  \begin{pmatrix}
    \Phi_\delta^{-1}\Phi_\gamma&
    \Phi_\delta^{-1}(\xi_\gamma-\xi_\delta)\\0&1
  \end{pmatrix}.
\]
If $\Phi_\gamma=\Phi_\delta=\Phi$, the relative element is a pure translation
by $(\xi_\gamma-\xi_\delta)/\Phi$.  The unnormalized endpoint difference is
$\xi_\gamma-\xi_\delta$.  These two scalar quantities differ by the common
scale and should not be identified.

\subsection{The elementary order square}

Let
\[
  A_\mu=
  \begin{pmatrix}1&\mu\\0&1\end{pmatrix},
  \qquad
  S_q=
  \begin{pmatrix}q&0\\0&1\end{pmatrix}.
\]
Under the chronological convention, first adding and then scaling has matrix
\[
  S_qA_\mu
  =\begin{pmatrix}q&q\mu\\0&1\end{pmatrix},
\]
whereas first scaling and then adding has matrix
\[
  A_\mu S_q
  =\begin{pmatrix}q&\mu\\0&1\end{pmatrix}.
\]
Their endpoint difference is
\[
  (qx+q\mu)-(qx+\mu)=\mu(q-1).
\]
Taking the second history as reference gives
\begin{align*}
  (A_\mu S_q)^{-1}(S_qA_\mu)
  &=\begin{pmatrix}1&\mu(1-q^{-1})\\0&1\end{pmatrix}.
\end{align*}
Thus the relative group translation is $\mu(1-q^{-1})$, while the open
endpoint defect is $\mu(q-1)$.  The latter is the former multiplied by the
common target scale $q$.

Closing the comparison into a group commutator produces yet another ordered
quantity.  For example,
\begin{align*}
  S_qA_\mu S_q^{-1}A_\mu^{-1}
  &=\begin{pmatrix}1&(q-1)\mu\\0&1\end{pmatrix},\\
  A_\mu S_qA_\mu^{-1}S_q^{-1}
  &=\begin{pmatrix}1&(1-q)\mu\\0&1\end{pmatrix}.
\end{align*}
The signs differ because the loop orientations differ.  These closed-loop
calculations are recorded only to audit conventions; the torsion theory and
its orientation choices are introduced in Section~\ref{sec:p0-acs-tearing}.

\subsection{Exact perturbation propagation at every prefix}

Let $x$ and $\widetilde x$ be two initial values, and propagate both through
the same history.  Set
\[
  x_k=F_k(x),
  \qquad
  \widetilde x_k=F_k(\widetilde x).
\]
Taking $q_i=s_i$, $\mu_i=t_i$, $\mu_0=x$ and
$\widetilde\mu_0=\widetilde x$ in the elementary identity
\eqref{eq:appendix-alternating-arithmetic-perturbation} gives
\begin{equation}
  \widetilde x_k-x_k
  =\left(\prod_{i=1}^{k}s_i\right)(\widetilde x-x)
  =\Phi_k(\widetilde x-x).
  \label{eq:appendix-prefix-perturbation}
\end{equation}
The translations cancel at each step; only the scale cocycle propagates the
initial difference.  Over $\mathbb R$, if $s_i=e^{\lambda_i}$, then
\[
  \frac{\widetilde x_k-x_k}{\widetilde x-x}
  =e^{\lambda_1+\cdots+\lambda_k}.
\]
No limiting process is involved in this identity.
The displayed ratio requires $\widetilde x\ne x$; the difference identity
\eqref{eq:appendix-prefix-perturbation} also includes equal initial values.

\subsection{Differential conversion check}

Finally, on the positive real affine group let $\Phi=e^M$ and
$\widehat\xi=e^{-M}\xi$.  The product rule gives
\begin{align*}
  d\widehat\xi
  &=d(e^{-M}\xi)\\
  &=-e^{-M}\xi\,dM+e^{-M}d\xi\\
  &=e^{-M}(d\xi-\xi dM).
\end{align*}
Therefore
\[
  d\xi-\xi dM=e^M d\widehat\xi.
\]
This verifies that the translation component of $dg\,g^{-1}$ is the target
scale times the differential of the source-normalized coordinate.  It does
not identify $dg\,g^{-1}$ with $g^{-1}dg$, whose translation component is
$e^{-M}d\xi$.

\subsection{Left and right group data}

The affine group is represented by
\[
  g(\Phi,\xi)=
  \begin{pmatrix}\Phi&\xi\\0&1\end{pmatrix},
  \qquad \Phi\in K^\times.
\]
With the column action, matrix multiplication gives
\begin{equation}
  g(\Phi_2,\xi_2)g(\Phi_1,\xi_1)
  =g(\Phi_2\Phi_1,\Phi_2\xi_1+\xi_2).
  \label{eq:appendix-affine-group-law}
\end{equation}
Thus the earlier translation is rescaled by the later affine map.  Equation
\eqref{eq:appendix-affine-group-law} is the two-factor origin of the
target-frame cocycle.

Over the positive real component, write $\Phi=e^M$.  The two
Maurer--Cartan forms used in Section~\ref{sec:p0-affine-cocycles} have the
following readings.

\begin{center}
\begin{tabular}{lll}
\toprule
Form & Translation component & Frame \\
\midrule
$g^{-1}dg$ & $e^{-M}d\xi$ & body/source \\
$dg\,g^{-1}$ & $d\xi-\xi dM$ & spatial/target \\
\bottomrule
\end{tabular}
\end{center}

The words ``left'' and ``right'' here refer to invariant differential forms on
the affine group.  They do not refer to first and second operand slots.  The
operand-slot mirror is syntactic; the Maurer--Cartan distinction is
group-theoretic.

\subsection{Target and source-normalized translation coordinates}

For $x\mapsto\Phi x+\xi$, the symbol $\xi$ always denotes target-frame
translation.  The source-normalized coordinate is
\[
  \widehat\xi=\Phi^{-1}\xi.
\]
Their discrete and differential conversions are
\[
  \xi=\Phi\widehat\xi,
  \qquad
  \widehat\xi=\Phi^{-1}\xi,
\]
and, when $\Phi=e^M$,
\[
  d\xi=\xi\,dM+e^M d\widehat\xi.
\]
No formula in the main text changes from $\xi$ to $\widehat\xi$ without this
normalization being displayed.

\section{ACS and Contact Calculations}\label{app:p0-acs-contact}
This appendix records sign checks and coordinate calculations used in
Sections~8 and~9.  The chronological convention is unchanged: entries in a
history are performed from left to right.  The ACS is oriented by
\(dA\wedge dM\), and the contact state space is oriented by
\(du\wedge da\wedge dv\).

\subsection{The oriented ACS rectangle}

Let
\[
    \gamma=(\mathsf A_p,\mathsf M_q),
    \qquad
    \delta=(\mathsf M_q,\mathsf A_p).
\]
Their common terminal multiplicative charge is \(M_*=q\).  The chain
\(C_\gamma-C_\delta\) traverses the bottom edge from \((0,0)\) to \((p,0)\),
the right edge to \((p,q)\), the top edge back to \((0,q)\), and the left edge
back to the origin.  For \(p,q>0\) this is the positive boundary convention
for \(dA\wedge dM\).  Since vertical edges do not contribute to
\(\eta_*=e^{q-M}dA\),
\begin{align*}
    \int_{C_\gamma-C_\delta}\eta_*
      &=\int_0^p e^q\,dA+\int_p^0 1\,dA\\
      &=p(e^q-1).
\end{align*}
On the other hand,
\[
    \int_{[0,p]\times[0,q]}e^{q-M}\,dA\wedge dM
      =p\int_0^q e^{q-M}\,dM
      =p(e^q-1).
\]
This verifies both the sign and the target-frame weight.

The same formula holds for signed \(p\) and \(q\).  More precisely, regard the
rectangle as the oriented singular chain parametrized by
\[
    R_{p,q}(s,t)=(sp,tq),
    \qquad 0\le s,t\le1.
\]
Its pulled-back orientation form is \(pq\,ds\wedge dt\), so orientation
reverses automatically when exactly one side is negative.  Direct integration
still gives
\[
    \int_{R_{p,q}}e^{q-M}\,dA\wedge dM=p(e^q-1).
\]
Thus no separate ``unsigned area'' convention is needed.

\subsection{A closed charge path with nonzero evaluation defect}

Consider the chronological loop
\[
    \ell=(\mathsf A_p,\mathsf M_q,
           \mathsf A_{-p},\mathsf M_{-q}).
\]
Its total ACS charge is \((0,0)\), the same as the empty history
\(\varnothing\), but
\begin{align*}
    \nu_x(\ell)
      &=e^{-q}\bigl(e^q(x+p)-p\bigr)\\
      &=x+p(1-e^{-q}).
\end{align*}
Hence
\[
    \tau(\ell,\varnothing)=p(1-e^{-q}).
\]
Here \(M_*=0\), so \(\eta_*=e^{-M}dA\).  The ACS path of \(\ell\) is the
oriented rectangle boundary itself, and
\[
    \int_{C_\ell}e^{-M}\,dA
      =p-p e^{-q}
      =p(1-e^{-q}).
\]
This example simultaneously checks the closed-loop sign and shows why zero
total charge is weaker than operator neutrality.

For a self-intersecting charge path, the same computation is performed on a
singular two-chain with integer multiplicities.  Decomposing a filling into
oriented rectangles adds their signed weighted integrals; overlap is counted
with the sum of multiplicities.  This is the precise replacement for speaking
of ``the region enclosed'' by a self-intersecting loop.

\subsection{Finite contact compositions}

Write \(p=\mu h\) and \(q=\lambda k\).  On the assignment coordinate, the two
horizontal flows act by
\[
    A_h(a)=a+p,
    \qquad
    M_k(a)=e^q a.
\]
The open comparison is
\begin{align*}
    (M_k\circ A_h)(a)&=e^q(a+p),\\
    (A_h\circ M_k)(a)&=e^q a+p,
\end{align*}
and therefore
\[
    (M_k\circ A_h)(a)-(A_h\circ M_k)(a)
      =p(e^q-1).
\]
For the closed chronological word \(A_h,M_k,A_{-h},M_{-k}\), the induced
composition is
\[
    M_{-k}\circ A_{-h}\circ M_k\circ A_h,
\]
and
\begin{align*}
    (M_{-k}\circ A_{-h}\circ M_k\circ A_h)(a)
      &=e^{-q}\bigl(e^q(a+p)-p\bigr)\\
      &=a+p(1-e^{-q}).
\end{align*}
Consequently
\[
    T_{\mathrm{closed}}
      =p(1-e^{-q})
      =e^{-q}p(e^q-1)
      =e^{-q}T_{\mathrm{open}}.
\]
The equality after multiplication by \(e^q\) is a change to the common target
frame, not an equality of the two raw finite defects.

\subsection{Darboux coordinates and the Reeb field}

Assume \(\mu\lambda\ne0\) and introduce natural coordinates
\[
    \widetilde u=\mu u,
    \qquad
    \widetilde v=\lambda v.
\]
Then
\[
    \alpha=da-d\widetilde u-a\,d\widetilde v.
\]
Set
\[
    x=\widetilde v,
    \qquad y=a,
    \qquad z=a-\widetilde u.
\]
This is a global affine change of coordinates on \(\mathbb R^3\), and
\[
    dz-y\,dx
      =da-d\widetilde u-a\,d\widetilde v
      =\alpha.
\]
Thus the contact form is in the standard Darboux form.  The arithmetic
structure is not a new local contact-isomorphism class; it is the distinguished
frame \((D_u,D_v)\) and its interpretation by addition and scaling.

For completeness, the Reeb field \(R\) is determined by
\[
    \alpha(R)=1,
    \qquad
    \iota_Rd\alpha=0.
\]
Since \(d\alpha=-\lambda da\wedge dv\), its kernel is spanned by
\(\partial_u\).  Hence
\[
    R=-\frac1\mu\partial_u.
\]
In the Darboux coordinates above this is \(R=\partial_z\), as expected.

\subsection{Expanded scalar-curvature calculation}

Let \(F=F(u,v,a)\).  Expanding the two ordered derivatives gives
\begin{align*}
    D_uD_vF
       &=F_{uv}+\lambda aF_{ua}+\mu F_{av}
         +\mu\lambda F_a+\mu\lambda aF_{aa},\\
    D_vD_uF
       &=F_{vu}+\mu F_{va}+\lambda aF_{au}
         +\mu\lambda aF_{aa}.
\end{align*}
Equality of the mixed coordinate derivatives leaves
\[
    D_uD_vF-D_vD_uF=\mu\lambda F_a.
\]
Multiplying by \(du\wedge dv\) yields
\[
    \mathcal R_H(F)
       =\mu\lambda(\partial_aF)\,du\wedge dv.
\]
This is an antisymmetrized calculation on scalar fields.  It neither defines
\(\delta_H\) on one-forms nor claims that a graded differential has been
constructed.

\section{Circle Surgery and Branched-Sheet Models}\label{app:p0-circle-surgery}
The circle and sheet pictures motivating finite-type AES compactification are
useful local models, but they preserve different structures.  This appendix
records the exact statements needed to keep those pictures from becoming
unproved global identifications.

\subsection{Triangular gaps and four initial branches}

\begin{proposition}[M\"obius equivalence of non-degenerate triangular gaps]
\label{prop:p0-apollonian-gap-equivalence}
Let $G$ be a specified curvilinear triangular gap bounded by three mutually
tangent circles on the Riemann sphere, with three distinct tangency points
and disjoint chosen circle interiors.  Any two such marked gaps, with matching
cyclic order, are M\"obius equivalent.  This equivalence carries every finite
generation of their standard Apollonian inscribed-circle recursion to the
corresponding generation.
\end{proposition}

\begin{proof}
Send one tangency point to infinity.  The two circles through it become
parallel lines, and the third becomes a circle tangent to both lines.
A Euclidean similarity makes their separation $2$ and the circle radius $1$;
translation along the strip fixes its centre.  Selecting the matching gap
and cyclic marking fixes the remaining choice.  This gives a common normal
form.  In that strip each of the two chosen cusp gaps has a unique circle
inside it tangent to its three bounding circles: tangency to both parallel
lines forces radius $1$ and the centre onto their midline; tangency to the
existing unit circle then places the centre at distance $2$ along that
midline, on the chosen side.  M\"obius transformations preserve
circles, incidence, tangency and containment of the chosen spherical discs,
so uniqueness identifies the inserted circle and then its three child gaps.
Induction proves the assertion for every finite generation.  The standard
recursive packing is described in \cite{GrahamEtAl2005Apollonian}.
\end{proof}

The three tangencies lie on a dual circle orthogonal to the bounding circles.
In its Poincar\'e disc, their arcs bound an ideal hyperbolic triangle; doubling
that triangle along its geodesic sides produces a three-cusp sphere.  Each
child gap has its own dual disc.  The newly inscribed circle is not thereby a
horocycle for the original disc metric, and ordinary three-cusp point
compactification does not generate an Apollonian packing.

If a central circle splits a four-sided initial gap into four triangular gaps,
subsequent standard Apollonian filling produces $4\cdot3^n$ gaps at depth
$n\ge0$.  Four initial entries do not define four-way recursion at every
stage.  A four-marked parent gap also retains marking data: the real modulus
of a marked planar quadrilateral should not be confused with the complex
cross-ratio modulus of four punctures on a sphere.

\subsection{The AES four-circle configuration is not the tangent ring}

\begin{proposition}[Incidence obstruction and an explicit deformation]
\label{prop:p0-four-circle-deformation}
The four circles of Proposition~\ref{prop:p0-puncture-tangent-cone} are not
M\"obius equivalent to four equal circles in a cyclic tangent ring with
adjacent tangencies distinct.  They are connected as circle configurations
by the continuous family
\[
 C_j(t):\quad |z-t\rho i^j|=\rho,
 \qquad j=0,1,2,3,\quad 1\le t\le\sqrt2.
\]
At $t=\sqrt2$, adding $|z|=(\sqrt2-1)\rho$ leaves four triangular gaps of
the preceding proposition.
\end{proposition}

\begin{proof}
At $t=1$ all four circles pass through $0$; adjacent ones intersect at a right
angle and opposite ones are tangent at $0$.  In the tangent ring there is no
common point, adjacent circles are tangent, and opposite circles are disjoint.
M\"obius transformations preserve concurrence and intersection angles, so
cannot identify the configurations.  At $t=\sqrt2$, adjacent centre distance
is $\sqrt2t\rho=2\rho$, while opposite centre distance is $2t\rho>2\rho$.
The distance of any centre from $0$ is $\sqrt2\rho$, equal to the sum of the
large radius and $(\sqrt2-1)\rho$; hence the new central circle is tangent
to all four.  Each adjacent pair and the central circle bound a
non-degenerate triangular gap.
\end{proof}

This is a deformation of circle incidence, not a deformation theorem for AES.
The four-circle AES of Theorem~\ref{thm:p0-four-circle-model} uses only local
arcs inside $D_r$, $r<\rho$.  Moving the entire circles does not prove that
its assignment, metric, critical set or puncture count continues along the
family.  Those data must be constructed and checked separately.

\subsection{A three-sheet model requires cuts and an extra base sheet}

Let $D$ be a disc about $O$, and write $N,W,S,E$ for its northern, western,
southern and eastern half-discs.  Every open quadrant belongs to exactly two
of these four sets.  Three sheets per quadrant therefore require an
independent copy of $D$ as well.  Assemble temporary sheets
$A=D$, $B=N\cup S$, $C=W\cup E$, with the half-disc joins specified.
Cut along the positive coordinate rays and identify banks by the
transpositions $(A\ B)$ and $(A\ C)$.  The monodromy around $O$ is a
three-cycle, with its direction depending on the declared crossing convention.

\begin{proposition}[The resulting local branched cover]
\label{prop:p0-three-sheet-cover}
The transitive monodromy just described gives a connected three-sheet cover
of $D\setminus\{O\}$.  With the pulled-back complex structure its one-point
extension has local form $\pi(w)=w^3$.  The metric completion of the pulled-back
Euclidean length metric has cone angle $6\pi$ at that point.
\end{proposition}

\begin{proof}
The fundamental group of the punctured disc is $\mathbb Z$; the action of its
generator is a three-cycle and its stabilizer subgroup is $3\mathbb Z$.
The classification of covers identifies this connected cover with the
punctured-disc power map \cite[\S1.3]{Hatcher2002}.  That map extends
holomorphically by $w=0$.  If $w=re^{i\theta}$, its metric pullback is
\[
 9r^4dr^2+9r^6d\theta^2=dR^2+9R^2d\theta^2,
 \qquad R=r^3,\quad \theta\in\mathbb R/(2\pi\mathbb Z).
\]
A circle of radius $R$ therefore has length $6\pi R$.  This is a cone length
metric; its tensor degenerates at $w=0$, even though the conformal carrier is
smooth there.
\end{proof}

Identifying only the centres of independent discs does not give this surface:
its punctured neighbourhood has several components.  If instead each
half-disc carries its own complete hyperbolic metric, $O$ lies on an
infinite-distance boundary and is not a finite seam point.  Finally the
pullback of $|z-\rho|=\rho$ is $|w^3-\rho|=\rho$, generally not a circle,
while its projection remains the original circle.  The branched cover does
not convert the AES four-circle configuration into the tangent ring.
A faithful circle-domain uniformization carrying the arithmetic data remains
an open problem.

\subsection{Other completions and the genus-two comparison}

The visual compactification $\mathbb H^2\cup S^1_\infty$ is a closed disc;
adding a direction circle by the unit tangent bundle is a different,
three-dimensional construction.  A finite-word tree has its own end space,
and identifying it with a hyperbolic visual boundary requires a specified
coding and convergence theorem.  None of these operations is the conformal
point filling of Section~\ref{sec:p0-compactification}.

A companion algebraic example makes the distinction concrete
\cite{Yuan2026ObserverMetricCompletion}.  After adjoining independent sheets
\[
 Y^2=2(E-U)(1-U^2),\qquad Z_m^2=c+U^2,
\]
the product-sign quotient $W=YZ_m$ obeys
\[
 W^2=2(E-U)(1-U^2)(c+U^2).
\]
At $E=0,c=1$, setting $w=W/\sqrt2$ yields $w^2=U^5-U$.
Its five finite branch points and infinity are distinct, so the degree-two
cover of the sphere has genus $2$ by Riemann--Hurwitz; this is the Bolza model.
The compactified object is the newly constructed algebraic curve, and the
product quotient forgets the separate sheet signs.  No canonical selection of
$c$ or faithful reconstruction of those signs follows from the equation.

Likewise, pairing all three boundary circles of two compact oriented pants
with orientation-reversing boundary maps produces a closed genus-two surface:
$\chi=-1-1=-2$.  Equality of genus supplies only a topological comparison;
matching the Bolza conformal structure, marked seams and process residues
requires further data and a separate proof.  These observations locate the
cross-programme research question without asserting an equivalence between
its distinct geometric constructions.

\section{Cuts and the Foundations of Arithmetic Expressions}\label{app:p0-cuts-foundations}
This appendix collects background for a future formal theory of arithmetic
expressions, continuing Subsection~\ref{subsec:p0-evaluation-effectivity}.
The constructions of Bauer--Taylor and Conway are cited external mathematics;
their proposed use in AEG is a research direction.  No general convergence
theory, new expression calculus, or additional mechanized theorem is asserted
here.

\subsection{Bauer--Taylor: cuts, observable predicates, and interval information}
\label{subsec:p0-taylor-cuts}

Bauer and Taylor construct the real line in Abstract Stone Duality (ASD)
using two-sided Dedekind cuts \cite[Sections 2 and 6]{BauerTaylor2009Dedekind}.
In the familiar rational presentation, a real $x$ has lower and upper predicates
\[
  \delta(q)\equiv q<x,\qquad \upsilon(q)\equiv x<q,
  \qquad q\in\Q.
\]
Conversely, inhabited, rounded lower and upper predicates that are disjoint
and satisfy locatedness specify a real.  Roundedness means
\[
 \delta(q)\iff\exists r\in\Q\;(q<r\ \land\ \delta(r)),\qquad
 \upsilon(q)\iff\exists r\in\Q\;(\upsilon(r)\ \land\ r<q),
\]
and locatedness is the overlapping alternative
\[
  p<q\quad\Longrightarrow\quad\delta(p)\lor\upsilon(q).
\]
This is not a Boolean decision of $q<x$ versus $x<q$ at the same rational $q$.
In particular, both strict predicates fail when $q=x$ is rational.

Taylor's computational reading uses predicates valued in the Sierpi\'nski
space $\Sigma$, rather than Boolean tests: a positive observation may be
witnessed by termination, while absence of a witness does not decide its
negation \cite[Section 2]{Taylor2006IntervalWithoutIntervals}.
Dropping locatedness allows the two sides to leave an interval of candidates.
Additional lower and upper evidence narrows that interval: inclusion of
evidence corresponds to reverse inclusion of candidate intervals.  This
\emph{information order} differs from numerical order.

Taylor develops a calculus for exact real analysis and translates it to
interval computation \cite[Sections 5--6]{Taylor2006IntervalWithoutIntervals}.
Thus an exact denotation and its finite enclosure need not be the same object.
The order-theoretic construction also permits other countable dense bases,
including dyadics and real algebraic numbers; an order isomorphism alone does
not preserve arithmetic.  The interpolation discussion explicitly mentions
Conway's simplest interpolant as an alternative to an arithmetic midpoint
\cite[Section 6]{BauerTaylor2009Dedekind}.

\subsection{Conway: recursive options and simplicity}
\label{subsec:p0-conway-cuts}

Conway forms a number $\{L\mid R\}$ from sets of previously constructed
numbers with $\ell<r$ for every $\ell\in L$, $r\in R$.  Either set may be
empty.  The simplicity theorem identifies its value as the unique simplest
surreal satisfying those strict inequalities, where simplicity belongs to
the recursive construction, not to numerical magnitude
\cite[Chapters 0--2]{Conway1976NumbersGames}.  For example,
\[
  \{\mid\}=0,\qquad \{0\mid\}=1,\qquad
  \{0\mid1\}=\tfrac12,\qquad \{0\mid3\}=1.
\]
The last form selects $1$; it does not retain an unknown target somewhere
between $0$ and $3$, and does not select the arithmetic midpoint $3/2$.

Arithmetic is itself recursively defined.  For example, using $x^L,x^R$
and $y^L,y^R$ for typical options,
\[
 x+y=\{x^L+y,\ x+y^L\mid x^R+y,\ x+y^R\}.
\]
All available options of each indicated kind are included.  Compatibility
with equality and the field laws require the accompanying proofs; they do
not follow from bracket notation alone.  Transfinite construction yields
the proper class $\mathbf{No}$, a real-closed ordered field containing the
reals, infinite numbers, and nonzero infinitesimals.  For instance,
\[
 \omega=\{0,1,2,\ldots\mid\},\qquad
 \omega^{-1}=\{0\mid1,\tfrac12,\tfrac14,\ldots\}.
\]
An infinitesimal here is a definite nonzero number, not an unresolved
approximation error \cite{Ehrlich2011ConwayNames}.

\subsection{Finite names, constructions, and observations}
\label{subsec:p0-cut-representation-boundaries}

Finite well-founded option trees in Conway's primitive cut language yield
exactly the dyadic rationals $\mathbb Z[1/2]$.  Nevertheless, in the expanded
field language $1/3$ has a finite expression, although its primitive cut
construction is infinite \cite[Chapter 2]{Conway1976NumbersGames}.
Finite syntax, finite unfolding, and terminating computation are therefore
separate requirements.  A finite rule for an infinite cut must state its
semantics and any effective approximation guarantees.  Over a fixed
countable alphabet, finite names cannot cover every real without additional
parameters; neither construction removes this limitation.

The ambient carrier also matters.  In $\R$, all rational lower and upper
comparisons determine a unique point.  In $\mathbf{No}$, an embedded
\emph{irrational} real $r$ and $r+\omega^{-1}$ have identical strict
comparisons with every rational:
the absolute value of each such real difference exceeds the positive
infinitesimal.  Rational
comparisons alone consequently do not distinguish them; Conway's simplest
choice supplies additional structure.  Moreover, cuts require an ordered
setting, whereas the ordinary expression syntax over a general field does
not.  They cannot be silently imposed on complex or positive-characteristic
fields.

\subsection{The Adva through interface and the next formal questions}
\label{subsec:p0-cut-formal-programme}

Adva's finite research adapter gives the middle bar a different, explicitly
typed interpretation \cite{Adva2026GroundedThrough}.  For maps to a declared
middle object $N$, the through relation is the fibre product
\[
 \langle L\mid_N R\rangle=L\times_N R
   =\{(\ell,r):q_L(\ell)=q_R(r)\}.
\]
In the implemented adapter the specializations may instead be relations;
a pair is retained when the two middle-image sets intersect.  The middle
object is a declared finite quotient by exact upper-cut wire indices,
derived from checked program incidences.  Copy may leave several matches;
the complete program slice and occurrence distinctions remain attached.
This is bounded research evidence, not a stable native cut operation, a
Conway simplicity selector, or an implementation of ASD.

There is already a useful obstruction to identifying these interpretations
\cite{Adva2026CutObjectification}.  Write $\operatorname{Obj}$ for Conway
value selection and let $g(z)=3z$, acting on each presented option.  Then
\[
 g\bigl(\operatorname{Obj}\{0\mid1\}\bigr)=\tfrac32,
 \qquad
 \operatorname{Obj}\{0\mid3\}=1.
\]
Scaling the options is not the recursively defined multiplication of the
number.  A value projection therefore cannot be assumed to commute with
arbitrary transformations of presentations.

For AEG the proposed next step is to specify, separately:
\begin{enumerate}
 \item a finite expression signature, constant names, and partial ordinary
       interpretation with every division guard retained;
 \item constructors for exact denotations, with explicit root, branch,
       embedding, or cut conditions when required;
 \item observations that produce justified bounds while retaining shared
       dependencies and any symbolically unexpanded remainder;
 \item distinct judgments for presentation equality, denotational equality,
       information refinement, and typed through compatibility.
\end{enumerate}
These are open design and proof obligations.  The comparison proposes no
identification of Conway simplicity, AEG history, and computational resource
cost, and no extension of the formal certificates already recorded for this
manuscript.

\nocite{Beardon1983DiscreteGroups,Rosen1954ContinuedFractions}
\bibliographystyle{plain}
\bibliography{aeg-paper-0}

\end{document}